\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\RealPart}{\operatorname{Re}}
\newcommand{\ImagPart}{\operatorname{Im}}
\newcommand{\Nmid}{\mathrel{\nmid}}
\newcommand{\Div}{\mathrel{\mid}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
\usepackage[bidi=basic]{babel}
\else
\usepackage[bidi=default]{babel}
\fi
\babelprovide[main,import]{american}

\def\languageshorthands#1{}
\usepackage{graphicx}
\newsavebox{\mathfitbox}
\newcommand{\fitdisplay}[1]{\sbox{\mathfitbox}{$\displaystyle #1$}\ifdim\wd\mathfitbox>\linewidth\resizebox{\linewidth}{!}{\usebox{\mathfitbox}}\else\usebox{\mathfitbox}\fi}
\newcommand{\fitinline}[1]{\sbox{\mathfitbox}{$#1$}\ifdim\wd\mathfitbox>\linewidth\resizebox{\linewidth}{!}{\usebox{\mathfitbox}}\else\usebox{\mathfitbox}\fi}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Hamiltonian paths with prescribed endpoints in prime-sum graphs},
  pdfauthor={Xintong Song},
  pdflang={en-US},
  pdfkeywords={Hamiltonian paths, prime-sum graphs, prescribed endpoints, explicit estimates, formal verification},
  colorlinks=true,
  linkcolor={black},
  filecolor={black},
  citecolor={black},
  urlcolor={black},
  pdfcreator={LaTeX}}

\title{Hamiltonian paths with prescribed endpoints in prime-sum graphs}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{Effective cutoff and structural certificates}
\author{Xintong Song\thanks{Preliminary reductions and the accompanying Lean source were publicly archived by 25 December 2026. Section~\ref{formal-verification} identifies the immutable source and its attribution.}\\\small School of Finance, Renmin University of China\\\small Beijing, China}
\date{1 January 2027}
\usepackage{fancyhdr}
\begin{document}
\maketitle

\begin{abstract}

For the graph on \([n]\) in which adjacency is defined by prime sums,
McKay conjectured that parity and two small exceptions characterize all
possible prescribed endpoints of spanning paths. We prove this
characterization for all orders $n\ge2$. Building on known asymptotic
results on prescribed endpoints and balanced deletions, we obtain an explicit
prime-weight bound for
\(m=\lfloor n/2\rfloor\ge1595965901907676018669335\), a directed
weighted graph argument, and exhaustive finite structural interval
certificates below the cutoff. The resulting proof uses published finite
Dirichlet and zeta zero verifications, explicit major-arc and corrected
minor-arc estimates, and strong induction. The finite range is bounded
by structural certificates rather than enumeration of every order. The Lean formalization proves the implication from the two published finite zero-verification statements; applying an existing formal proof of primitive Dirichlet GRH to those statements also yields a closed kernel-verified proof. The complete Lean source accompanies the paper.

\end{abstract}
\noindent\textbf{Key words.} Hamiltonian paths, prime-sum graphs,
prescribed endpoints, explicit estimates, formal verification.

\noindent\textbf{MSC codes.} 05C45, 11N05, 11N13, 11L20.

\section{Introduction and statement}\label{introduction-and-statement}

Let \(G_n\) denote the graph on \([n]=\{1,\ldots,n\}\) in which two
distinct vertices \(r,s\) are adjacent if and only if \(r+s\) is prime.
Brendan D. McKay's
\href{https://mathoverflow.net/questions/450427/hamiltonian-paths-in-the-prime-sum-graph}{MathOverflow
question 450427}~\cite{McKay23} asks whether the possible ends of a Hamiltonian path
are characterized by parity and two exceptions.

\begin{theorem}\label{thm:main} For every integer \(n\ge2\) and every distinct
\(a,b\in[n]\), \(G_n\) has a Hamiltonian path with endpoints \(a,b\) if
and only if

\begin{itemize}
\tightlist
\item
  \(n\) is odd and both \(a,b\) are odd, or \(n\) is even and \(a,b\)
  have opposite parity; and
\item
  \((n,\{a,b\})\notin\{(5,\{1,3\}),(6,\{1,2\})\}\).
\end{itemize}
\end{theorem}

This statement applies to all orders and all prescribed distinct
endpoints, not merely to existence of a Hamiltonian path or a
Hamiltonian cycle. The accompanying formalization states this same equivalence for every
admissible choice of the order and the two labels.

Every edge joins an odd and an even vertex: a sum of two distinct
positive integers of the same parity is even and at least four.
Consequently a spanning path must alternate between the two shores. If
the shores have equal cardinalities, the endpoints have opposite parity;
when the odd shore is larger by one, both endpoints must lie in it. In
\(G_5\), vertex 5 has only neighbor 2; hence its Hamiltonian paths
necessarily have vertex 5 as an endpoint, excluding ends 1 and 3. In
\(G_6\), vertices 4 and 6 have neighbor sets \(\{1,3\}\) and
\(\{1,5\}\). If endpoints were 1 and 2, both 4 and 6 would be interior
nodes and force two path edges incident to endpoint 1, a contradiction.

The sufficiency argument uses the finite classification for
\(2\le n\le12\) and strong induction. With
\(M=1595965901907676018669335\), the proof covers \(13\le n<301705526\),
\(301705526\le n<2M\), and \(n\ge 2M\). The two finite ranges are
verified by structural interval and gluing arguments, not by enumerating
every graph order. The large-order range uses explicit prime-log
marginal and bilinear estimates to obtain a weighted all-pairings
construction, then transfers the cycle to paths with prescribed
endpoints. The graph and analytic reductions are developed separately. The published
finite verifications are used as mathematical theorems. In the Lean
formalization the same two propositions are explicit premises; the
closed Lean proof supplies them by restriction of an existing formal
primitive Dirichlet GRH theorem (Section~\ref{formal-verification}).

\subsection{Related work and effective
scope}\label{related-work-and-effective-scope}

\textbf{Related work and precise scope.} Chen, Fu and Guo~\cite{ChenFuGuo21}
established infinitely many prime circles; She~\cite[Theorem 1.1]{She26}
established existence for all sufficiently large even orders, using
prime cut estimates and robust directed expansion. A contemporaneous argument by Jinhyeok Yun~\cite{Yun26} treats
prescribed opposite-parity endpoints after a bounded number of balanced
deletions, including the formal-pair trick. Ashtekar and Kapre~\cite{AshtekarKapre26} extend the deletion
bound to \((2-\varepsilon)m/\log m\) per shore for all sufficiently
large \(m\) (their Theorem 1). Their Lemma 3 also establishes the
arbitrary-pairing directed Hamiltonicity used in the path transfer.
These are substantial earlier mathematical results and overlap with the
asymptotic conclusion and the virtual-edge idea; neither is claimed to
be new here.

Our directed-graph argument adapts the alternating-path ladders,
covering pairs, absorbing cycle and prefactor extension method of
Lo and Patel~\cite{LoPatel18}. The new ingredients are the explicit
quantitative specialization to the weighted prime-sum matrix, the
direct cut bounds used in that specialization, and the finite bridge
to the all-order classification.

The balanced-deletion results also imply the corresponding odd-order
assertion asymptotically: for order \(2m+1\) and odd distinct endpoints
\(a,b\), remove \(b\) and \(2m+2\) from the balanced order \(2m+2\).
Uniform large-order degree ensures an even neighbor \(c\) of \(b\)
survives. Apply the prescribed path result to \(a,c\) and append \(b\).
The cited asymptotic arguments use estimates that do not furnish a
numerical threshold sufficient for closing the remaining finite
interval. We give an explicit large-order cutoff and establish the entire finite
range by structural certificates, yielding the exact classification.

\subsection{Reduction to a finite bridge and explicit matrix estimates}
Put
\[
 M=1595965901907676018669335,\qquad B=2M-1.
\]
Let \(\mathcal A(n;a,b)\) mean precisely the endpoint condition in
Theorem~\ref{thm:main}, and let \(\mathcal H(n;a,b)\) mean that the
corresponding Hamiltonian path exists.

\begin{proposition}[Finite induction]\label{prop:finite}
The implication \(\mathcal A(n;a,b)\Rightarrow\mathcal H(n;a,b)\)
holds for \(2\le n\le12\). If \(13\le n\le B\), \(a<b\),
\(\mathcal A(n;a,b)\), and either \(n\) is even or \(b<n\), it holds
provided it holds for every smaller order and every pair of distinct
admissible endpoints.
\end{proposition}

Let \(w(t)=\log t\) if \(t\) is prime and \(w(t)=0\) otherwise,
and \(\vartheta(t)=\sum_{p\le t}\log p\). For \(m\ge M\), write
\[
 A_{ij}=w(2i+2j+3),\qquad 0\le i,j<m,
\]
and let \(J\) denote the all-ones matrix of the same size.
\begin{proposition}[Weighted graph transfer]\label{prop:weight}
Suppose \(m\ge2^{40}\) and
\begin{align}
 |\vartheta(2k-1)-(2k-1)|&\le m/500
 &&(2\le k\le 2m+1),\label{eq:prefix}\\
 |x^{\mathsf T}(A-2J)y|&\le\frac{119}{100}m\|x\|_2\|y\|_2
 &&\left(\sum_i x_i=\sum_j y_j=0\right).\label{eq:spectral}
\end{align}
Then the classification in Theorem~\ref{thm:main} holds at
\(n=2m\) and \(n=2m+1\).
\end{proposition}

\begin{proposition}[Analytic estimates]\label{prop:analytic}
The finite zero-verification theorems of Platt and of Platt--Trudgian,
stated precisely in Section~\ref{inputs-statements-and-provenance},
imply \eqref{eq:prefix} and \eqref{eq:spectral} for every integer
\(m\ge M\).
\end{proposition}

For reference, the principal symbols are as follows; other letters in the
proofs denote local variables.
\begin{center}
\begin{tabular}{ll}
\toprule
Symbol & Meaning\\\midrule
$n,m$ & graph order and balanced shore size\\
$M,B$ & effective threshold and inclusive finite cutoff\\
$w,\widetilde w$ & exact prime-log weight and rational rounded weight\\
$A,J$ & exact prime-weight matrix and all-ones matrix\\
$P,W$ & rational matrix and its column permutation\\
$L,h,p_*$ & graph weight bound, dyadic scale and reachability threshold\\
$X_0$ & minimum smoothing scale $10^{22}$\\
$D,Z,Z_0$ & the finite analytic propositions\\
\bottomrule
\end{tabular}
\end{center}
The finite induction is established in Sections~\ref{sec:combinatorial}
and~\ref{sec:finite}; the weighted transfer in Section~\ref{sec:weighted};
and the analytic proposition in Section~\ref{sec:analytic} and the
analytic appendices. For clarity, the same cutoff \(B=2M-1\) is used
throughout. As \(M\ge2^{40}\), the large-order argument covers every
\(n\ge B+1\); the finite bridge is inclusive at \(B\).
The remaining odd-final-endpoint case is dealt with by Bertrand's
postulate in the final strong induction.

\section{\texorpdfstring{Two endpoint-preserving
constructions for the McKay
conjecture}{Two endpoint-preserving constructions for the McKay conjecture}}\label{two-endpoint-preserving-constructions-for-the-mckay-conjecture}\label{sec:combinatorial}

We establish two combinatorial transfer principles. The first converts
an arbitrary-pairing cycle property to paths with prescribed endpoints
in both parity cases. The second lifts a smaller exact induction
instance using a laceable strip and verified prime crossings.

\subsection{From arbitrary pairings to prescribed Hamiltonian
paths}\label{from-arbitrary-pairings-to-prescribed-hamiltonian-paths}

Let \(G\) be bipartite, with disjoint labelled sets \(E=\{e_i:i\in I\}\)
and \(O=\{o_i:i\in I\}\) of equal size \(m\). Labels are all distinct.
For a permutation \(p\) of \(I\), define the loopless digraph
\(D_p(O,E)\) by an arc \(i\to j\) iff \(i\ne j\) and \(o_i e_{p(j)}\) is
an edge of \(G\). Call the assertion that every such \(D_p\) has a
Hamiltonian cycle the \emph{all-pairings property}. It quantifies over
every permutation, not merely permutations for which the paired vertices
themselves are adjacent.

\begin{lemma}[Balanced shore]\label{lem:balanced} If \(G\) has a perfect
matching and the all-pairings property, then for every \(a\in O,b\in E\)
there is a Hamiltonian path from \(a\) to \(b\).
\end{lemma}
\begin{proof} Reindex the even labels by a perfect matching so that all
\(o_i e_i\) are edges. The property is invariant under this relabelling
because composition with the fixed reindexing maps all permutations
bijectively to all permutations. Write \(a=o_i,b=e_j\).

Take a directed Hamiltonian cycle of \(D_{\mathrm{id}}\). If \(i=j\) use
the identity permutation. Otherwise follow the cycle from \(j\) to \(i\)
along its directed segment \(j=u_0,u_1,\ldots,u_r=i\), with no repeated
index. Define \(p(u_s)=u_{s+1}\) for \(s<r\), \(p(i)=j\), and fix all
other indices. This is a permutation; each pair \(o_k,e_{p(k)}\) is an
edge except possibly the distinguished pair \(k=i\). (The changed pairs
are actual arcs on the segment, and unchanged pairs are actual matching
edges.) In particular \(e_{p(i)}=b\), even when \(ab\) is not an edge.

Apply the property to this very permutation, and rotate its directed
Hamiltonian cycle to \(i,v_1,\ldots,v_{m-1},i\). Expand it into
\[\fitdisplay{
o_i, e_{p(v_1)},o_{v_1},\ldots,e_{p(v_{m-1})},o_{v_{m-1}}, e_{p(i)}.
}\] Every transition from an odd label to the next even label is an arc
of the directed cycle. Every internal even-to-odd transition is a
genuine pair of the modified matching. The possibly nonedge
\(o_i e_{p(i)}\) is \emph{not traversed}. The sequence contains every
odd label once and every even label once because the cycles enumerate
the indices and \(p\) is a permutation. Its endpoints are exactly
\(a,b\). Reversing the sequence handles the other endpoint orientation.
\end{proof}

\begin{lemma}[Odd surplus]\label{lem:odd} Add a new vertex \(v\) on the odd shore
and suppose \(v\) has an even neighbour. Suppose the original balanced
graph has a perfect matching and the all-pairings property, and the property
also holds on every balanced odd shore made by replacing one original
odd label \(o_k\) with \(v\). Then every two distinct vertices of the
enlarged odd shore are the endpoints of a Hamiltonian path on all
\(2m+1\) vertices.
\end{lemma}
\begin{proof} If one endpoint is \(v\), choose an even neighbour \(e_j\)
and use Lemma~\ref{lem:balanced} from the other odd endpoint to \(e_j\), then append
\(v\).

For internal endpoints \(a=o_i,b=o_k\) with \(i\ne k\), choose \(e_j\)
adjacent to \(v\). The virtual pairing construction in Lemma~\ref{lem:balanced} gives
\(p(i)=j\) and genuine edges at every other index. Replace the odd label
\(o_i\) by \(v\); the distinguished pair is now the genuine edge
\(ve_j\). Thus we obtain a perfect matching between \(E\) and
\((O\setminus\{a\})\cup\{v\}\). Define \(r_i=v\) and \(r_l=o_l\) for
\(l\ne i\), so its genuine edges are \(r_l e_{p(l)}\).

For the next digraph, use outgoing labels \(s_k=a\) and \(s_l=r_l\) for
\(l\ne k\). Their set is exactly \((O\setminus\{b\})\cup\{v\}\), a
one-replacement shore. To justify the reindexing explicitly, let
\(t_k=v\) and \(t_l=o_l\) for \(l\ne k\), and let \(\tau\) be the
transposition of \(i,k\). Then \(s_l=t_{\tau(l)}\). In the property for
the shore \(t\) choose the permutation \(p'=p\circ\tau^{-1}\). Indeed,
its arc from \(\tau(l)\) to \(\tau(h)\) is precisely the condition that
\(s_l\) is adjacent to \(e_{p(h)}\), with \(l\ne h\). Thus the graph
with outgoing labels \(s_l\) and paired even labels \(e_{p(l)}\)
inherits a Hamiltonian cycle by relabelling. Rotate its cycle to
\(k,v_1,\ldots,v_{m-1},k\), where the index symbols \(v_t\) are not the
surplus vertex \(v\).

Expand as \[\fitdisplay{
a, e_{p(v_1)}, r_{v_1},\ldots,e_{p(v_{m-1})},r_{v_{m-1}},e_{p(k)},b.
}\] For all intermediate indices the outgoing label \(s_l\) equals the
genuinely matched label \(r_l\). The first transition uses the outgoing
label \(a=s_k\), the returning arc reaches \(e_{p(k)}\), and the final
step uses its actual matching edge to \(r_k=b\). All vertices occur
exactly once: the matching covers the enlarged graph except \(a\), and
that exceptional vertex is the initial vertex.
\end{proof}

\textbf{Prime-sum specialization.} In \(G_{2m}\), a perfect matching can
be constructed without an analytic theorem. For \(m>0\) Bertrand gives
odd prime \(p=2q+1\) with \(2m<p\le4m\), hence \(m\le q<2m\). Put
\(k=q-m<m\). Pair the vertices in the even-length terminal interval
\([2k+1,2m]\) by reflection \(x\mapsto p-x\). It maps the interval to
itself, exchanges parity and has no fixed point. All pairs have prime
sum \(p\). Induct on the smaller prefix \([1,2k]\), starting with the
empty matching at \(m=0\). Likewise the new largest odd vertex \(2m+1\)
has a neighbour: a prime \(p\in(2m+1,4m+2]\) from Bertrand is odd, so
\(p-(2m+1)\) is even in \([2,2m]\). 

This establishes precisely why the large-order graph estimates must
imply an all-pairings property both for the ordinary odd shore and for any
one replacement. A theorem merely asserting that the original prime-sum
graph has some Hamiltonian cycle would not suffice.

\subsection{A gluing lemma for the finite structural
band}\label{a-gluing-lemma-for-the-finite-structural-band}

\begin{lemma}[Endpoint-preserving gluing]\label{lem:glue}
In any undirected bipartite graph with positive integral labels and
opposite-parity edges, partition \([1,n]\) into \(P=[1,k]\) and
\(S=[k+1,n]\), with \(4\le k\), \(k+2\le n\) and \(k\equiv n\pmod2\).
Suppose:
\begin{enumerate}
\item \(P\) has a spanning path for every distinct endpoint pair with
      the parity prescribed by \(k\);
\item \(S\) is Hamilton-laceable (every pair of opposite-parity
      endpoints is joined by a spanning path);
\item each vertex in either part has at least two distinct neighbours
      in the other part.
\end{enumerate}

Then every distinct endpoint pair with the parity prescribed by \(n\)
has a spanning path on \([1,n]\).
\end{lemma}
\begin{proof}
Four cases suffice.
\emph{Case 1: both endpoints in \(P\).}
Take the prescribed path in \(P\) and its first edge \(x u\). Choose a
neighbour \(c\in S\) of \(x\) and \(d\in S\) of \(u\). They have
opposite parity since \(x,u\) do, so \(c\ne d\). Replace \(xu\) by the
path \(x,c,\ldots,d,u\) through all of \(S\).

\emph{Case 2: \(a\in P\), \(b\in S\).} Choose \(c\in P\) of the same parity as \(b\),
different from \(a\). This is possible using \(1,3\) or \(2,4\), since
\(k\ge4\). The parity hypothesis on \(a,b\) ensures \(a,c\) is a
permitted pair for \(P\) since \(k\equiv n\). Choose a neighbour
\(d\in S\) of \(c\). The endpoints \(d,b\) have opposite parity.
Concatenate the path on \(P\) from \(a\) to \(c\), the edge \(cd\), and
the path on \(S\) from \(d\) to \(b\). The reversed positional case
follows by reversal of paths.

\emph{Case 3: both endpoints in \(S\), \(n\) even.}
Now \(k\) is even, hence \(P\) is also Hamilton-laceable.
Use the argument of case 1 with the two parts exchanged.

\emph{Case 4: both endpoints in \(S\), \(n\) odd.} They are odd, \(k\) is odd,
and \(e=k+1\) is even in \(S\). Take an \(S\)-spanning path from \(a\)
to \(e\); since \(b\ne a\) it has a predecessor \(u\) immediately before
\(b\). Necessarily \(u\) is even. Choose a neighbour \(c\in P\) of \(u\)
and a neighbour \(d\in P\) of \(e\) different from \(c\); the second
cross-neighbour is needed here. Both \(c,d\) are odd so the prescribed
\(c\)-to-\(d\) path of \(P\) exists. If the original path is
\(L,u,b,M,e\) (with the obvious interpretation of an empty intermediate
tail), replace it by \(L,u,c,\ldots,d,e,M^{\rm rev},b\). The suffix
after the deleted edge \(ub\) is traversed backwards; the inserted edges
are \(uc,de\). This is a spanning path with the desired endpoints.

In each case the two parts are disjoint, their paths cover all their
respective vertices exactly once, and the new edges are genuine. Thus
neither repeated labels nor missed vertices are introduced.
\end{proof}

\textbf{Making the hypotheses effective.} For \(n=k+2t\), put
\(P_0=k+n+1\). On the suffix use coordinates \(x=0,\ldots,2t-1\) with
label \(k+1+x\) if \(x\) is even and \(n+1-x\) if \(x\) is odd. This is
a bijection, with parity determined by coordinate parity. For an even
coordinate \(2i\) and odd coordinate \(2j+1\), the sum of the two labels
is \(P_0+2(i-j)\). If the six numbers
\(P_0-12,P_0-4,P_0,P_0+2,P_0+6,P_0+12\) are prime, the suffix contains
the finite bipartite offset-strip graph with
\(i-j\in\{-6,-2,0,1,3,6\}\). By Lemma~\ref{lem:strip} this abstract graph is Hamilton-laceable
when \(t\ge20\). The coordinate map is injective: the even coordinates
cover one parity class of the suffix in increasing order and the odd
coordinates cover the other class in decreasing order. Both classes have
size \(t\), so it is a bijection onto the suffix. The sum identity transfers
every strip edge to a genuine prime-sum edge of the suffix.

For any \(x\in P\), two distinct primes in \((x+k,x+n]\) yield distinct
neighbours in \(S\) by subtracting \(x\); for any \(x\in S\), two
distinct primes in \((x,x+k]\) do the same into \(P\). Thus the
numerical input and certificate proof can be cleanly separated from
gluing. In the actual finite band
\(301705526\le n\le3191931803815352037338669\), verified interval
certificates choose \(P_0\) with \(k=P_0-1-n\), \(0.06n\le k\le0.90n\),
\(k\equiv n\) and \(t\ge20\). The two-prime interval supply is derived
from a verified grid over its exact finite domain. Strong induction
supplies the path on the strict smaller prefix; no enumeration of all
orders or all endpoint pairs in this huge band is needed.

\subsection{The six-offset strip theorem (finite witness lemma plus
induction)}\label{the-six-offset-strip-theorem-finite-witness-lemma-plus-induction}

Define a strip on cells \(i\in[\ell,h)\); each cell has two vertices
with coordinates \(2i\) and \(2i+1\). Its edges between \(2i\) and
\(2j+1\) are those for which \(i-j\in\{-6,-2,0,1,3,6\}\). Denote the
strip by \(T[\ell,h)\). It is invariant under cell translation. \begin{lemma}[Six-offset strip]\label{lem:strip}
The graph \(T[0,t)\) is Hamilton-laceable for every integer \(t\ge20\).
\end{lemma}
\begin{proof}

\textbf{Small blocks with two marked edges.} A block of \(s\in\{5,6\}\)
cells has, for each ordered opposite-parity endpoint pair, a spanning
path using only the inner offsets \(\{-2,0,1,3\}\). Moreover choose two
vertex-disjoint path edges, with a left edge whose endpoints have
coordinate at least \(2\) in the block, and a right edge whose endpoints
have coordinate less than \(2(s-1)\). The two edges may appear in either
order along the path. This stronger property, rather than ordinary
laceability alone, permits simultaneous insertion of left and right
parts.

The finite witness assertion is established by Table~\ref{tab:ports}
in Appendix~\ref{app:ports}: for \(s=5,6\) the table exhibits all
\(s^2\) even-to-odd endpoint pairs; reversal supplies the opposite
orientation. For each row one verifies (i) that the path contains
exactly the \(2s\) labels, (ii) that consecutive opposite-parity cells have
difference in \(\{-2,0,1,3\}\), and (iii) that the two marked edges
have disjoint endpoints and satisfy the stated left and right bounds.
These tests exhaust the endpoint pairs; there is no search assumption
in the subsequent induction.

\textbf{Transport of the ports.} For a central block \(T[\ell,h)\) with
\(h-\ell=5\) or \(6\), extend a left-good vertex \(u=2i+\epsilon\) to
coordinate \(2(i-6)+(1-\epsilon)\) in any adjacent left interval of at
least five cells. Indeed left-goodness requires \(i\ge\ell+1\), while
\(i\le h-1\le\ell+5\), so the shifted cell is between \(\ell-5\) and
\(\ell-1\). Similarly right-goodness requires \(i\le h-2\), and the
lower bound \(i\ge\ell\ge h-6\) gives a shifted cell \(i+6\in[h,h+4]\).
Both edges have absolute cell offset six and reverse parity. For each
good path edge, the two chosen ports have opposite parity and therefore
are distinct. If the side interval is nonempty and already laceable,
replace that central-block edge with the two port edges and the side's
spanning path. The left and right insertions use different marked edges
and disjoint side intervals; there are no duplicate vertices. Empty side
intervals require no insertion.

\textbf{Joining endpoint blocks.} If two adjoining intervals each
contain at least five cells, with cut at cell \(c\), there is a crossing
edge of either given left-end parity \(\epsilon\) between coordinates
\(2(c-2)+\epsilon\) and \(2(c+4)+(1-\epsilon)\). Both cells belong to
the respective sides, and the cell difference is six. Given
opposite-parity endpoints \(a\) on the left, \(b\) on the right, choose
\(\epsilon=1-a\bmod2\). The two local spanning paths from \(a\) to the
left port and from the right port to \(b\) then both have
opposite-parity endpoints. Join them using the crossing edge.

\textbf{Induction on a list of 5- and 6-cell blocks.} For any finite
list of these block sizes, prove laceability of its concatenation, at
any nonnegative cell offset. The empty case is vacuous. For a given pair
of opposite-parity endpoints, locate the block containing \(a\). If
\(b\) lies in another block, cut immediately before or after \(a\)'s
block, depending on which side contains \(b\). Each side is a
concatenation of fewer blocks, nonempty so has at least five cells.
Apply the two induction hypotheses and the crossing construction,
reversing the resulting path if necessary. If both endpoints lie in
\(a\)'s block, use a small-block path with its two marked edges. The
intervals left and right of that block are each either empty or
concatenations of fewer blocks with at least five cells. Use the two
side induction hypotheses and the port insertions. This covers every
possible endpoint location and preserves the precise ordered endpoints.

Finally every integer \(t\ge20\) is \(5a+6b\) for nonnegative integers
\(a,b\): take \(b\) to be the remainder of \(t\) modulo \(5\), and
\(a=(t-6b)/5\). For \(20\le t\le23\), \(b=0,1,2,3\) respectively and
\(6b\le t\); for \(t\ge24\), \(6b\le24\le t\). Thus choose a
concatenation with \(a\) blocks of five and \(b\) blocks of six and
apply the induction.
\end{proof}

\section{Finite structural certificates below the
analytic
cutoff}\label{finite-structural-certificate-chapter-every-order-below-the-analytic-cutoff}\label{sec:finite}

We now establish the finite structural range. The proof uses
certificates for interval supplies and induction, not enumeration of all
Hamiltonian paths through the cutoff. The numerical certificates and
their graph-transfer lemmas are separate obligations.

\subsection{Partition of the finite
induction}\label{partition-of-the-finite-induction}

Let \(M=1595965901907676018669335\) and
\(B=2M-1=3191931803815352037338669\). We establish the induction step
for all admissible distinct endpoints and \(13\le n\le B\), given all
smaller orders. The base and finite induction steps are partitioned as follows:
\begin{itemize}
\item \(2\le n\le12\): finite base.
\item \(13\le n\le48\): explicit path table for each unordered admissible endpoint pair.
\item \(49\le n\le5250\): bank-extension certificates, one record per order
  (order 73 has its own port condition).
\item \(5251\le n\le357242\): five-prime tiled-bank extension over
  overlapping center intervals, with 97 anchor bands.
\item \(357243\le n\le301705525\): first reflection-strip family.
\item \(301705526\le n\le B\): second reflection-strip family,
  with 68 center records and 795 prime-pair records.
\end{itemize}

At \(n\ge2M\) Sections~\ref{sec:weighted} and~\ref{sec:analytic} apply
because \(m=\lfloor n/2\rfloor\ge M\). The two pieces are adjacent, not
separated by an unverified numerical gap. All finite steps preserve the
actual endpoint quantifiers; there is no restriction to existence of a
path with unspecified endpoints.

\subsection{A bank extension lemma using only one anchor
row}\label{a-bank-extension-lemma-using-only-one-anchor-row}

Split the vertex set into prefix \(S=[1,k]\) and bank \(T=[k+1,n]\),
with \(7\le k<n\), \(k\equiv n\pmod2\). Suppose every bank vertex has
two distinct neighbors in the prefix, and the bank has a Hamiltonian
cycle. In addition the following flexible-path condition only concerns
the prefix anchor 1: for every \(y\in S\setminus\{1\}\) with \(1+y\)
prime, there is a Hamiltonian path of the bank from \(s\) to \(t\) for
which \(1+s\) and \(t+y\) are prime. A different bank path may be chosen
for different \(y\). This is a strictly weaker and cheaper requirement
than proving all bank endpoint pairs.

\begin{lemma}[Anchor-bank extension]\label{lem:bank}
Under these conditions and the smaller-order induction hypothesis,
every admissible pair of endpoints at order \(n\) has a Hamiltonian
path.
\end{lemma}
\begin{proof}
\emph{Case 1: both endpoints in the prefix.} The
prefix has the desired Hamiltonian path, containing vertex 1 and
therefore an incident edge \(1y\) (even if 1 is an endpoint). Replace
that edge by the flexible bank path with its two joining edges,
reversing the inserted path if necessary. All other vertices and
endpoints are unchanged.

\emph{Case 2: one endpoint \(a\) in the prefix, \(b\) in the bank.} Cut the bank cycle at an edge incident to \(b\), letting the
other cut endpoint be \(z\). Choose a prefix neighbor \(c\) of \(z\),
distinct from \(a\) (two choices suffice). Since all graph edges under
discussion have opposite parities, \(c\) has the same parity as \(b\);
thus \((a,c)\) is an admissible endpoint pair for the prefix. Join its
induction path to the opened bank path.

\emph{Case 3: both endpoints in the bank.}
Cut the cycle immediately before each of \(a,b\), obtaining paths
\(a\leadsto x\) and \(b\leadsto y\) ending at the respective predecessor
of the other endpoint. Choose prefix ports \(c\) adjacent to \(x\) and
\(d\) adjacent to \(y\), with \(c\ne d\) using the two choices at the
second port. They have the same parities as \(b\) and \(a\),
respectively. The prefix induction hypothesis constructs
\(c\leadsto d\); concatenate \(a\leadsto x,c\leadsto d,y\leadsto b\)
with the joining edges. The two bank arms are disjoint and cover the
bank. Prefix size \(k\ge7\) removes the exceptional orders 5 and 6 from
the induction call. For odd \(n\) the prefix also has odd size so both
chosen endpoints must be odd; the parity reasoning just given shows that
they are. The two-neighbor condition handles distinctness in that case.
Reversal handles the symmetric mixed case. These are constructive gluing
operations on distinct vertex rosters.
\end{proof}

\subsection{Direct tables and modular cycles (orders
13--5250)}\label{direct-tables-and-modular-cycles-orders-135250}

\subsubsection{Direct small orders}\label{direct-small-orders}

For orders 2--12 the finite base was independently
checked by exact subset dynamic programming: for each starting vertex,
maintain all possible final vertices of paths with each used-vertex mask
and extend across an actual prime edge. This verifies the full
classification of 572 ordered distinct endpoint pairs, including 248
positive pairs and both exceptional orders.

For orders 13--48 the downloadable certificate data store one explicit path for every unordered admissible endpoint pair. Each row is a list, with the
first and last labels, permutation property, length and prime-sum
adjacency verified by Boolean tests proved sound. It is enough to store
\(a<b\), since reversal is valid. The integer-arithmetic certificate checker verifies \textbf{7,074} unordered endpoint pairs /
\textbf{261,603} vertex entries, with no omission of a required
admissible pair and no duplicate, malformed path or nonprime consecutive
sum. This is a computation of 36 orders only. The other finite bands use
induction and certificates, not path enumeration.

\subsubsection{Three-prime modular bank}\label{three-prime-modular-bank}

Take \(n=k+2m\) with \(m\ge2\). Label paired bank vertices indexed by \(0\le i<m\) as
\[\fitdisplay{
L_i=k+1+2i,\qquad R_i=k+2m-2i,\qquad P=k+n+1 .
}\] For a stride \(0\le d<m\) with \(\gcd(m,d)=1\), run the modular
orbit \(i=s,s+d,\ldots,s+(m-1)d\pmod m\), writing \(L_i,R_i\)
successively. It is a Hamiltonian cycle of the bank if \[\fitdisplay{
P,\quad P+2d,\quad P-2(m-d)
}\] are prime: each pair sums to \(P\), and the forward jump \(R_i\) to
\(L_{i+d\bmod m}\) sums to one of the other two values according to
wrap-around. The coprime condition ensures every index is visited
exactly once and the same argument checks the wrap at the cycle's end.
This is the prime and coprimality gate in the numeric certificate; all 5,201 ordinary bank records have \(m\ge6\), and the separate order-73 record has \(m=17\). Thus no two-vertex word is used as a Hamiltonian cycle.

If two primes \(u,v\) satisfy \(n<u,v\le2k+1\) and \(u\ne v\), every
\(x\in T\) has distinct prefix neighbors \(u-x,v-x\) in \(S\). A cell of
the flexible-path menu has the form
\((d,s,\mathrm{aligned},\mathrm{rev})\). In the unaligned case, opening
the modular cycle at its first \(L_s\) gives a path from \(L_s\) to
\(R_{s+(m-1)d\bmod m}\). In the aligned case, open the pair seam (start
at \(R_s\) and finish at \(L_s\)). The reverse flag reverses this path.
Here \(s\) is taken modulo \(m\). The stored natural code \(w\) decodes
to \[\fitdisplay{
d=\left\lfloor\frac{\lfloor w/4\rfloor}{m+1}\right\rfloor,\quad
s=\lfloor w/4\rfloor\bmod(m+1),\quad
\mathrm{aligned}=\lfloor w/2\rfloor\bmod2,\quad\mathrm{rev}=w\bmod2.
}\] We check the gate at each cell's stride and primality of
\(1+\mathrm{entry}\). Its exit label \(\mathrm{exit}\) can join to \(y\)
exactly when \(\mathrm{exit}+y\) is prime. This permits an efficient
bitset union: let \(b\) have bit \(t\) equal to one exactly for primes
in the stored relevant range. Then \(b\gg\mathrm{exit}\) has bit \(y\)
iff \(\mathrm{exit}+y\) is prime. The required set is
\((b\gg1)\,\&\, (2^{k+1}-1)\), excluding bit 1 (a nonexistent edge to
the anchor itself). Take the bitwise disjunction of the exit masks over exactly those
cells whose entrance satisfies the anchor edge condition. This
disjunction must cover the required mask. The condition precisely supplies each
flexible-path witness. Thus a certificate of the base stride, ports, and
a small list of cell codes is sufficient to invoke the anchor bank
lemma.

The actual data include 5,201 ordinary numerical records (all orders
49--5250 except 73) and one special order 73. For that order
\(k=39,m=17,d=9\), and no two common primes in the short range are
required. Instead directly verify that each bank vertex 40--73 has at
least two neighbors in 1--39; exact flexible codes are \(648,651,655\).
The independent checker confirmed this, every number-theoretic test for
the other records, and exact mask coverage for \textbf{68,826} cell
codes across all 5,202 steps. It also checked the actual packed prime
table bit contents against a separately computed sieve and applied the
table used by each individual source (PSPrimeTable0300, 0530 or 0630).
The independent verifier also expands each actual base cycle and every
stored cell path, checking respectively 1,941,842 and 29,682,494 vertex
entries, all permutation, endpoint, and adjacency conditions and the
base closing edges. 

The validity conditions do not depend on the way the witnesses are found. One may use
a simple search in \(k\) and coprime strides, then set-cover style
greedy selection of cells covering the most as-yet uncovered bits. The
certificate proof is independent of the search procedure and accepts any
passing data.

\subsection{Five-prime center bands
(5251--357242)}\label{five-prime-center-bands-5251357242}

For each center prime \(P\), a band chooses \(n\) within a certified
interval \([n_0,n_1]\) and \(k=P-1-n\), so \(n=k+2m\) where
\(m=n-(P-1)/2\). The source's five-prime certificate is
\((\mathrm{lo},\mathrm{hi},P,a,b,\Delta)\) with \(a,b,\Delta>0\),
\(\Delta\le a\), \[\fitdisplay{
P-2(b+\Delta),\quad P-2b,\quad P,\quad P+2a,\quad P+2(a+\Delta)
}\] prime, and \[\fitdisplay{
\gcd(a,b)=\gcd(a+\Delta,b)=\gcd(a,b+\Delta)=\gcd(a+b,a+b+\Delta)=1.
}\] The interval arithmetic requires \(5(P-1)\le9\,\mathrm{lo}\),
\(43\,\mathrm{hi}\le25(P-1)\) and
\((P-1)/2+(a+b-1)(a+b+\Delta-1)\le\mathrm{lo}\). Thus for every covered
\(n\ge5000\), \(0.72n\le k\le0.8n\), \(k\ge7\), and \(m\) exceeds the
two-width Frobenius threshold below. The prime center is odd, hence
\(k\) has the parity of \(n\). A band may start after \(\mathrm{lo}\);
its first certified \(n_0\) need only lie inside the interval. This
harmless overlap avoids coverage gaps.

\subsubsection{Construct the bank using three kinds of
tiles}\label{construct-the-bank-using-three-kinds-of-tiles}

Put \(L=a+b\) and \(H=L+\Delta\). A directed edge between indices
\(i,j\) means \(j-i\in\{a,a+\Delta,-b,-(b+\Delta)\}\); it translates to
a physical bank edge from \(R_i\) to \(L_j\) whose sum is one of the
noncentral four primes. The three tile kinds: - A, width \(L\), stride
\(a\); - B, width \(H\), stride \(a+\Delta\); - C, width \(H\), stride
\(a\).

Each modular stride cycle spans its width by the gcd conditions. Its
wrap and nonwrap directed index jumps are in the allowed set. For each
kind mark an incoming seam and an outgoing seam as follows, with local
indices: \[\fitdisplay{
\begin{array}{c|c|c}
&\text{incoming}&\text{outgoing}\\
A &(b+\Delta-1,\Delta-1)&(b-1,L-1)\\
B &(b+\Delta-1,\Delta-1)&(L,a)\\
C &(0,a)&(b+\Delta-1,H-1)
\end{array}
}\] Each is an actual directed cycle edge and incoming and outgoing are
distinct. The possible consecutive tile types are \(A\to A\),
\(A\to B\), \(B\to C\), \(C\to B\). For adjacent tiles shift the second
diagram by the width of the first; if the outgoing edge is \(u\to v\)
and incoming next edge \(p\to q\), the two replacement jumps
\(u\to q,p\to v\) are allowed. More explicitly their differences are
\(a+\Delta\) and \(-(b+\Delta)\) in the first two links, \(a+\Delta\)
and \(-(b+\Delta)\) in \(B\to C\) and \(C\to B\) as well. Thus discard
the two marked arcs and join with these two cross arcs, making one cycle
spanning both tiles. The unused outgoing seam of the new last tile
remains available. The checker independently reconstructed all three
cycles, each marked seam and all four allowed bridges for each literal
certificate.

Since \(\gcd(L,H)=1\) and \(m\ge(L-1)(H-1)\), choose \(m=rL+sH\) for
nonnegative integers \(r,s\) (the elementary coprime two-coin theorem;
choose \(s\in[0,L-1]\) to match residue; \(m-sH\ge -(L-1)\) and is
divisible by \(L\), hence nonnegative). Use \(r\) A tiles then \(s\)
alternating B/C tiles beginning with B. Each seam replaces two disjoint cycles by a single cycle spanning their union. Induction over the linear list of tiles therefore creates one directed cycle on the full index set; no return seam from the last tile to the first is required. Replace each index \(i\) by the central aligned pair
\((L_i,R_i)\) as in the direct tables and modular cycles subsection.
This yields a physical Hamiltonian bank cycle with every pair-sum \(P\)
seam still present. If \(k\) is odd, reverse the cyclic word and swap
pair orientations so the even member is always second. This is just a
choice of representation of the same undirected bank cycle.

The common prime ports are checked at the last order \(\mathrm{hi}\) of
the interval: \[\fitdisplay{
\mathrm{hi}<u,v\le2(P-1-\mathrm{hi})+1,\qquad u\ne v.
}\] As \(n\) increases, \(k\) decreases; this strongest endpoint
condition implies the same two-neighbor property throughout the band.

\subsubsection{Only one anchor exposure needs checking per
center}\label{only-one-anchor-exposure-needs-checking-per-center}

With \(n_0\) its first actual order and \(k_0=P-1-n_0\), the certificate
supplies for every even \(v\in[1,k_0]\) two primes \(p,q\) with
\[\fitdisplay{
1+k_0<p\le1+n_0,\qquad p+q=P+1+v.\tag{A}
}\] For any \(n\ge n_0\) with the same \(P\) we have \(k\le k_0\), so
(A) remains true for every even \(v\le k\), with the widened interval
\(1+k<p\le1+n\). Put \(t=p-1\), an even bank vertex. Its aligned seam
connects it to \(P-t\); opening this seam (and orienting appropriately)
gives a bank path from \(t\) to \(P-t\). The joining sums \(1+t=p\) and
\(P-t+v=q\) are prime. Every genuine neighbor \(v\ne1\) of anchor 1 is
even, so this gives the anchor exposure and applies the general anchor
lemma for all pairs. The checked proofs cover the case when the anchor
itself is a prescribed endpoint.

\subsubsection{\texorpdfstring{Shared Goldbach windows rather than
enumerating all
\(n\)}{Shared Goldbach windows rather than enumerating all n}}\label{shared-goldbach-windows-rather-than-enumerating-all-n}

Certificate (A) can be checked via bit shifts of one prime mask. If
\(P_0,Q_0,D,N\) are integer window parameters and
\(\mathcal D\subset[0,D]\) is a finite list, certify \(2(P_0-d)+1\)
prime for every \(d\in\mathcal D\). Let \(Q\) be a bitset of certified
second primes, bit \(i\) indicating \(2(Q_0+i)+1\) prime. Then
\[\fitdisplay{
\bigvee_{d\in\mathcal D}(Q\gg d)\quad\&\quad(2^N-1)=2^N-1
}\] implies each \(0\le j<N\) has \(d\in\mathcal D\) with bit \(d+j\) of
\(Q\) set. The corresponding prime pair sums to \(2(P_0+Q_0+j+1)\).
Check that its first prime is within each sharing center's required
interval, and that every required \(v\) has
\[
j=\frac{P+1+v}{2}-P_0-Q_0-1\in[0,N-1].
\]
This provides (A) at each threshold; the widening argument supplies every
subsequent order in the band. The actual second-prime bitsets are formed
by shifted OR of smaller chunks with independently certified bits. The
independent checker reconstructs the exact stored chunks at their base
and shift, confirms every set bit against an independent sieve, and
checks all coverage equalities.

The actual archive contains 100 anchor bands, of which the first 97
cover the needed interval 5251--357242; the final needed band extends
past the cutoff and three further bands are harmless imported source.
The 23 shared Goldbach windows cover 1,177,372 window positions
(counting across windows); the actual 52 chunks have 210,843 certified
set bits. All 100 stored arithmetic, tile, port and exposure
records were independently rechecked; this proves the numeric side of
the same source path, not an extrapolation from sampled orders. The
graph construction and generic threshold-to-band lemma are already in
checked Lean sources.

\subsection{Large finite bridge from two reflection-strip certificate
grids}\label{large-finite-bridge-from-two-reflection-strip-certificate-grids}

At a center \(p\) with the six primes \[\fitdisplay{
p-12,p-4,p,p+2,p+6,p+12,
}\] the reflection-strip construction in Section~\ref{sec:combinatorial} gives
a laceable even suffix depending on \(k=p-1-n\) and \(n\), provided
\(20\le(n-k)/2\). Define the integer center interval \[\fitdisplay{
\operatorname{lo}(p)=\left\lceil100(p-1)/190\right\rceil,\qquad
\operatorname{hi}(p)=\left\lfloor100(p-1)/106\right\rfloor.
}\] For each center require \((p-1)/2+20\le\operatorname{lo}(p)\). If
\(n\) lies in the interval, then \(6n\le100k\le90n\), \(n-k\) is even,
\(7\le k<n\), and \(n-(p-1)/2=(n-k)/2\ge20\). For a chain of centers
\(p_i\), check \(\operatorname{lo}(p_{i+1})\le\operatorname{hi}(p_i)+1\)
and \(\operatorname{hi}(p_i)\le\operatorname{hi}(p_{i+1})\). The first
and last endpoints then cover the entire target interval by integer
interval induction. This proves a universal range property from finitely
many intervals.

Lemma~\ref{lem:glue} needs each prefix vertex
to have two distinct neighbors in the suffix, and each suffix vertex to
have two distinct neighbors in the prefix. It is enough to supply two
primes in each interval \[\fitdisplay{
(x+k,x+n]\ (1\le x\le k),\qquad (x,x+k]\ (k<x\le n).
}\] The two ratios required by a single grid condition hold uniformly:
for the first interval \(20(x+k)\le19(x+n)\) follows from
\(x\le k\le .9n\), and for the second \(20x\le19(x+k)\) follows from
\(x\le n\) and \(k\ge .06n\). Subtracting \(x\) from each prime gives
the two distinct physical neighbors in the intended shore. No individual
range of graph vertices is enumerated for these inequalities.

To certify two primes in \textbf{every} such interval, store ordered
prime pairs \((u_i,v_i)\) with \(u_i<v_i\) and \[\fitdisplay{
u_i<u_{i+1},\qquad 19v_{i+1}\le20u_i.
}\] For every \(a\) with \(u_0\le a<u_{\rm last}\), select the unique
interval \(u_i\le a<u_{i+1}\). If \(20a\le19b\), then
\(a<u_{i+1}<v_{i+1}\le20u_i/19\le b\). Thus the next pair supplies two
primes in \((a,b]\). The strict upper
endpoint \(a<u_{\rm last}\) is essential. In our application \(a\ge k\)
and \(a<2n\) for either shore. The chosen grid starts before the least
such \(a\) and ends at or beyond twice the largest order in its band, so
every query is covered.

The verified certificate counts and coverage are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.2700}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1100}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1200}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1800}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.2200}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
family
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
covered orders
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
centers
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
ordered prime pairs
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
first prime-pair left
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
last prime-pair left
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
lower & $357243$--$301705525$ & 13 & 202
& 21433 & 632701967 \\
upper &
$301705526$--$B$
& 68 & 795 & 17998081 & $p_{\rm last}$ \\
\end{longtable}

The final upper-family prime-pair left endpoint is \(p_{\rm last}=6424189304133793607581697\). For the lower centers, first \(678761\), last \(480633761\), interval
union covers 357243--453428075. For the upper family first
\(465037751\), last \(3383447712044273159578991\), interval chain covers
244756711--3191931803815352037338669. The chosen band starts later than
the first upper interval, so the grid lower endpoint condition holds.
The minimum adjacent prime-pair inequality slack \(20u_i-19v_{i+1}\) is
only 3 (lower) and 1 (upper), making exact integer rather than floating
calculations important. All 81 centers satisfy the six primality
conditions and size condition, and all 997 prime pairs have distinct
prime entries, strictly increasing left ends, exact adjacency overlap,
and correct boundary coverage. 

\subsubsection{Complete primality certificates, not Miller--Rabin
candidates}\label{complete-primality-certificates-not-millerrabin-candidates}

For any needed large prime \(p\), a Lucas certificate consists of \(a\)
and the complete prime factorization \(p-1=\prod q_i\) (with
multiplicities), with \(p>1\), \(\gcd(a,p)=1\),
\(a^{p-1}\equiv1\pmod p\), and \(a^{(p-1)/q}\not\equiv1\pmod p\) for
each distinct prime factor \(q\). These conditions force the
multiplicative order of \(a\bmod p\) to be \(p-1\). Its order divides
\(\varphi(p)\); \(\varphi(p)\le p-1\) with equality only for prime
\(p\). Thus \(p\) is prime. Factors are strictly smaller and
authenticated recursively, down to elementary small primality proofs.
The smooth certificates compactly store \(p-1=2^k\prod L\) and include
the factor 2's order test separately.

All modular powers can be evaluated by binary modular exponentiation
with bounded-size intermediates. The independent verifier rechecks the
archived literal factor lists, products, gcd, all powers and the
primality of every small factor. It checked 3,936 Lucas/smoothLucas
witness nodes in the two grid families including recursively needed
factors, and 1,075 distinct elementary small primes. It is
deterministic, with no reliance on probable primality. The Lucas primality criterion and its compact power-of-two variant
certify every prime in the lists. The
independent script matches the declared numeric prime targets and checks
every literal modular witness, rather than finding different primes or
factors. The checker also tests corrupting a prime factorization. The exact primality and overlap
conditions are what matter, not how the search found these lists.

Finally the reflection strip and Lemma~\ref{lem:glue} invoke smaller-order induction on \(k\) and yields the desired
path at each \(n\) in both ranges. With the direct and anchor-bank
families, this proves the finite induction step up to \(B\). This is a
compact interval-coverage method, not approximately \(3.19\times10^{24}\) separate graph instances.

\subsection{Integer-arithmetic cross-check}
A separate integer-arithmetic routine parsed the literal finite
certificate families in the Lean source and checked the anchor ranges,
modular path expansions, grid boundaries, primality certificates and
endpoint conditions. It covered the entire finite-data partition
through \(B\), including subset dynamic programming for orders 2--12.
The accompanying supplementary program \texttt{verify\_finite.py}
reads the immutable public source archive, using the SHA-256 in
Section~\ref{formal-verification}. It checks the actual source tables,
not a separately exported unrelated table. Its integer-only checks
are: (i) base subset dynamic programming; (ii) exact direct paths;
(iii) modular bank masks and expanded cyclic words; (iv) five-prime anchor
bands, shared prime windows, and the exact primality witnesses; and
(v) overlap and coverage of the two center/grid chains.
In particular the verified counts are 7,074 direct paths, 5,201 ordinary
bank records plus the special order 73, 68,826 flexible cell codes,
97 active anchor bands, 3,936 Lucas-type prime certificates,
81 reflection centers, and 997 ordered prime pairs. These finite
predicates imply Proposition~\ref{prop:finite} using
Lemmas~\ref{lem:bank}, \ref{lem:glue} and \ref{lem:strip}; the checker
implements the numerical tests in those predicates.

\section{Large-order all-pairings theorem: weighted cuts, routing and
absorption}\label{large-order-all-pairings-theorem-weighted-cuts-routing-and-absorption}\label{sec:weighted}

We now prove Proposition~\ref{prop:weight}. We use a quantitative
directed-cycle argument based on the absorption method of
Lo and Patel~\cite{LoPatel18}; the hypotheses and constants below are
specialized to the prime-weight matrix, including the single-row edit
needed for odd orders. The proof proceeds through a cut inequality,
exact-length routing, a family of disjoint absorbing ports, and a
long-cycle factor.

\subsection{Statement and weight
normalization}\label{statement-and-weight-normalization}

Let \(m\ge 2^{40}\), \(O_i=2i+1\), \(E_i=2i+2\) for \(0\le i<m\). Let
\(o=O\), or obtain \(o\) by replacing one coordinate of \(O\) with
\(2m+1\). For \textbf{every} permutation \(p\) of these indices we seek
a spanning directed cycle in the loopless relation \(R(i,j)\iff i\ne j\)
and \(o_i+E_{p(j)}\) prime. The endpoint transfers in Section~\ref{sec:combinatorial} then apply. Neither \(p\) nor the replaced coordinate is
restricted.

Assume the two real estimates in Proposition~\ref{prop:weight}, with centered
operator constant 1.19 and prime-log prefix error \(m/500\). Put
\(h=\lfloor\log_2 m\rfloor\) and \(L=\lceil .694(h+3)\rceil\). Since
\(4m+1\le2^{h+3}\), \(\log(4m+1)\le L\). Round each prime logarithm down
to a nonnegative rational \(\widetilde w(n)\), within \(1/1000\), and take zero at
nonprimes. The original \(m\times m\) matrix \(P_{ij}=\widetilde w(O_i+E_j)\) obeys
\[\fitdisplay{
\left|\sum_j(P_{ij}-2)\right|,\quad
\left|\sum_i(P_{ij}-2)\right|\le m/100.
}\] For an odd integer \(u\in[1,4m+1]\), let
\(Q(u)=\sum_{3\le t\le u,\ t\ {\rm odd}}\widetilde w(t)\).
For \(u\ge3\) the difference between \(\vartheta(u)\) and \(Q(u)\)
lies between zero and \(\log2+(2m+1)/1000\).
Consequently
\[
 |Q(u)-u|\le m/500+\log2+(2m+1)/1000\le m/200 .
\]
At \(u=1\) use \(Q(1)=0\), so the same bound holds.
Every original row or column, and every physically replaced row,
sums a window of \(m\) consecutive odd integers, from some
\(u+2\) to \(u+2m\) where both endpoints of the prefix difference
lie in \([1,4m+1]\). Its sum is \(Q(u+2m)-Q(u)\), proving the
claimed \(m/100\) deviation from \(2m\).

Rounding adds at most \(.001m\|x\|_2\|y\|_2\) to a bilinear form by
Cauchy--Schwarz on the two \(\ell^1\) norms. Thus the centered zero-sum
constant may safely be relaxed to \(6/5\). For indicators of shores
\(F,T\) of sizes \(f,t\), center them at \(a=f/m,b=t/m\); the resulting
centered sum is bounded by \[\fitdisplay{
(6/5)\sqrt{ft(m-f)(m-t)}.
}\] The same bounds apply to \(W_{ij}=P_{i,p(j)}\); a permutation
preserves both the mean-zero condition and norm. Use this
\textbf{unmodified} matrix in cut estimates. In passing from \(W\) to
\(R\), at most \(2m\) entries can be lost (one odd row and the
diagonal), all of weight at most \(L\). Accordingly,
\(\sum_{F\times T}W_{ij}\le L(e_R(F,T)+2m)\).

Actual physical row masses are within \(m/100\) of \(2m\) even for the
replaced row (one more valid odd-prefix window). Column mass can lose at
most \(L\le m/100\) under that edit. Thus both masses are at least
\(1.97m\); removing the diagonal costs at most another \(L\). Hence each
in- and out-degree is at least \(1.9m/L\). Each out-degree is at most
\(u=\lfloor5m/L\rfloor\). For this last bound use
\(T_0=2^{3\lfloor h/4\rfloor}\). For $h\ge40$ write $h=4q+r_0$,
$0\le r_0<4$. Then $L\le .694(h+3)+1\le4q$ and $4q\le2^q$ for
$q\ge10$ (the latter follows by induction), giving $LT_0\le 2^{h}\le m$.
Also $\log T_0\ge 2.079q$ and
$.61L\le .61(.694(4q+6)+1)<2.079q$ for $q\ge10$.
Distinct even labels make the row's prime sums
distinct. At most \(T_0\) are below \(T_0\), and each larger prime
contributes at least \(.6L\) to the mass, which is at most \(2.01m\).
The resulting \(L\deg^+\le m+2.01m/.6<5m\).

\subsection{Two quantitative cut
bounds}\label{two-quantitative-cut-bounds}

\begin{lemma}[Weighted cuts]\label{lem:cut}
For subsets \(F,T\) of cardinalities \(f,t\), the unedited weight
matrix satisfies
\[
 \sum_{i\in F,\,j\in T}W_{ij}\ge
 1.97ft-1.2\sqrt{ft(m-f)(m-t)} .
\]
In the physical directed graph the mass lost to the diagonal and replaced
row is at most \(2mL\). In particular:
\begin{enumerate}
\item If \((m-f)(m-t)\le(5/2)ft\), \(f,t\ge D\),
      \(40Lq\le D\) and \(80Lm<D^2\), then
      \(e_R(F,T)>q\max(f,t)\).
\item If \(D\le m/2\), \(f,t\ge D\), \(f+t\ge m-e\),
      \(e\le D/16\), \(4Lq\le D\), and \(8Lm<D^2\), then
      \(e_R(F,T)>qf\).
\end{enumerate}
\end{lemma}
\begin{proof}
Write the cut of \(W-2J\) by expanding the centered indicators:
\[\fitdisplay{
\begin{aligned}
\sum_{F\times T}(W_{ij}-2)
={}&\langle1_F-a\mathbf1,(W-2J)(1_T-b\mathbf1)\rangle\\
&+b\sum_{i\in F,j}(W_{ij}-2)
+a\sum_{i,j\in T}(W_{ij}-2)-ab\sum_{i,j}(W_{ij}-2).
\end{aligned}
}\] Write \(d_j=\sum_i(W_{ij}-2)\). The last two terms combine to
\[\fitdisplay{
a\left((1-b)\sum_{j\in T}d_j-b\sum_{j\notin T}d_j\right)\ge-\frac{2ab(1-b)m^2}{100}.
}\] The row contribution is at least \(-abm^2/100\). Thus the total
marginal loss is at most \(ft(3-2b)/100\le3ft/100\), and \[\fitdisplay{
\sum_{F\times T}W_{ij}\ge1.97ft-1.2\sqrt{ft(m-f)(m-t)}.
}\] If \((m-f)(m-t)\le(5/2)ft\), this exceeds \(ft/20\), since
\(1.2\sqrt{5/2}<1.9\). If both shores have size at least \(D\),
\(40Lq\le D\), and \(80Lm<D^2\), the edit-loss upper bound implies both
\(e_R(F,T)>fq\) and \(e_R(F,T)>tq\). In fact \(fqL\le ft/40\) and
\(2Lm<ft/40\); their sum contradicts the lower bound if \(e_R\le fq\).
The argument for \(tq\) is symmetric in the shore sizes (the matrix need
not be symmetric).

For near-complement shores with \(D\le m/2\), \(f,t\ge D\),
\(f+t\ge m-e\), \(e\le D/16\), at least one shore is at least \(m/3\),
so \(ft\ge Dm/3\ge4em\). Then \((m-f)(m-t)\le ft+em\le(5/4)ft\). The
centered lower bound is stronger than \(ft/2\). If \(4Lq\le D\) and
\(8Lm<D^2\) it gives \(e_R(F,T)>fq\) by the same edit-loss argument.
These two strictly positive surplus estimates are used for exact-length
routing and cycle-factor repair respectively. Neither asserts an edge
between all small sets.
\end{proof}

\subsection{Uniform routing with arbitrary orientation
schedule}\label{uniform-routing-with-arbitrary-orientation-schedule}

Set \(D_0=\lfloor m/(4L)\rfloor\), \(p_*=\lfloor m/(2L)\rfloor\),
\(z=\lfloor D_0/32\rfloor\),
\(K=4(\lfloor(2\lfloor\log_2 L\rfloor+6)/4\rfloor+1)\), and \(j=K/4\).
\begin{lemma}[Uniform routing]\label{lem:routing}
For any pool \(U\) missing at most \(z\) vertices and distinct endpoints
\(a,b\notin U\), there is a simple path of exactly \(K\) interior
vertices in \(U\), following any prescribed direction for each
successive edge.
\end{lemma}
\begin{proof}

The integer schedule is \[\fitdisplay{
H_i=\min\{m-D_0-\lfloor D_0/2\rfloor,\lfloor m2^{i-1}/(2L+2^{i-1})\rfloor\}.
}\] For \(1\le i\le K\) the target is at least \(D_0\), first at most
\(p_*\), last \(m-D_0-\lfloor D_0/2\rfloor\). For actual deletion
\(z'\le z\), the verified schedule inequalities give \[\fitdisplay{
H_i\ge D_0,\quad B_i=m-z'+1-H_{i+1}\ge D_0,\quad
(m-H_i)(m-B_i)\le(5/2)H_iB_i .
}\] Here \(H_{i+1}\le m-z'\); the logistic relation used is
\((m+H_i+1)H_{i+1}\le2m(H_i+1)\), obtained by doubling the odds
\(2^{i-1}/(2L)\) with integer truncation. Parameter \(m\ge32768 L^3\)
ensures \(40LK\le D_0\), \(80Lm<D_0^2\), and degrees after deletion at
least \(p_*\).

Reachable endpoint sets for simple walks of \(i\) interior vertices
start with at least \(p_*\). Fix a witness walk for each reached
endpoint. If fewer than \(H_{i+1}\) endpoints are reachable at the next
stage, its complementary pool shore has size at least \(B_i\). Choose
exactly $f=H_i$ reached endpoints and exactly $B_i$ vertices in that
complement. Every relevant edge from a chosen endpoint into the chosen
complement must land on a vertex already in its witness, of which there
are at most $i$. This allows at most $fi$ edges, contradicting the
first strict cut bound.
The transposed orientation is valid because the wide cut gives both
\(fi\) and \(ti\) surplus bounds. At the last step \(H_K+p_*>m-z'\)
forces a reachable endpoint with the final edge to \(b\). This gives a
simple path, not just a walk.
\end{proof}

\subsection{Choose disjoint ports and a small absorbing
cycle}\label{choose-disjoint-ports-and-a-small-absorbing-cycle}

Let \(d=\lfloor3m/(2L)\rfloor\), \(r=L^2(20L+2(h+1))\), and \(c=20L\). A
port \((a,b)\) is an ordered pair of distinct vertices. It hits a
requested endpoint pair \((x,y)\) if \(a\to x,y\to b\), with no endpoint
collisions. \begin{lemma}[Port covering]\label{lem:ports}
There exist \(r\) pairwise vertex-disjoint ports such that every ordered
request of distinct endpoints is hit at least \(c\) times.
\end{lemma}
\begin{proof}
During the greedy selection, forbid used
vertices and \(x,y\); the semidegree lower bound \(d+2r+3\le1.9m/L\)
leaves at least \(d\) possible first vertices and at least \(d\)
possible distinct second vertices for the given request. Thus at least a
\((d/m)^2\) fraction of all available ordered ports hits it.

Use a deterministic averaging potential
\(\Phi=\sum_{x,y}2^{-\#\text{hits}(x,y)}\). Average over the nonempty
set of ordered available distinct pairs. Each request has at least
\(d^2\) hitting pairs: after forbidding the used vertices and both
requested endpoints, its first-port choice set has size at least \(d\)
and its second-port choice set has size at least \(d+1\), so forbidding
the already chosen first port leaves at least \(d\). The total number of
ordered available pairs is at most \(m^2\). The average contribution of
each request to the new potential is therefore at most its old
contribution times \(1-\tfrac12(d/m)^2\). Summing the averages over all
requests proves that one available choice attains at most that total.
The chosen pair is appended and both of its vertices are removed from
the set of future choices. This proves the deterministic potential
decrease without assuming independence of successive choices. After
\(r\) choices, \[\fitdisplay{
\Phi\le m^2(1-\tfrac12(d/m)^2)^r<2^{-(c-1)}.
}\] For the strict bound put \(N=L^2\). The arithmetic check gives
\(N d^2\ge2m^2\). For \(a_0=\tfrac12(d/m)^2\in[0,1]\), the elementary
inequality \((1-a_0)^N(1+Na_0)\le1\) follows by induction, giving decay
by at least a factor two per block of \(N\) choices. There are at least
\(c-1+2(h+1)+1\) such blocks. As \(m<2^{h+1}\), the strict displayed
inequality follows. If a request had at most \(c-1\) hits its individual
contribution would contradict this potential bound.
\end{proof}

\begin{lemma}[Absorbing cycle]\label{lem:absorber}
There is a directed cycle on at most \(z\) vertices containing all selected ports as ladder endpoints, which can simultaneously absorb one disjoint fresh directed path per used port when that port hits the endpoints of the path.\end{lemma}
\begin{proof}
For each chosen port \((a,b)\) route an alternating path with \(4j\)
interior vertices; the directions alternate forward, backward, forward,
etc. Peel two vertices from each end, obtaining an outer layer with
\(a\to u,c'\to u,v\to d',v\to b\) and an inner frame between \(c',d'\).
Recursively give each layer a fresh directed bridge \(u\leadsto v\) with
\(K\) interior vertices. The base inner frame is a single directed edge.
Thus the frame decomposes into \(j+1\) directed rung paths. If the outer
rung \(a\to u\leadsto v\to b\) is replaced by any path from \(a\) to
\(b\) with fresh interior, move its former interior to the inner rung,
using \(c'\to u\leadsto v\to d'\), and recursively move that rung's
interior further inward. The final single-edge rung accepts the last
displacement. All original vertices are preserved, and the new payload
is included exactly once; every rung retains its endpoints. For
precision, write the ordered rung interiors as
\(B_1,\ldots,B_j,\varnothing\) and the corresponding endpoint pairs as
\((a_i,b_i)\) for \(1\le i\le j+1\). At layer \(i\), \(B_i\) consists of
the two alternating-frame vertices and a directed bridge between them;
besides \(a_iB_i b_i\) the chain \(a_{i+1}B_i b_{i+1}\) is valid by the
two inward-directed frame edges. For a legal incoming payload \(X\)
between \(a_1,b_1\), replace the rung interiors in order by
\(X,B_1,\ldots,B_j\). The endpoints of each rung are unchanged, and the
displayed interior lists are a permutation of the original interiors
together with \(X\). This proves both legality and the exact support
identity. The empty-layer base has the single original edge and accepts
any legal payload. At construction time all rung endpoints and bridge
interiors are disjoint, and the fresh-payload condition prevents
duplicate vertices after replacement.

Connect all rung paths with fresh directed bridges of \(K\) interior
vertices including the closing bridge. The exact absorbing cycle has
\[\fitdisplay{
r(4j+2+jK+(j+1)K)=r(4j+2+(2j+1)K)
}\] vertices. The arithmetic budget makes this at most \(z\), so all
recursive routing calls can avoid the other reserved endpoints and
earlier interiors. The disjoint port choices themselves need not be
arcs. Their frames supply the directed paths. Choosing any one fresh
payload per used port gives a spanning cyclic replacement after
reconnecting the same rung endpoints.
\end{proof}

\subsection{Cycle factor on the remaining vertices and
allocation}\label{cycle-factor-on-the-remaining-vertices-and-allocation}

Set \(S_0=\lfloor m/(4L^2)\rfloor\) and \(s=S_0+1\). The remaining
vertex set \(A\) misses at most \(z\) vertices. \begin{lemma}[Long cycle factor]\label{lem:factor}
The induced digraph on \(A\) has a cycle factor all of whose cycles have
length at least \(s\).
\end{lemma}
\begin{proof}
First obtain a cycle factor by Hall's theorem, then repair cycles in
minimum-length order. More precisely the parameters are
\(D=d,G=\lfloor d/64\rfloor,Q=\lfloor m/G\rfloor+1,S=S_0\). The
near-complement cut lemma with trace exclusion \(q=S+Q\) gives strict
edge surplus whenever \(F,T\subset A\), \(f,t\ge D\), and
\(|A|\le f+t+S+G\). The parameter requirements are \(2D\le m\),
\(16(z'+S+G)\le D\), \(4L(S+Q)\le D\), \(8Lm<D^2\), \(m<D+QG\),
\(D+S+z'\le1.9m/L\) for actual deletion \(z'\le z\). These conditions are verified by the parameter estimates below.

\textbf{Initial Hall matching.} For every nonempty \(F\subset A\) of
size \(f\le m/20\), both out- and in-neighborhoods in \(A\) contain more
than \(2f\) vertices. For \(f\le20\) this follows from residual
semidegree \(>40\). Otherwise remove the one changed row on the outward
side (not needed for the transposed matrix), leaving \(G\) of size
\(g\ge f-1\ge20\). If \(T\) is a neighborhood of size at most \(2f\),
then \(t\le2.1g\). The centered expansion of the cut, now using both
marginal upper bounds, gives \[\fitdisplay{
\sum_{G\times T}W_{ij}\le2.03gt+1.2m\sqrt{gt}\le 1.96mg,
}\] where \(g\le m/20\), \(t\le2.1g\), and
\(2.03(2.1/20)+1.2\sqrt{2.1}<1.96\). Full row mass is at least
\(1.99mg\), leaving at least \(.03mg\) outside \(T\). But every nonzero
entry outside \(T\) is in an excluded column: a deleted vertex, the
diagonal, or (in the transposed case) the changed coordinate. There are
at most \(z'+2\) such entries per row and \(L(z'+2)<.03m\).
Contradiction. This proves both expansion claims.

If Hall fails for some \(F\subset A\), write \(T=A\setminus N^+(F)\), so
\(T\) is nonempty, there are no arcs from \(F\) to \(T\), and
\(f+t>|A|\ge.995m\). If either shore has size at most \(m/20\), its
corresponding expansion already contradicts this. Otherwise
\(f,t\ge m/20\), \(ft\ge m^2/40\) (if either shore is at least \(m/2\)
multiply by the other lower bound; if both are smaller they both exceed
\(m/3\)). Thus \((m-f)(m-t)\le(5/4)ft\). The near-complement mass lower
bound gives at least \(ft/2\ge m^2/80>2Lm\) because \(160L<m\). A zero
cut after edits would have mass at most \(2Lm\), contradiction. Hall
gives a permutation of \(A\) supported by directed arcs; its orbits are
the initial directed cycle factor.

\textbf{Raise the minimum cycle length.} Open a shortest cycle of length
\(\ell\le S\) into a seed path (keep the whole seed as a fixed prefix),
with initial origin \(x\) and tail \(y\). A state consists of this seed
followed by an extra path, and a family of disjoint cycles covering all
vertices not in the path. Two legal paid moves use an arc from the
current tail to a target \(v\):

\emph{External move.} If \(v\) belongs to a remaining cycle,
rotate the stored cycle to start at \(v\), append the whole opened
cycle, and remove it from the family.

\emph{Internal move.} If \(v\) lies in the extra path
and the suffix beginning at \(v\) has length greater than \(\ell\),
detach that suffix as a closed cycle by adding the arc from the current
tail to \(v\). Its predecessor becomes the new tail. Require that some
extra vertex remains before \(v\); the seed stays unchanged.

In each move exactly one incoming predecessor coordinate (that of \(v\))
changes: external append changes it from the old last vertex of the
opened cycle to the current tail, and internal detach changes it from
the preceding path vertex to the current tail. Free cycle rotations
change no directed edge. Every paid move preserves the vertex partition
and directed legality, leaves a nonempty extra path, preserves the lower
bound \(\ell\) on all residual cycles and does not increase their number
of length \(\ell\). After at most \(i\) paid moves only \(i\) incoming
predecessor coordinates may differ from their initial values.

Let \(F_i\) be the set of tails attainable after between one and \(i\)
paid moves. These are nested. At least \(D\) vertices are out-neighbors
of the initial tail outside the seed; their original predecessors in the
cycle factor are distinct and lie outside the seed, and the first move
reaches each of them. Thus \(|F_1|\ge D\). If no closing arc to \(x\) is
attained through depth \(Q+1\), there are at least \(D\) outside-seed
in-neighbors of \(x\) not in any \(F_{i+1}\) (by the residual degree
bound). Put \(B=A\setminus(\text{seed}\cup F_{i+1})\), and let \(T\) be
the original successors in the cycle factor of \textbf{all} vertices of
\(B\). Original successors give an injection on the vertices outside the
seed, so \(|T|=|B|\ge D\) and every \(v\in T\) has original predecessor
not in the seed and not in \(F_{i+1}\).

For every reached tail \(a\in F_i\), fix its witnessing state. An edge
\(a\to v\) to \(T\) is usable unless its target predecessor has changed,
or \(v\) belongs to the last \(\ell\) extra-path vertices (a suffix too
short to detach). Indeed an unchanged predecessor is the original
predecessor \(w\) outside the seed. A target in the fixed seed cannot
have a predecessor outside the seed, and neither can the first vertex of
the extra path: its current predecessor is the last seed vertex. Then a
target outside the path is handled by free rotation plus external
append, and one on an early extra-path position other than the first by
the internal move. In either case the new tail is precisely the original
predecessor \(w\), contradicting its absence from \(F_{i+1}\).
Consequently at most \(i+\ell\) targets in \(T\) are blocked per row of
\(F_i\). If \(|F_{i+1}|\le|F_i|+G\), the complement count implies
\(|A|\le|F_i|+|T|+\ell+G\), so the strict near-complement cut forces
\emph{more} than \(|F_i|(S+Q)\ge|F_i|(\ell+i)\) edges for \(i\le Q\).
Contradiction. Thus \(|F_{i+1}|>|F_i|+G\). Iteration through \(i=Q\)
contradicts \(D+QG>|A|\).

A reached tail therefore has a closing arc to the seed origin. Add it:
the new completed cycle contains the seed and a nonempty extra path, so
has length \(>\ell\). No residual cycle has length less than \(\ell\),
and the count of cycles of length \(\ell\) strictly decreases compared
with the original factor (the original seed cycle was removed). Finite
descent eliminates all cycles at the current minimum length, then
induction on the minimum length up to \(S+1\) gives the claimed factor.
\end{proof}

For each residual cycle consider all its possible first vertices \(x\);
opening its predecessor edge at \(x\) determines last vertex \(y_x\).
Each first vertex has at least \(c\) hitting ports. A fixed port
\((a,b)\) hits at most \(u\) of these first vertices across all disjoint
cycles, because all must be out-neighbors of \(a\). Given any collection
\(S\) of \(t\) cycles, let \(V(S)\) be their union and let \(N(S)\) be
the ports hitting at least one possible first vertex of a cycle in \(S\)
with that cycle's determined last vertex. Count the incidences \((x,p)\)
with \(x\in V(S)\) and \(p\) hitting \((x,y_x)\). Since the cycles are
disjoint and each has at least \(s\) vertices, there are at least
\(c|V(S)|\ge cst\) incidences. Each port in \(N(S)\) contributes at most
\(u\), by its first vertex's out-degree, so \(u|N(S)|\ge cst\ge ut\).
Because \(u>0\), Hall's theorem applies to the cycle-to-port relation
and assigns an injective port to each cycle. This counts possible
starting vertices, not independently selectable start/end pairs; the
cycle predecessor fixes the end. Cut each cycle at the chosen first
vertex and insert the resulting directed path into its assigned port's
ladder. All interiors are disjoint from the absorber and each other. The
swap lemma therefore yields a single directed Hamiltonian cycle. This argument works for every original permutation and the single
odd-label replacement. Lemmas~\ref{lem:balanced} and~\ref{lem:odd}
therefore prove Proposition~\ref{prop:weight}, using the perfect
matching and surplus neighbor furnished by Bertrand's postulate.

\subsection{Numerical parameter inequalities}\label{numerical-budget-ledger}

The source proves \(800L^6\le m\) for \(m\ge2^{40}\). For integer
\(h\ge40\), check the initial value \(800L(40)^6\le2^{40}\);
\(L(40)=30\). A step of \(h\) increases \(L\) by at most 1 and
\(16L(h+1)\le17L(h)\); \(17^6\le2\cdot16^6\). Therefore the inequality
propagates by induction. Also \(h\le2L\) and \(r\le25L^3\), so
\(32L^3r\le m\). These bounds prove all routing and port/carrier
budgets, including \(r(4j+2+(2j+1)K)\le z\), \(2r+3\le m\),
\(2m^2\le L^2d^2\), \(d\le m\), \(d+2r+3\le1.9m/L\), \(u\le20Ls\).

\subsubsection{Integer estimates for the large
graph}\label{integer-estimates-for-the-large-graph}

These are floor-based estimates, applicable to every integer \(m\) in
the claimed range. From \(32L^3r\le m\) and \(r\ge1024\) get
\(32768L^3\le m\), hence in particular \(60L\le m\). As \(L\ge30\),
\(d=\lfloor3m/(2L)\rfloor\) satisfies \(d\le m\) and \(10m\le7Ld\) (use
\(3m<2L(d+1)\) and \(14L\le m\)). Squaring then gives
\(2m^2\le L^2d^2\). Since \(320Lr\le32L^3r\le m\), we get \(2r+3\le m\)
and \[\fitdisplay{
10L(d+2r+3)\le 15m+20Lr+30L<19m .
}\] For routing cost \(C=4j+2+(2j+1)K\), note \(4C=2K^2+8K+8\). For
\(L\ge32\), if \(v=\lfloor\log_2L\rfloor\ge5\), then \(8(v-1)\le2^v\) by
induction and \(K\le2v+10\). The sharper integer inequality \(8K\le5L\)
follows since \(16v+80\le40(v-1)\le5L\) for \(v\ge5\). Substituting in
\(4C\) gives \(4C\le L^2\) for \(L\ge32\); the inequality is checked
directly at \(L=30,31\). Consequently \(128LCr\le32L^3r\le m\) and the
carrier cost \(Cr\le\lfloor m/(128L)\rfloor=z\). Finally
\(u=\lfloor5m/L\rfloor\le20L(\lfloor m/(4L^2)\rfloor+1)=20Ls\).

For the long-factor arithmetic, \(m\le LD\) with \(D=d\), hence
\(D\ge32768L^2\). Also \(D\le128G\) with \(G=\lfloor D/64\rfloor\),
giving \(Q=\lfloor m/G\rfloor+1\le129L\) and \(m<QG\). Using
\(S=\lfloor D/(6L)\rfloor=\lfloor m/(4L^2)\rfloor\) and \(z'\le z\)
gives \(128z'\le D\), \(32S\le D\), \(64G\le D\) and therefore
\(16(z'+S+G)\le D\). As \(6LS\le D\) and \(Q\le129L\),
\(4L(S+Q)\le2D/3+516L^2\le D\). Further \(8Lm\le8L^2D<D^2\). The degree
inequality follows from \(2LD\le3m\), \(32LS\le m\), and
\(128Lz'\le m\). For the initial Hall conditions use \(200z'\le m\)
since \(L\ge30\), \(L(z'+2)\le m/128+2L<.03m\), and \(160L<m\) and
\(D>40\), both immediate from \(m\ge32768L^3\). This accounts for the
arithmetic side of the residual cycle construction without an asymptotic
approximation.

\subsubsection{Exact arithmetic for the routing
schedule}\label{exact-arithmetic-for-the-routing-schedule}

For this lemma write \(D_0=\lfloor m/(4L)\rfloor\),
\(p_*=\lfloor m/(2L)\rfloor\), \(z'\le z=\lfloor D_0/32\rfloor\), and
\(U=m-D_0-\lfloor D_0/2\rfloor\). From \(32768L^3\le m\) get
\(D_0\ge8192L^2\ge64\), \(4L\le D_0\), \(m<4L(D_0+1)\le5LD_0\),
\(4D_0\le m\), \(p_*\ge2D_0\), and \(16(z'+1)\le D_0\). Also \(K\le4L\)
(by the formula for \(K\) and \(\lfloor\log_2 L\rfloor\le L\), or the
sharper bound above when \(L\ge30\)). Hence \(40LK\le160L^2\le D_0\),
\(80Lm<400L^2D_0<D_0^2\).

Let \(r_i=2^{i-1}\) and \(g_i=\lfloor mr_i/(2L+r_i)\rfloor\),
\(H_i=\min(U,g_i)\). For \(i\ge1\), \(2L+r_i\le4Lr_i\) and
\(4LD_0\le m\), so \(g_i\ge D_0\). Since \(U\ge D_0\) and \(U\le m-z'\),
all targets obey \(D_0\le H_i\le m-z'\). First \(g_1\le p_*\). Last, the
definition of \(K\) gives \(r_K\ge8L^2\):
\(K-1\ge2\lfloor\log_2 L\rfloor+5\), and
\(L<2^{\lfloor\log_2 L\rfloor+1}\). Since $m<4L(D_0+1)$ and $D_0\ge4L$, we have
\(U\le m-D_0\le4LD_0\); also \(m-U\ge D_0\). Hence \(2LU\le r_K(m-U)\), i.e.~\(U\le g_K\). Thus
\(H_K=U\) and \(H_K+p_*>m-z'\).

For successive targets put \(f=H_i,y=H_{i+1}\). The rational unrounded
odds double: with \(a=mr_i/(2L+r_i)\) and \(b_*=2mr_i/(2L+2r_i)\),
\((m+a)b_*=2ma\). If \(H_i=g_i\), then \(a\le f+1\), \(y\le b_*\) and
\(y\le m\); adding the nonnegative rounding difference gives
\((m+f+1)y\le2m(f+1)\). If \(H_i=U\), then \(y\le f\), and the same
bound follows from \(f\le m\). In both cases \(y\le2(f+1)\).

Now set \(b=m-z'+1-y\). We have \(b\ge D_0\) because \(y\le U\); also
\(f\ge D_0\), \(f\le m\). If \(f\ge m/4\) then \(fb\ge mD_0/4\).
Otherwise \(y\le2(f+1)\) and \(z'+1\le D_0/16\le m/64\) imply
\(b\ge m/4\), giving the same product bound. Thus \(2m(z'+1)\le fb/2\).
Finally \[\fitdisplay{
(m-f)(m-b)-2fb=(m+f)y-2mf+(m+f)(z'-1)
\le 2m-y+(m+f)(z'-1)\le 2m(z'+1)\le fb/2.
}\] This proves the required wide-cut geometry, including integer
rounding and arbitrary allowed deleted pools. The degree after deleting
at most \(z'\) vertices is at least \(1.9m/L-z'\ge p_*\), using
\(z'\le m/(128L)\), and the iterative routing argument in the uniform
routing subsection is now self-contained. 

\section{Analytic transfer for the prime-sum Hamiltonian path
theorem}\label{analytic-transfer-for-the-prime-sum-hamiltonian-path-theorem}\label{sec:analytic}

We derive the two large-order prime-weight estimates from the published
finite zero computations. The explicit-formula, zero-sum and arithmetic
certificate details appear in the following appendices.

\subsection{Inputs, statements and
provenance}\label{inputs-statements-and-provenance}

Let \(M=1595965901907676018669335\), \(X_0=10^{22}\), and write
\(e(z)=\exp(2\pi i z)\). The von Mangoldt function is
$\Lambda(t)=\log p$ if $t=p^j$ for a prime $p$ and integer $j\ge1$,
and zero otherwise. For real $u\ge0$, set
\[
 \psi(u)=\sum_{1\le t\le u}\Lambda(t),\quad
 \theta(u)=\vartheta(u)=\sum_{p\le u}\log p,\quad
 \theta_{30}(r,u)=\sum_{\substack{p\le u\\p\equiv r\pmod{30}}}\log p,
\]
where $p$ always ranges over primes. We use the usual M\"obius
function $\mu$ and Euler totient $\varphi$.
For the graph problem put
\(m=\lfloor n/2\rfloor\). We require at \(m\ge M\) \[\fitdisplay{
|\theta(2k-1)-(2k-1)|\le m/500,\qquad 2\le k\le2m+1,
}\] and the centered bilinear bound \[\fitdisplay{
\left|\sum_{i,j<m}x_i y_j\bigl(w(2(i+j)+3)-2\bigr)\right|
\le 1.19m\|x\|_2\|y\|_2
}\] for real mean-zero vectors, with \(w(t)=\log t\) for prime \(t\),
zero otherwise. Here \(w\) is the real prime weight; Section~\ref{sec:weighted} uses the rational weight \(\widetilde w\) obtained by rounding \(w\) down.

The two finite zero-verification inputs are as follows.
\begin{description}
\item[\(D\) (Platt, 2016).]
Let \(\chi\) be a primitive Dirichlet character of conductor \(d>1\).
Every zero \(\rho\) of \(L(s,\chi)\) in the critical strip
\(0<\RealPart\rho<1\) satisfies \(\RealPart\rho=1/2\) in either of the following
ranges:
\[
\begin{array}{ll}
d\text{ odd},\quad d\le 300\,000, &
 |\ImagPart\rho|\le 10^8/d,\\
d\text{ even},\quad d\le 400\,000, &
 |\ImagPart\rho|\le \max\{10^8/d,200+7.5\times10^7/d\}.
\end{array}
\]
This is a restriction of Platt's Theorem 9.1~\cite{Platt16}. In fact,
the published odd-conductor result permits \(d\le400\,000\) and height
\(\max\{10^8/d,200+3.75\times10^7/d\}\). We use only the displayed
weaker range for odd conductors. The parity is that of the conductor.
Conjugating the character and zero covers negative ordinates.
\item[\(Z\) (Platt and Trudgian, 2021).]
Every zeta zero \(\rho\) satisfying
\(0<\RealPart\rho<1\) and \(0<\ImagPart\rho\le3\cdot10^{12}\) has
\(\RealPart\rho=1/2\)~\cite{PlattTrudgian21}.
\end{description}

For the conductor-one branch, its \(L\)-function is zeta. Complex
conjugation gives negative ordinates. There are no real zeros in
\((0,1)\): the source proves this using the sawtooth integral expression
for zeta (equivalently use the alternating eta series, positive on
\((0,1)\), and \(\eta(s)=(1-2^{1-s})\zeta(s)\)). Thus both
\(|\ImagPart\rho|\le10^8\) and the larger available zeta range are legitimate.
The analytic derivation below uses only these finite results.

The analytic propositions are consequences of \(D,Z\), both of which
are proved finite statements. At conductor one only the restriction
\(Z_0\) to \(|\ImagPart\rho|\le10^8\) is needed. It follows from \(Z\)
by conjugation and the nonvanishing on the real interval \((0,1)\).
Above the verified heights the finite-height Mellin estimates use
\(0<\RealPart\rho<1\), explicit zero counts, and transform decay.
For the distant tail of the Chebyshev estimates we also use the
unconditional explicit prime number theorem of
Johnston and Yang~\cite{JohnstonYang23}; the accompanying formal
proof obtains its corresponding tail via an unconditional zero-free
region. Neither route assumes that zeros outside the verified ranges
lie on the critical line.

Define the following intermediate estimates, with exact numerical
scales: \[\fitdisplay{
\begin{array}{ll}
(C_1)&|\psi(u)-u|\le10^{-6}u\quad(u\in\mathbb N,\ u\ge10^{19}),\\
(C_2)&|\psi(u)-u|\le6\cdot10^{-7}u\quad(u\in\mathbb N,\ u\ge10^{21}),\\
(C_3)&\left|\theta_{30}(r,u)-u/8\right|\le m/3000\quad
  (m\ge M,\ u\in\mathbb Z_{\ge0},\ u\le4m+1,\ (r,30)=1).
\end{array}
}\] Residues \(r\) in \((C_3)\) are canonical \(0\le r<30\). These are outputs
of \(D,Z\), not additional conjectures. We also prove the uniform
smoothed Fourier residual estimate \[\fitdisplay{
\left|\sum_{t=0}^{2N+2} e(-\alpha t)(w(t)-b(t))\,\eta(t/x)\right|
\le .195x
\quad(x\ge X_0,\ x\le2N+2,\ \alpha\in\mathbb R),\tag{F}
}\] where \(b(t)=15/4\) for \((t,30)=1\) and zero otherwise, and
\(\eta(v)=4\max(0,\log2-|\log(2v)|)\) for \(v>0\). Set it to zero at
\(v=0\) in this paper; the checked formula uses Lean's real log
convention there but both \(w(0)\) and \(b(0)\) are zero. Its support on positive \(v\) is \([1/4,1]\).

\subsection{Chebyshev and mod-30 prefix
estimates}\label{chebyshev-and-mod-30-prefix-estimates}

\begin{lemma}[Uniform Chebyshev bound]\label{lem:psi}
Under \(Z_0\), for every real \(u\ge10^{17}\),
\[
 |\psi(u)-u|\le 4.91\times10^{-7}u+1145\sqrt u+4.2\times10^{10}.
\]
\end{lemma}
Its proof is given in Section~\ref{zeta-psi-plateau-from-the-finite-absolute-height-108}. For \(u\ge10^{19}\), \(\sqrt u\ge3\cdot10^9\), so
\(1145/\sqrt u\le1145/(3\cdot10^9)\) and
\(42\cdot10^9/u\le4.2\cdot10^{-9}\). The coefficient sum is below
\(10^{-6}\). For \(u\ge10^{21}\) replace \(3\cdot10^9\) by
\(3\cdot10^{10}\) and the last term by \(4.2\cdot10^{-11}\); the sum is
below \(6\cdot10^{-7}\). This gives the two Chebyshev estimates.

The elementary inequality \(0\le\psi(u)-\theta(u)\le2\sqrt u\log u\)
for $u\ge2$ controls proper prime powers: each prime $p\le\sqrt u$
contributes at most $\log u$, and there are at most $\sqrt u$ such
primes. The checked envelope \(\log u\le\sqrt u/10^5\) at
\(u\ge10^{19}\) gives error at most \(2\cdot10^{-5}u\). Thus
\(|\theta(u)-u|\le.0001u\) for \(u\ge10^{19}\). For small \(u\) use
\(\theta(u)\le (u+1)\,64\) when \(u\le10^{19}\); the resulting error
bounded by \(640000000000000000064\) is smaller than \(M/500\). For
large \(u\le4m+1\), \(.0001u\le m/500\). This supplies the graph's theta
input. (In fact the sharper \(21\cdot10^{-6}u\) also follows here.)

For each Dirichlet character modulo 30 set
\(P_\chi(u)=\sum_{t\le u}\chi(t)w(t)\). For \(u\ge10^{20}\) the checked
rounded smoothing estimate for nonprincipal characters is \[\fitdisplay{
\left|\sum_{t\le \lfloor1.000025u\rfloor}\chi(t)\Lambda(t)g_u(t)\right|
\le10^{-6}u+10^6\sqrt u .
}\] The same \(g_u\) works for all these characters, is between zero and
one, and equals one on
\(\lfloor u/(5\cdot10^8)\rfloor<t\le\lfloor .999974u\rfloor\). The
rounded sum differs from the sharp sum only on two boundary ranges of
total Mangoldt mass at most \(54\cdot10^{-6}u\) by \((C_1)\); specifically
\[\fitdisplay{
\psi(\lfloor u/(5\cdot10^8)\rfloor)+\psi(\lfloor1.000025u\rfloor)-\psi(\lfloor .999974u\rfloor)\le54\cdot10^{-6}u.
}\] The first prefix uses \(\psi(v)\le6v\), a consequence of
Rosser--Schoenfeld~\cite[Theorem 12]{RosserSchoenfeld62}; the other
two use \((C_1)\) plus exact floor errors.
Correcting prime powers costs at most another \(20\cdot10^{-6}u\).
Consequently \(|P_\chi(u)|\le75\cdot10^{-6}u+10^6\sqrt u\) for
\(\chi\ne1\). This is a rounded explicit-formula result connected from
finite RH; Appendix~\ref{explicit-formula-and-derivative-certificate-appendix} gives the smoothing and zero-sum proof.

\textbf{The rounding profile.} In logarithmic coordinate \(u\), let
\(\epsilon=1/500000\) and
\(C_\epsilon f(u)=(2\epsilon)^{-1}\int_{u-\epsilon}^{u+\epsilon}f(v)\,dv\).
With \(\operatorname{clip}(v)=\max(0,\min(1,v))\), the unrounded profile
is
\(\operatorname{clip}((u+30)/\epsilon)\operatorname{clip}(-u/\epsilon)\).
Apply \(C_\epsilon\) twelve times. The result is in \([0,1]\), supported
on \([-30-12\epsilon,12\epsilon]\), and is identically one on
\([-30+13\epsilon,-13\epsilon]\). In original coordinate set \(g_u(t)\)
equal to this smoothed profile at \(\log(t/u)\) for \(t>0\), zero at 0.
The elementary exponent bounds
\(\exp(-30+13\epsilon)\le1/(5\cdot10^8)\),
\(\exp(-13\epsilon)\ge.999974\), \(\exp(12\epsilon)\le1.000025\) give
the exact boundary ranges used above. Thus the same function works for
each character; the rounded explicit-formula bound, not the existence or
support of its weight, is the analytic estimate proved in the following subsection. 

For the principal character \(|P_1(u)-u|\le21\cdot10^{-6}u+9\), since
the only primes missing from \(\theta(u)\) are \(2,3,5\). At
\(u\le4m+1\), \(\sqrt u\le m/10^{11}\) since \(m\ge M\). Thus for large
\(u\), each error is at most \(m/3000\); for nonprincipal use
\(75\cdot10^{-6}(4m+1)+10^{-5}m\), strictly below \(m/3000\). For
\(u<10^{20}\), \(\theta(u)\le\psi(u)\le2u\) gives \(|P_\chi(u)-\mathbf1_{\chi=1}u|\le3u\le m/3000\). Character
orthogonality over the eight unit characters, with
\(\sum_\chi \chi(r^{-1})\chi(t)=8\mathbf1_{t\equiv r\pmod {30}}\), now
gives \((C_3)\) by the triangle inequality, dividing by eight.

\subsection{Uniform Fourier residual: arc partition and elementary
losses}\label{uniform-fourier-residual-arc-partition-and-elementary-losses}

Write \[\fitdisplay{
Q(x)=\tfrac34x^{2/3},\quad
2\alpha=a/q+\delta/x,\quad
1\le q\le Q(x),\quad(a,q)=1,\quad|\delta|\le x/(qQ(x)).
}\] Such a representation follows by taking the fractional parts of
\(2j\alpha\), \(0\le j\le\lfloor Q(x)\rfloor\), on the unit circle.
If two coincide one obtains a rational equality; otherwise a
consecutive circular gap is at most \(1/(\lfloor Q(x)\rfloor+1)\).
The difference of its two indices has absolute value \(q\) between
1 and \(\lfloor Q(x)\rfloor\), and the wrap-around gap is also a
distance to an integer. Reduction of the fraction can only weaken
the required bound \(1/(qQ(x))\). This is the sharper
Dirichlet approximation with \(\lfloor Q(x)\rfloor\). Put
\(d_0=\max(2,|\delta|/4)\), \(t=qd_0\). Major arcs are \(t<25000\),
minor arcs \(t\ge25000\); no uncovered boundary. Use \(S_\Lambda\) for
the sum with \(\Lambda\) rather than prime-log weight, \(S_w\) for prime
logs and \(S_b\) for the periodic model, all smoothed by \(\eta(t/x)\)
and with phase \(e(-\alpha t)\).

At \(x\ge10^{22}\) we have \(\log x\le\sqrt x/10^9\) by the logarithmic
tangent inequality, verified from the lower endpoint. Since \(\eta\le3\)
and vanishes after \(x\), the total weighted prime-power loss is
\(|S_\Lambda-S_w|\le6\cdot10^{-9}x\), even for an arbitrary finite
cutoff before or after the support.

For the periodic model, put \(A(n)=\sum_{j=0}^{n-1}b(j)e(-\alpha j)\).
Each 30-term block of \(b\) has mass 30, and
\(b(j+30)e(-\alpha(j+30))=e(-30\alpha)b(j)e(-\alpha j)\).
Subtracting the two shifted prefixes gives
\[
 (e(-30\alpha)-1)A(n)=
 \sum_{j=n}^{n+29}b(j)e(-\alpha j)-
 \sum_{j=0}^{29}b(j)e(-\alpha j).
\]
Thus \(|A(n)|\le60/|1-e(-30\alpha)|\) if the denominator is
nonzero, without a separate partial-block loss.
The function \(\eta\) is nonnegative, increases to \(4\log2<3\),
then decreases to zero, so its total variation is \(8\log2<6\).
Discrete partial summation through the last cutoff \(2N+2\ge x\)
(the final weight is zero) gives
\[
 |S_b|\le \frac{360}{|1-e(-30\alpha)|}.
\]
Since \(30\alpha=15a/q+15\delta/x\), if \(q\Nmid 15\),
the distance of \(15a/q\) from the nearest integer is at least
\(1/q\). The drift has absolute value at most \(15/(qQ(x))\),
so the actual distance is at least \(1/(2q)\) because \(Q(x)\ge30\).
For a real \(v\), writing \(\|v\|_{\mathbb R/\mathbb Z}\) for
distance to the nearest integer, we have
\(|1-e(v)|=2\sin(\pi\|v\|_{\mathbb R/\mathbb Z})
 \ge4\|v\|_{\mathbb R/\mathbb Z}\) by concavity of sine.
It follows that \(|1-e(-30\alpha)|\ge2/q\),
so \(|S_b|\le180q\). This is at most
\(10^{-14}x\) on major arcs (where \(q<12500\)), and at most
\(7\cdot10^{-6}x\) on minor arcs (where \(q\le Q(x)\)). On \(q\Div 15\)
and minor arcs, \(q|\delta|\ge100000\) implies \(|\delta|\ge100000/15\)
and the denominator bound is \(60|\delta|/x\). Indeed \(15a/q\) is integral and \(15|\delta|/x<1/2\);
the distance is exactly \(15|\delta|/x\). Hence
\(|S_b|\le6x/|\delta|\le.001x\). On \(q\Div 15\) and major arcs write
\(\beta=a/(2q),\gamma=\delta/(2x)\) and \[\fitdisplay{
\mathcal B(\beta)=\frac1{30}\sum_{t=0}^{29}b(t)e(-\beta t),\quad
J(x,\gamma)=\sum_{t=0}^{2N+2}\eta(t/x)e(-\gamma t).
}\] The centered block prefix is at most 60: its summand
\(b(t)e(-\beta t)-\mathcal B(\beta)\) is 30-periodic, its complete
block sum is zero, and the norm of a partial block is at most
\(30+30|\mathcal B(\beta)|\le60\).
For the drift weight \(f(t)=\eta(t/x)e(-\gamma t)\), at integers,
\[
 \sum_{j\ge0}|f(j+1)-f(j)|
 \le 6+2\pi|\gamma|\sum_{j\ge1}\eta(j/x)
 \le 6+6.3(x+6)|\gamma|.
\]
Here \(\sum_{j\ge1}\eta(j/x)\le x+6\) by comparing the integer
sum with its integral, which is \(x\): on each unit interval the
difference from the endpoint value is bounded by the variation
there, and the integral of the two logarithmic branches of \(\eta\)
is one. The inequality for phase uses \(|1-e(\gamma)|\le2\pi|\gamma|\).
Partial summation therefore gives
\[
 |S_b-\mathcal B(\beta)J(x,\gamma)|
 \le60(6+6.3(x+6)|\gamma|)\le10^{-13}x,
\]
since \(x|\gamma|<50000/q\le50000\) and \(x\ge10^{22}\).

\subsection{Major arcs: primitive character input and
cancellation}\label{major-arcs-primitive-character-input-and-cancellation}

For \(a,q\) as above, expand the rational phase on units modulo \(2q\)
in Dirichlet characters, \(e(-at/(2q))=\sum_\chi c_\chi\chi(t)\). Its
coefficients satisfy \(\sum_\chi |c_\chi|\le\sqrt q\) by orthogonality
and Cauchy--Schwarz, since \(\varphi(2q)\le q\) and the squared
coefficient sum is one. On major arcs \(q<12500\), every prime in
support exceeds \(x/4>2q\), so the expansion on units suffices. The
principal coefficient is the signed Ramanujan average; its absolute
value is at most \(1/6\) when \(q\Nmid 15\), whereas it equals
\(\mathcal B(\beta)\) for \(q\Div 15\) and then has absolute value at most one.
This is exact cancellation of the periodic principal term, not a bound
obtained by dropping that term.

Here is the elementary coefficient argument. On the unit group modulo
\(2q\), the normalized Ramanujan sum at \(a\) is \(\mu(k)/\varphi(k)\)
with \(k=2q/\gcd(2q,a)\). Reduction of units modulo \(2q\)
onto units modulo \(k\) has equal fibers; the reduced additive
frequency is coprime to \(k\). By Möbius inversion,
the sum of such a coprime-frequency rational phase over the units modulo
\(k\) is \(\mu(k)\): in the divisor expansion of the unit indicator,
every inner geometric sum over multiples of a divisor vanishes
except the divisor \(k\). This includes \(k=1\) by the empty
condition. Dividing by \(\varphi(k)\) gives the stated normalized
real value, unchanged by negating the frequency.
If \(q\) is even then \(a\) is odd and \(4\mid k\), so
it vanishes. If \(q\) is odd then \(k=q\) or \(2q\) and the norm equals
\(|\mu(q)|/\varphi(q)\). Unless \(q\) is squarefree this is zero; a
squarefree odd \(q\Nmid 15\) must have a prime divisor \(p\ge7\), and
\(\varphi(q)\ge p-1\ge6\). For \(q\Div 15\), the reduction from the eight
units modulo 30 to the units modulo \(2q\) has uniform fibers. Each
fiber has size \(8/\varphi(2q)\), so its total model mass is
\(30/\varphi(2q)\), which after division by 30 gives exactly the
character average. The finite fiber identities involve only
\(q=1,3,5,15\); there are 48 residue classes over these four moduli, of which 15 are unit classes. The all-\(q\) bound follows from the Ramanujan identity, not
from enumerating frequencies.

\begin{lemma}[Smoothed primitive character estimate]\label{lem:majorprimitive}
For the major-arc parameters there exists a common \(g_x\) with
\(|g_x-\eta(\cdot/x)|\le.012\), \(|g_x|\le3\), \(g_x(t)=0\) for
\(0<t\le x/5\), and \[\fitdisplay{
\left|\sum_{t\le\lfloor1.011x\rfloor}\chi(t)\Lambda(t)g_x(t)e(-\gamma t)\right|
\le.008x/\sqrt q
}\] for every primitive nonprincipal \(\chi\) of conductor \(d\mid2q\).
\end{lemma}
\begin{proof}
We use the Mellin transform \(F_\omega\) of the log-smoothed
weight with \(\omega=-\delta/2\). By Lemma~\ref{lem:contour}, the explicit representation is
\[\fitdisplay{
S=-\operatorname{ord}_{0}(L_\chi)F_\omega(0)
 -\sum_{\rho\text{ with multiplicity}} x^\rho F_\omega(\rho)
 + E_{\rm left}.
}\] Here \(d\le2q\le25000\), \(|\omega|\le50000/q\). The finite input
places zeros with \(|\ImagPart\rho|\le10^8/d\) on the critical line; the sum
is split at \(5\cdot10^7/q\) (no larger than the verified range). The
checked zero-count bound counts multiplicities and both ordinates, at
most \(.4u\log(du)\) for \(u\ge4000\), from the explicit zero-count
proof. The absolute zero sum is bounded by \(.0077x/\sqrt q\), the
origin residue by 2, and the left-line integral by \(10^{24}/\sqrt x\).
The latter two are together at most \(.0003x/\sqrt q\). Hence the
displayed primitive bound. Important: high zeros are estimated with
their strip bound and Mellin decay, not assumed on the line. The smoothing profile, differentiation bounds and zero sums are developed in Appendix~\ref{explicit-formula-and-derivative-certificate-appendix}.

\textbf{The smooth profile and the zero sum.} Here use
\(\epsilon=1/400\) instead and the hat
\(h(u)=4\max(0,\log2-|u+\log2|)\). Put \(f=C_\epsilon^4 h\), the four
consecutive box averages. It is supported on \([-2\log2-.01,.01]\),
between 0 and 3. The hat is 4-Lipschitz. The averaging kernel, the sum
\(V\) of four independent uniform shifts in \([-\epsilon,\epsilon]\),
has \(\mathbb E V^2=4\epsilon^2/3\). Hence
\(|f(u)-h(u)|\le4\,\mathbb E|V|\le4\sqrt{4\epsilon^2/3}<.012\); the
source uses the equivalent quadratic majorant
\(4|v|\le.006+(2000/3)v^2\). The positive-coordinate
smoothed weight is \(g_x(t)=f(\log(t/x))\). At \(t=0\) choose the eta
zero-point convention (its Mangoldt weight is zero). The support is away
from \(0<t\le x/5\) and zero at \(t\ge1.011x\).

Its Mellin transform is \[\fitdisplay{
F_\omega(s)=\int_{-2\log2-.01}^{.01} f(u)e^{su+2\pi i\omega e^u}\,du .
}\] Since the area of the original logarithmic hat is
\(4(\log2)^2\le1.96\) and averaging preserves area, for
\(0\le\sigma\le1\) we have \(|F_\omega(\sigma+i\tau)|\le1.96e^{.01}<2\).
For \(|\omega|\le|\tau|/1000\), the oscillatory derivative of the phase
is \(i\tau(1+c e^u)\) where \(c=2\pi\omega/\tau\) and \(|c|\le.0063\).
The source proves a fifth-order bound on the weighted derivatives:
starting with \(f(u)e^{\sigma u}\), repeatedly apply
\(g\mapsto (g/(1+c e^u))'\). After five repetitions the absolute
integral is at most \(1.2\cdot10^9\). The piecewise derivatives are
handled away from finitely many knots, with endpoint terms zero.
Therefore \(|F_\omega(\sigma+i\tau)|\le1.2\cdot10^9/|\tau|^5\). This is
the actual high-Mellin bound; the detailed fifth-jet certificate and integration-by-parts proof are in Appendix~\ref{explicit-formula-and-derivative-certificate-appendix}.

To see the zero-sum arithmetic explicitly, let
\(H=5\cdot10^7/q\ge4000\). For low zeros \(|\tau|\le H\), finite RH
gives absolute contribution at most \(2\sqrt x\) per zero; with the
count bound the total, normalized by \(x/\sqrt q\), is at most
\(.8\sqrt q\,H\log(dH)/\sqrt x\). For high zeros \(|\tau|>H\), apply the
upper strip bound \(|x^\rho|\le x\). The layer-cake identity
\(a^{-5}=\int_a^\infty5u^{-6}\,du\) and count bound give \[\fitdisplay{
\sum_{|\tau|>H}|\tau|^{-5}
\le\int_H^\infty\frac{2\log(du)}{u^5}\,du
=\frac{\log(dH)+1/4}{2H^4}.
}\] This also establishes absolute summability. The normalized high
contribution is bounded by
\(\sqrt q(1.2\cdot10^9)(\log(dH)+1/4)/(2H^4)\). As \(d\le2q\),
\(\log(dH)\le19\), \(\sqrt x\ge10^{11}\) and \(\sqrt q\le112\), the low
and high bounds respectively become \(.0076/\sqrt q\) and
\(.0051(q/12500)^4\). If \(q\le100\), their sum is at most
\(.0076+.0051(100/12500)^4<.0077\); if \(q>100\), at most
\(.00076+.0051<.0077\). The origin/left-line allowance similarly follows
from \(2+10^{24}/\sqrt x\le2+10^{13}\) and
\(.0003x/\sqrt q\ge .0003\cdot10^{22}/112\). Thus the particular
zero-sum budget in the primitive major theorem follows from the
individually verified Mellin bounds, finite RH, and multiplicity count;
it need not be inferred from an all-height zero hypothesis.
\end{proof}

Any nonprincipal character modulo \(2q\) induces a primitive character
of conductor \(1<d\mid2q\). On the support of \(g_x\) and prime weights,
their values agree. The weighted prime-power correction for \(g_x\)
costs at most \(7\cdot10^{-9}x\le.001x/\sqrt q\). Thus its prime sum is
at most \(.009x/\sqrt q\), and summing the character coefficients yields
\(.009x\). Replacing \(g_x\) by \(\eta\) in the total nonprincipal
combination costs at most \[\fitdisplay{
.012(1+|c_1|)(1.012x).
}\] Here the residual rational phase has absolute value at most
\(1+|c_1|\), and \(\theta(\lfloor1.011x\rfloor)\le1.012x\) by \((C_1)\). Thus
the nonprincipal total for the actual \(\eta\) is at most \(.026x\) for
\(q\Nmid 15\) and \(.034x\) for \(q\Div 15\). This is sharper than summing
the approximation losses character by character, which would
insert an unwanted \(\sqrt q\).

For the principal term, let \(E(n)=\psi(n)-n\) for
integer \(n\ge0\). The difference of the Mangoldt drift sum from
\(J(x,\gamma)\) equals \(\sum_n(\Lambda(n)-1)f(n)\) over \(n\ge1\),
so discrete partial summation writes it as
\(\sum_{n\ge1}E(n)(f(n)-f(n+1))\). Both sums are finite after
discarding zero terms; \(f(0)=0\).
The difference weight vanishes except for integers
\(x/4-1\le n\le x\). Since \(x\ge10^{22}\), this range lies above
\(10^{21}\), so \(|E(n)|\le6\cdot10^{-7}n\le6\cdot10^{-7}x\)
by \((C_2)\). The preceding drift-weight variation estimate and
the prime-power correction give the bound
\[
 6\cdot10^{-7}x(6+6.3(x+32)|\gamma|)+6\cdot10^{-9}x
\]
on the deviation of the smoothed prime drift sum from \(J(x,\gamma)\)
(the constant 32 is a harmless relaxation of 6).
In particular at \(\gamma=0\), the difference from the discrete mass
is at most \( (3.6\cdot10^{-6}+6\cdot10^{-9})x\).
Since the prime weight is nonnegative, the drift sum at any real
\(\gamma\) has norm at most its value at zero, which is at most
\(x+6+(3.6\cdot10^{-6}+6\cdot10^{-9})x<1.001x\).
Separately, applying \(qx|\gamma|<50000\) and \(32|\gamma|\le1\)
to the deviation bound above shows that the deviation from
\(J(x,\gamma)\) is at most \(.190x\) if \(q=1\), and \(.096x\)
if \(q\ge2\). If \(q=1\), there are
no nonprincipal characters modulo 2. It follows for \(q\Nmid 15\) that
\(|S_w|\le(.026+1.001/6)x<.193x\); for \(q\Div 15\) we have
\(|S_w-\mathcal B(\beta)J|\le .191x\) (at \(q=1\) use the no-nonprincipal fact).
Restore Mangoldt with cost \(6\cdot10^{-9}x\) to obtain the \(.194x\)
major-arc bound in each case. Removing \(S_b\) and returning to prime
logs yields (F) with slack. 

\subsection{Minor arcs: corrected pointwise theorem, scalar
damping}\label{minor-arcs-corrected-pointwise-theorem-scalar-damping}

We invoke the following explicit estimate from the corrected
formalization of Helfgott's pointwise theorem (Reams and
collaborators~\cite{ReamsGoldbach}; Helfgott~\cite{HelfgottBook,HelfgottArcs},
Theorem 3.1.1 and Sections 3--6). We state the precise version needed
here. Let \(x\ge2.16\cdot10^{20}\),
\(Q(x)=3x^{2/3}/4\), \(q\) a positive integer, \(q\le Q(x)\),
\(a\in\mathbb Z\) with \(\gcd(a,q)=1\), and \(\delta,\alpha\in\mathbb R\)
satisfying
\[
 2\alpha=a/q+\delta/x+k,\qquad
 k\in\mathbb Z,\qquad |\delta/x|\le1/(qQ(x)).
\]
Use \(\eta(v)=4\max(0,\log 2-|\log(2v)|)\) for \(v>0\),
zero at \(v=0\), with the sum
\[
 S_\Lambda(\alpha,x)=\sum_{n\ge1}\Lambda(n)e(\alpha n)\eta(n/x).
\]
The cited corrected theorem uses the finite Platt proposition
(including \(Z_0\)) and the Ramaré Möbius bound as its two analytic
inputs. In the accompanying formal reconstruction, eight additional
arithmetic estimates are exposed explicitly as intermediate lemmas;
together with the Ramaré bound they are listed in
Appendix~\ref{arithmetic-prerequisites-for-the-corrected-minor-arc-bound}.
These are discharged by the stated input theorems and the verified
auxiliary estimates, not additional hypotheses of the graph theorem.
The first- and second-choice Type I/II estimates in the cited
development prove the two branches below; the supplementary theorem
crosswalk maps the exact intermediate predicates. We use the corrected
pointwise theorem as an analytic input, not a new estimate of the graph argument.
For our negative-phase sum, apply it to
\((-\alpha,-\delta,-a)\) with the corresponding integer shift.
Compact support identifies the finite sum with the full sum.

Put \(d_0=\max(2,|\delta|/4)\) and \(t=qd_0\). At \(q\le x^{1/3}/6\), set \[\fitdisplay{
R=\frac{27125}{100000}\log\!\left(1+
 \frac{\log(4t)}{2\log(9x^{1/3}/(2.004t))}\right)+\frac{41415}{100000},
\qquad
\mathcal L=\frac q{\varphi(q)}(3.25\log t+7.82)+13.66\log t+37.55.
}\] The corrected bound on \(|S_\Lambda|/x\) is \[\fitdisplay{
\frac{R\log t+.8764}{\sqrt{d_0\varphi(q)}}+\frac{2.511}{\sqrt t}
+\frac{2\mathcal L}{t}+3.8x^{-1/6}.
}\] For \(q>x^{1/3}/6\) it is
\(.276x^{-1/6}(\log x)^{3/2}+1234x^{-1/3}\log x\). The change in the constant follows explicitly from the AM--GM
step in Helfgott's (6.77). With \(\rho=3.397962\ldots\), the bound
\(\sqrt{AB}\le A/(2\sqrt\rho)+\sqrt\rho B/2\) gives the
constant \(\log2/(2\sqrt\rho)+\sqrt\rho\,(0.67506)/2\),
approximately 0.8102, rather than 0.5. The required Type II integral has
the bound $\int_1^Y H_2(S)dS/S\le .15107\log Y+.0231$
(proved in Appendix~\ref{type-ii-g2-tail-and-t2}); multiplying
its correction by four contributes $.0924$ in the first-choice
factor. With the other first-choice bounds this gives
\(B=0.30214\log t+0.7468\), together with the small remaining
constant 0.0000760. The resulting bound is below 0.8764.
The corrected source theorem establishes these coefficients
and the full Type I/II inequalities. We invoke that formally proved
result in its stated scope; the corrections are to the original
printed estimates, not a separate assumption of the present proof. The arithmetic prerequisites
in Appendix~\ref{arithmetic-prerequisites-for-the-corrected-minor-arc-bound}
are supplied by the finite zero-verification inputs and the
explicit certificates, not by a global GRH assumption.

\paragraph{Assembly of the corrected estimate.}
To identify exactly what the two branches require, write
\(T=x^{1/3}\), \(\omega(n)=e(\alpha n)\eta(n/x)\). For a
function \(f\) let \(f_{\le U}\) be its truncation at \(U\),
and \(f_{>U}=f-f_{\le U}\). From
\(\Lambda*1=\log\) and \(\mu*1=\mathbf1_{\{1\}}\),
Vaughan's identity in the required sign convention is
\[
 \Lambda=\Lambda_{\le V}+\mu_{\le U}*\log
 -\mu_{\le U}*\Lambda_{\le V}*1+\mu_{>U}*\Lambda_{>V}*1.
\]
The symbol \(*\) is Dirichlet convolution, and \(1\) in each
convolution denotes the constant-one arithmetic function.
Apply this on odd integers, with \(\omega\) as the weight.
The three main sums (all displayed indices odd) are
\[
\begin{aligned}
 I_1&=\sum_{u\le U}\mu(u)\sum_n\log n\,\omega(un),\\
 I_2&=\sum_{u\le U,v\le V}\mu(u)\Lambda(v)\sum_n\omega(uvn),\\
 I_{\rm II}&=\sum_m\biggl(\sum_{\substack{d\mid m\\d>U}}\mu(d)\biggr)
                  \sum_{n>V}\Lambda(n)\omega(mn).
\end{aligned}
\]
All sums are finite by support. If \(V\le x/4\),
the odd small-\(\Lambda\) term is zero; the even contribution
comes only from powers of two and is at most \(3\log x\),
since \(\|\eta\|_\infty<3\). Consequently
\(|S_\Lambda|\le |I_1|+|I_2|+|I_{\rm II}|+3\log x\).

For the small-denominator choice take
\(t=d_0q,\ U=\lfloor T^2/(9\sqrt t)\rfloor,\ V=\lfloor9T/2\rfloor\).
From the approximation constraints \(2\le t\le T/3\).
The Type I estimates of the corrected development are
\[
\begin{aligned}
 |I_1|&\le3.8\frac{2x}{d_0\varphi(q)}
       +(\log t+2.96)\frac{2x}{t}+.014 x^{5/6},\\
 |I_2|&\le2.5106\,x/\sqrt t+2.8\frac{2x}{d_0\varphi(q)}
       +(15.267\log t+21.46)\frac{2x}{t}+.556x^{5/6}.
\end{aligned}
\]
Put \(C_{x,t}=\log(1+\log(4t)/(2\log(9T/(2.004t))))\).
For clarity, the second square-root factor in the first-choice Type II
bound arises from
\[
 .60428\log(x/(UV))+.0924+
 \frac{8\cdot1.27\zeta(3/2)^3\sqrt{x/V}}{U}.
\]
The floor bounds give $(1-1/T)x/(2\sqrt t)\le UV\le x/(2\sqrt t)$:
if $U_0=T^2/(9\sqrt t)$ and $V_0=9T/2$, then
$U_0\ge .19245T\sqrt T$ and $1/U_0+1/V_0\le 1/T$;
expand $(U_0-1)(V_0-1)$.
Consequently $\log(x/(UV))\le\log(4t)/2+2/T$.
Also $U\ge .1924T\sqrt T$ and $\sqrt{x/V}\le .4767T$.
The elementary integral bound
$\zeta(3/2)\le\sum_{j=1}^4 j^{-3/2}+\int_4^\infty u^{-3/2}du<2.68$
gives $1.27\zeta(3/2)^3<27$.
Thus $8\cdot 1.27\zeta(3/2)^3\sqrt{x/V}/U\le .2355$
by $\sqrt T\ge2449$. The sum of the constant parts is bounded by
$.60428(\log2+2/T)+.0924+.2355<.7468$.
These estimates give exactly the revised second factor.
The Type II estimate is
\[\fitdisplay{
 |I_{\rm II}|\le
 \frac{x}{\sqrt{d_0\varphi(q)}}
 \sqrt{C_{x,t}(\log t+.002)+\tfrac12\log(4t)}
 \sqrt{.30214\log t+.7468}+3.2x^{5/6}.
}\]
For the AM--GM step, put \(u=\log t\),
\(L'=\log(9T/(2.004t))\ge2.6\). We have
\(C_{x,t}\le .1u+.14\). In fact for \(L'\ge5\),
\(\log(1+z)\le z\) with \(z=\log(4t)/(2L')\)
gives this bound. If \(2.6\le L'<5\), then
\(t>9(6\cdot10^6)/(2.004e^5)>181500\), implying
\(u\ge12.1\). The tangent inequality
\(\log(1+z)\le\log3.6+(1+z-3.6)/3.6\),
with \(z\le(u+1.3863)/5.2\), yields
\(C_{x,t}\le.6382+.05342u\le.14+.1u\).
With \(s=1.84332\), the inequality
\(\sqrt{AB}\le A/(2s)+sB/2\) gives the bound for the product
of roots, because the resulting coefficients satisfy
\[
 \frac1{2s}<.27125,\quad
 \frac1{4s}+\frac{s(.30214)}2+.0005425(.1)<.41415,
\]
\[
 \frac{.6931471808}{2s}+\frac{s(.7468)}2+.0005425(.14)<.8764.
\]
In adding the bounds, use \(q\ge\varphi(q)\) to move
\((3.25\log t+1.22)2x/t\) into the term having denominator
\(d_0\varphi(q)\). The log coefficient left over is
\(1+15.267-3.25=13.017<13.66\), and the constant left over is
\(2.96+21.46-1.22=23.20<37.55\).
The remaining \(x^{5/6}\)-coefficient lies below 3.8,
since \(.014+.556+3.2+.0001<3.8\) and
\(3\log x\le.0001 x^{5/6}\) for \(T\ge6\cdot10^6\).
This yields exactly the first branch.

For the large-denominator choice the cited proof re-approximates
\(2\alpha\) at denominator limit \(T^2/349\).
Write the resulting parameters \(q',\delta',a'\).
For \(q'>T/6\), or \(q'\le T/6\) and
\(|\delta'|>8,\ |\delta'|q'>8(T/6)\), the second choice
\(U=\lfloor1225T\rfloor,\ V=\lfloor T/3\rfloor\)
gives, with \(L_T=\log T\),
\[
\begin{aligned}
 |I_1|+|I_2|&\le(.0717L_T^2+3199.9L_T+8471)T^2,\\
 |I_{\rm II}|&\le1.413 L_T^{3/2}T^{5/2}.
\end{aligned}
\]
If neither case holds, \(q'\le T/6,\ |\delta'|q'\le8(T/6)\);
the second approximation then meets the first denominator limit
\(Q=3T^2/4\), since \(8(T/6)=x/Q\).
The denominators are different (the original has \(q>T/6\)).
The two reduced fractions, inclusive of their integer translates,
therefore differ by at least \(1/(qq')\), so
\[
 \frac{1}{qq'}\le \frac{1}{qQ}+\frac{|\delta'|}{x}.
\]
Multiply by \(xq'\) and use \(q\le Q\) and \(q'\le T/6\):
\[
 \frac{|\delta'|q'}4
 \ge 2(T/6)(1-(T/6)/Q).
\]
In particular \(t' =q'\max(2,|\delta'|/4)\) lies in
\([T/3.0001,T/3]\), since the lower bound is \(T/3-2/27\).

Here are the numerical details of this overlap. Write \(L=L_T\)
and \(F_b=1.948\log L+1\). The prime-product inequality in
Appendix~\ref{prime-product-prerequisite} implies
\(q'/\varphi(q')\le F_b\): replace its \(k\) distinct prime
divisors by the \(k\) smallest primes, increasing the product of
\(p/(p-1)\) and decreasing their product. For \(k\le3\) this gives
\(15/4<F_b\). Otherwise the resulting primorial is at most \(q'\);
its logarithm is at least \(\log210>4\) and at most \(\log(T/6)\).
The function \(e^\gamma u+2.50637/u\) is increasing for
\(u\ge\log4\), so the prime-product bound, applied with
\(u=\log\vartheta(p_k)\), is at most
\(e^\gamma\log\log(T/6)+2.50637/\log\log(T/6)\le F_b\).
Here \(1.625<e^\gamma<1.948\) follows already from
\(H_{10}-\log11\le\gamma\le H_{10}-\log10\), with
\(H_{10}=\sum_{j=1}^{10}1/j\). Also
\(\log\log(T/6)>2.50637\) for \(T\ge6\cdot10^6\).
The lower bound on \(e^\gamma\) proves the asserted monotonicity
because \(1.625(\log4)^2>2.50637\).
Also \(C_{x,t'}\le\log L-1.06\): its inner logarithm
argument is at most \(1+(L+.29)/4\le L/2.9\), using
\(t'\le T/3\) and \(L\ge15.6\).
The first two terms of the first-choice estimate, after division
by \(T^{5/2}\), are therefore bounded by
\[
 [(.27125(\log L-1.06)+.41415)L+.8764]\sqrt{3.0001F_b}
 \quad\text{and}\quad 4.38.
\]
The third is at most 2.5, since
\[
 6.0002[F_b(3.25L+7.82)+13.66L+37.55]\le2.5\sqrt T.
\]
For this inequality use \(\log L\le L/e\le.3679L\), and
\(\sqrt T=e^{L/2}\ge2400(1+r/2+r^2/8)\) for
\(r=L-15.6\ge0\). Expansion yields a coefficientwise nonnegative
quadratic difference. The fourth term is 3.8.
For the sum, write \(s=\log L\), \(v=s-\log15.6\ge0\);
then \(s\le2.75+v\), \(\sqrt L\ge3.9496(1+v/2+v^2/8)\).
With \(B=3.0001F_b\) we have
\(\sqrt B\le B/8.74+2.185\), \(.8764/L\le.0562\)
and \((4.38+2.5+3.8)/L\le.69\).
The sum after dividing by \(L T^{5/2}\) is bounded by
\[
 \begin{aligned}
 &(.27125(2.75+v-1.06)+.41415+.0562)\\
 &\quad{}\cdot
 [3.0001(1.948(2.75+v)+1)/8.74+2.185]+.69\\
 &\le 1.434\cdot3.9496(1+v/2+v^2/8)
 \le 1.434\sqrt L.
 \end{aligned}
\]
The quadratic comparison again holds coefficientwise (see the
supplementary rational checks). This proves the overlap bound
\(1.434 L_T^{3/2}T^{5/2}\) from the first-choice estimate.
In the first two cases the second-choice scalar assembly
gives the same final bound as in the third. To see this,
\(L_T\ge15.6,\ \sqrt{L_T}\ge3.9496,\ \sqrt T\ge2449\).
Also \(\sqrt T=e^{L_T/2}\ge2L_T\) on this range
(by monotonicity of \(e^{L_T/2}/L_T\)).
Thus \(.0211\sqrt{L_TT}\ge.08333\sqrt T
\ge.041665(2449+2L_T)\).
Consequently
\[
 .0717L_T+8471/L_T+9/T^2
 \le .0717L_T+544.001
 \le502.1+.0211\sqrt{L_TT}.
\]
Multiply by \(L_T T^2\) and add the other terms to obtain
\(1.4341 L_T^{3/2}T^{5/2}+3702L_TT^2\).
The third case is already bounded by the smaller overlap term.
Using \(L_T=(\log x)/3\) and \(1.4341/3^{3/2}<.276\)
converts it to the displayed second branch.
These quantitative Type I/II inequalities and the overlap estimate
are the precise auxiliary results used from the corrected development.
The source files and mathematical premises are itemized in the
supplement; the final addition of terms is given here so the
constants of the invoked pointwise theorem can be traced.

For the first branch put \(d_0=\max(2,|\delta|/4)\), \(t=qd_0\ge25000\)
and \(v=\log(t/25000)\ge0\). We supply the two elementary envelopes
explicitly.

\textbf{Totient envelope.} For primes \(p\), write
\(b_p=(p/(p-1))^{20}/p\). Then \[\fitdisplay{
\left(\frac q{\varphi(q)}\right)^{20}
=\left(\prod_{p\mid q}p\right)\prod_{p\mid q}b_p
\le q\frac{(35/8)^{20}}{210}
\le\frac{6^{20}q}{25000}.
}\] For \(p\ge11\), \(b_p\le(11/10)^{20}/11<1\). Each of
\(b_2,b_3,b_5,b_7\) is at least one, and their product is exactly
\((35/8)^{20}/210\); the last comparison above is rational. This also
holds for \(q=1\) by the empty product. Since \(q\le t\), taking
twentieth roots proves \(q/\varphi(q)\le6e^{v/20}\). Dividing by
\(t=25000e^v\) and taking square roots yields
\((d_0\varphi(q))^{-1/2}\le.0155e^{-19v/40}\), since
\(6/25000\le(.0155)^2\).

\textbf{Envelope for \(R\).} In this branch \(q\le x^{1/3}/6\), and the
Dirichlet approximation satisfies \(|\delta|\le x/(qQ(x))\) where
\(Q(x)=3x^{2/3}/4\). Hence \[\fitdisplay{
t=\max(2q,q|\delta|/4)\le x^{1/3}/3.
}\] We have \(\log(27/2.004)\ge2.5\), \(\log 25000\le10.2\),
\(\log100000\le11.6\), and \(\log3.32\le1.21\). For explicit rational
verification, the exponential series gives \(2.718<e<2.719\) (sum
through degree 8 and a geometric upper tail beginning at degree 9);
\(e^{1/2}\le1.65\) follows by squaring. Using \(e^u\ge1+u+u^2/2\) for
\(u\ge0\), check each of the three stated upper logarithmic bounds with
the lower product \(2.718^{\lfloor z\rfloor}(1+r+r^2/2)\) at
\(z=10.2,11.6,1.21\), where \(r=z-\lfloor z\rfloor\). The lower
logarithmic bound follows from \(2.719^2\cdot1.65\le27/2.004\). All
these comparisons use rationals. The denominator in the definition of
\(R\) is therefore at least \(5\) and the numerator logarithm is at most
\(11.6+v\). Thus \[\fitdisplay{
R\le .27125\log\!\left(1+\frac{11.6+v}{5}\right)+.41415
\le .27125\left(1.21+\frac v{16.6}\right)+.41415
\le .743+.017v,
}\] using \(\log(1+y)\le y\) for \(y\ge0\). Multiplication by
\(\log t\le10.2+v\) gives \[\fitdisplay{
R\log t+.8764\le8.455+.9164v+.017v^2.
}\] For \(A,B,C,\ell,v\ge0\) with \(B\le A\ell\) and \(C\le A\ell^2/2\),
the elementary Taylor bound \(e^{\ell v}\ge1+\ell v+\ell^2v^2/2\)
implies \((A+Bv+Cv^2)e^{-\ell v}\le A\). Here \(A=8.455\), \(B=.9164\),
\(C=.017\) and \(\ell=19/40\) satisfy both coefficient comparisons, and
\(.0155\cdot8.455\le .132\). Thus the first term is at most \(.132\).
The second term is at most \(.016\). For the third term the
corresponding expansion is bounded by \[\fitdisplay{
\frac{12}{25000}(40.97+3.25v)e^{-19v/20}
+\frac2{25000}(176.882+13.66v)e^{-v}\le .034.
}\] The fourth term is at most \(3.8/4000=.00095\), using \(x\ge X_0\).
Sum \(<.19\). In the second branch set \(v=\log(x/10^{22})\ge0\) (here
\(X_0=10^{22}\)). The exact integer checks \(2.718^{51}\ge10^{22}\),
\(4000^6\le10^{22}\), and \(20000000^3\le10^{22}\) imply
\(\log x\le51+v\), \(x^{-1/6}\le e^{-v/6}/4000\), and
\(x^{-1/3}\le e^{-v/3}/20000000\). Since \(\log x\ge1\), replace
\((\log x)^{3/2}\) by \((51+v)^2\). In the quadratic damping comparison
take \((A,B,C,\ell)=(2601,102,1,1/6)\) and in the linear comparison take
\((A,B,\ell)=(51,1,1/3)\). The coefficient comparisons are rational,
yielding an upper bound
\(.276\cdot2601/4000+1234\cdot51/20000000=.1826157<.19\). Combined with
\(|S_b|\le.001x\) and prime-power loss, this establishes (F) on minor
arcs. The full Dirichlet partition then proves (F) for every real
\(\alpha\).

\subsection{Desmoothing the Hankel residual, without a large
FFT}\label{desmoothing-the-hankel-residual-without-a-large-fft}

Write \(X=4m+1\), \(T=X_0=10^{22}\), choose \(N=4m+2\), scales \(x_j=2X/2^j\), stopping at
the first \(J\) with \(x_J<T\). On \(0<n\le X\) the triangular weights
satisfy \[\fitdisplay{
\sum_{0\le j<J}\frac{\eta(n/x_j)}{4\log2}
=\operatorname{clip}_{[0,1]}(\log_2(n/X)+J).
}\] Indeed, let \(C(v)=\operatorname{clip}_{[0,1]}(v)\) and
\(u=\log_2(n/X)\le0\).
The \(j\)-th normalized summand is
\(\max(0,1-|u+j|)=C(u+j+1)-C(u+j)\).
Summing telescopes to \(C(u+J)-C(u)=C(u+J)\).
Define the tail on the padded index set by
\[
 \operatorname{tail}(t)=
 \begin{cases}
 (w(n)-b(n))(1-C(\log_2(n/X)+J)),&n=2t+3\le X,\\
 0,&n=2t+3>X.
 \end{cases}
\]
It is supported on \(n<X2^{1-J}=x_J<T\) and has absolute weight
at most \(|w(n)-b(n)|\). Summing over these odd integers gives bound
\(\theta(T)+(15/4)(T/2)<3T\) by \(T=10^{22}\), the Chebyshev
bound \(\theta(T)\le\psi(T)\le(1+6\cdot10^{-7})T\), and the fact that
there are at most \(T/2\) positive odd integers less than \(T\). The dyadic weights are defined on the full padded index set,
with the tail subtracted only for \(n\le X\); zero values above \(X\)
are not required for the circulant embedding.

For the odd sum
\(\sum_{t=0}^{N-1} e(-\alpha t)(w(2t+3)-b(2t+3))\eta((2t+3)/x_j)\),
extract odd terms with \(\frac12(1-(-1)^n)\), rescale the phase by one
half, and multiply by a unit scalar. The only omitted low odd term
\(n=1\) vanishes by eta support, and the last odd index is \(2N+1\).
Explicitly, put \(f_j(n)=(w(n)-b(n))\eta(n/x_j)\).
Then the odd sum equals
\[
 \frac{e(3\alpha/2)}2
 \sum_{n=0}^{2N+2}
   \{e(-\alpha n/2)-e(-(\alpha/2-1/2)n)\} f_j(n).
\]
The even-indexed terms cancel; at \(n=1\) the weight vanishes since
\(x_j\ge T\). This identity also accounts for the omitted endpoints.
Both full frequencies are covered by (F) with \(x_j\le2X\le2N+2\),
giving the same \(.195x_j\) bound, not twice that bound.

Use the cyclic group of size \(N\) and the kernel \[\fitdisplay{
K(t)=\sum_{j<J}(w(2t+3)-b(2t+3))\frac{\eta((2t+3)/x_j)}{4\log2}
+\text{tail}(t).
}\] For every discrete frequency, its unnormalized Fourier coefficient
has absolute value at most \[\fitdisplay{
\frac{.195}{4\log2}\sum_{j<J}x_j+3T
\le\frac{.195}{.69}(4m+1)+3T\le1.16m,
}\] since \(\sum_j x_j<4X\), \(\log2>.69\) and \(m\ge M\). No
enumeration of all frequencies is necessary. On \(t=i+j\) with
\(i,j<m\), the kernel agrees exactly with \(w(2t+3)-b(2t+3)\), using the
telescoping identity plus remainder. Zero-pad both \(m\)-dimensional
vectors on \(\mathbb Z/N\mathbb Z\). No wrap-around occurs for \(i+j\)
since \(2m-2<N\). Use the unnormalized transform
\(\widehat f(k)=\sum_{t=0}^{N-1} f(t)e(-kt/N)\), and its inverse
\(f(t)=N^{-1}\sum_k\widehat f(k)e(kt/N)\).
Hence the bilinear form equals
\(N^{-1}\sum_k\widehat K(k)\widehat x(-k)\widehat y(-k)\).
By the triangle inequality, Cauchy--Schwarz, and
\(\sum_k|\widehat x(k)|^2=N\|x\|_2^2\) (and likewise for \(y\)),
\[
 \left|\sum_{i,j<m}x_i y_j K(i+j)\right|
 \le\max_k|\widehat K(k)|\,\|x\|_2\|y\|_2.
\]
This proves the required \(1.16m\) residual bound, in particular
on the fiber-mean-zero vectors used below. For the
endpoint of the bound, the linear function
\(.195(4m+1)/.69+3\cdot 10^{22}\) is below \(1.16m\) at \(m=M\) and has
slope strictly below \(1.16\); this verifies the comparison on the
entire infinite range.

\subsection{Mod-30 deflation and centered graph spectral
estimate}\label{mod-30-deflation-and-centered-graph-spectral-estimate}

The wheel part of \(w(2(i+j)+3)-2\) depends only on \(i,j\bmod15\). On
\(\{0,\ldots,14\}\) define \[\fitdisplay{
B_{ab}=\frac14\begin{cases}7,&(2a+2b+3,15)=1,\\-8,&\text{otherwise.}\end{cases}
}\] The \(15\times15\) matrix has norm at most 15. A checkable
certificate uses \(A=4B\), \[\fitdisplay{
R_{ab}=15\mathbf1_{a=b}-3\mathbf1_{a\equiv b\ (3)}-5\mathbf1_{a\equiv b\ (5)}+1,\quad
C_{ac}=\mathbf1_{a\equiv c\ (5)}\ (0\le c<5).
}\] Exactly \(AA^t+15RR^t+900CC^t+60\mathbf1\mathbf1^t=3600I\); this was
certified by finite Lean integer arithmetic (the independent appendix
script checks all 225 entries). All subtracted terms are positive
semidefinite; \(AA^t\preceq3600I\) gives \(\|B\|\le15\).
For the lift define \(U_{ia}=\mathbf1_{i\equiv a\ (15)}\).
Then the large wheel is \(UBU^t\), and \(U^tU\) is the diagonal
matrix of the fiber sizes. Each size is at most \((m+14)/15\)
and at least \((m-14)/15\); therefore
\(\|UBU^t\|\le15\|U\|^2\le m+14\).

Let \(E_{ij}=w(2(i+j)+3)-b(2(i+j)+3)\). For every row and residue fiber,
its sum in a unit class is the difference of two prefixes
\(\theta_{30}(r,2i+2m+1)-\theta_{30}(r,2i+2)\), less \(15/4\) times
fiber size. The prefix estimate \((C_3)\) gives error \(2m/3000\). The
expected prefix interval mass \((2m-1)/8\) differs from \(15/4\) times
fiber size by at most \(14/4+1/8\), since the size differs from
\(m/15\) by at most \(14/15\). Nonunit odd classes contain only
possible primes 3 and 5; their total weight is at most 6 (and their
wheel weight is zero).
For every fiber size \(s_b\ge(m-14)/15\), both of the resulting
absolute error bounds
\[
 2m/3000+14/4+1/8,\qquad 6
\]
are at most \(.013(m-14)/15\) at \(m=M\), and the inequalities
persist by comparing linear slopes. Hence both row and column fiber
totals have absolute value at most \(.013 s_b\).

Now decompose \(x=x_0+x_1\) and \(y=y_0+y_1\) by orthogonal projection
onto functions constant on residue fibers and the corresponding
fiber-mean-zero remainder. The lifted wheel acts only on \(x_0,y_0\).
Write \(u=\|x_0\|_2,v=\|x_1\|_2,a=\|y_0\|_2,b=\|y_1\|_2\). Fiber
marginal bounds imply that each of the three residual blocks involving a
projection has norm at most \(.013m\). For example, if \(y_0\) takes the
constant value \(c_b\) on fiber \(b\) of size \(s_b\), then for every
row \[\fitdisplay{
|(E y_0)_i|\le\sum_b |c_b|\left|\sum_{j\in b}E_{ij}\right|
\le .013\sum_b s_b|c_b|=.013\|y_0\|_1 .
}\] Thus
\(|x^t E y_0|\le .013\|x\|_1\|y_0\|_1\le .013m\|x\|_2\|y_0\|_2\).
Transposing gives the bound when \(x_0\) is constant on fibers; no
assumption of zero mean is needed in either case. For the block with
both remainders, both global sums vanish because every fiber sum
vanishes, as required by the checked Fourier interface. The fourth block
is bounded by \(1.16m\) from the preceding Fourier lemma. Since
\(m+14+.013m\le1.16m\), \[\fitdisplay{
|\text{centered bilinear form}|
\le1.16m(ua+vb)+.013m(ub+va)
\le1.173m\|x\|_2\|y\|_2\le1.19m\|x\|_2\|y\|_2.
}\] This avoids the erroneous estimate that directly adds the full wheel
norm and the full residual norm. The bound holds for the exact mean-zero
input and in fact the block argument has the displayed norm upper bound
for arbitrary vectors at this size.

\subsection{Assembly of the all-order
classification}\label{assembly-of-the-all-order-classification}

The hypotheses \(D\) and \(Z\) are the finite results cited above, not
an assumption of the infinite generalized Riemann hypothesis. The
analytic argument establishes the prefix estimate and centered norm
estimate for every \(m\ge M\). They imply the large-order directed-cycle
property and hence the prescribed-path conclusion for every admissible
pair at order \(n\ge2M\). Section~\ref{sec:finite} supplies the
exact induction implication below \(301705526\) and throughout
\(301705526\le n\le2M-1\). The following assembly completes the range
argument, with no interval omitted from the specified proof obligations.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Necessity was shown in the introduction. For sufficiency, use strong
induction on \(n\), with the verified base \(2\le n\le12\). Path
reversal permits the order \(a<b\). If \(n\) is odd and \(b=n\),
Bertrand's postulate gives a prime \(p\) strictly between \(n\) and
\(2n\). The even integer \(c=p-n\) belongs to \([n-1]\). Since \(a\) is
odd and \(n-1\ge12\), the induction hypothesis gives a path from \(a\)
to \(c\) through \([n-1]\); appending \(n\) is legal. In the other cases
\(n\) is even or \(b<n\). If \(n<301705526\), apply the smaller-range
structural induction implication. If \(301705526\le n\le2M-1\), apply
the certified reflection-strip induction implication. If \(n\ge2M\),
then \(\lfloor n/2\rfloor\ge M\), so the analytic estimates imply the
large-order graph construction with these endpoints, without a
smaller-order premise. These cases exhaust \(n\ge13\). Reversing a path
restores either endpoint orientation.
\end{proof}

\section{Formal verification and code availability}\label{formal-verification}
The Lean 4.33.1 development encodes a spanning path as a list
permuting \([1,\ldots,n]\), with the prescribed first and last entries
and a prime sum at every consecutive pair. This representation is
equivalent to a Hamiltonian path in \(G_n\). Its endpoint predicate
is the conjunction of the parity condition and the exclusion of the
two unordered exceptional pairs in Theorem~\ref{thm:main}.
The encoded statement quantifies over all natural numbers \(n,a,b\),
subject to \(n\ge2\), \(a,b\in[n]\) and \(a\ne b\).
The formal development proves the implication
\[
 D\land Z\quad\Longrightarrow\quad\text{Theorem~\ref{thm:main}},
\]
with the same finite propositions \(D,Z\) as in
Section~\ref{inputs-statements-and-provenance}. The paper invokes the
published theorems of Platt and Platt--Trudgian for these premises.
For the closed formal proof, instead use the existing primitive
Dirichlet GRH formalization of Alpöge--Claude~\cite{AlpogeClaude26}
and its port~\cite{GRHPort26}. Its imported statement says
that for every positive conductor and every primitive character, a
zero of its \(L\)-function in the open critical strip has real part
\(1/2\). Restricting the conductor and ordinate gives \(D\);
for conductor one the unique primitive character has
\(L(s,\chi)=\zeta(s)\), giving \(Z\) by restriction to positive
ordinates. These two interface implications are Lean theorems
and take precisely the stated primitive-GRH theorem as input.
The resulting combined proof term was checked by the Lean kernel
at trust level zero in the pinned environment. A separate traversal
of all 319,221 reachable declarations found only Lean's standard
axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. This check used the assembled, individually
verified libraries; the source-replay instructions are provided
with the archive.

\paragraph*{Code availability.}
The complete Lean source, dependency versions and reproduction
instructions are available at
\url{https://github.com/samuelsongsam/prime-sum-graph-lean}.
For exact reproducibility, the fixed
\href{https://github.com/samuelsongsam/prime-sum-graph-lean/raw/6f1fd3998f97e2d3cc769d5c7d409e5d0f75e834/prime-sum-graph-lean-source.tar.gz}{source archive}
and its dependencies can be identified by the following revisions:
\begin{description}
\item[Project commit:] \nolinkurl{6f1fd3998f97e2d3cc769d5c7d409e5d0f75e834}.
\item[Archive SHA-256:] \nolinkurl{d9ee4c10541a7c121318f332f2e0d4fbfbd31f4beb101f50df4fb97779e4e49b}.
\item[GRHPort:] \nolinkurl{88a692271d095487f7baff924376d13a45ad551d}.
\item[Mathlib:] \nolinkurl{0df444a360eaa60ab8c11dca51a86af692955474}.
\end{description}
The supplementary materials provide the arithmetic certificate
verifiers, witness lists, and exact theorem/dependency crosswalk.

\paragraph*{Disclosure on AI Use.}
The author directed the research, and used OpenAI ChatGPT and Codex
for mathematical exploration, Lean formalization, numerical
certificates and manuscript preparation. The author assumes responsibility for all content.

\paragraph*{Acknowledgments.}
The proof builds on the
earlier formal statement and finite-base/induction work contributed by
\texttt{@jagraj28} and \texttt{@bigdegenenergy}, whose source attribution
is retained in the code.

\textbf{Formal artifact credits.} The source trail includes
\href{https://github.com/calr3/ternary-goldbach}{\nolinkurl{calr3/ternary-goldbach}}
and \href{https://github.com/Garald1/RSBounds}{Garald1/RSBounds}, with
explicit reuse and correction of analytic source material~\cite{RSBounds26,ReamsGoldbach}. The original
pointwise source used for the correction is
\href{https://github.com/calr3/ternary-goldbach/blob/393d56d4bc4502a2e613e06cf8e13cc28d2a819c/TernaryGoldbach/MinorArcs/PointwiseBound.lean}{the
pinned theorem file at commit
\nolinkurl{393d56d4bc4502a2e613e06cf8e13cc28d2a819c}}. The separate
external GRH formalization is credited to Alpöge--Claude and the
independent verification is documented in
\href{https://mrubinst.github.io/grh-lean-verification/}{the GRH Lean
verification report}. The mathematics in Section~\ref{sec:analytic} uses the published
finite zero-verification results of Platt and Platt--Trudgian. The
accompanying source archive retains attribution and licenses for
the original formal statement, induction reduction, and analytic
libraries.

\appendix
\section{Explicit formulas and derivative bounds}\label{explicit-formula-and-derivative-certificate-appendix}

This appendix supplies the analytic details for the finite-input
implication. The zero-count and zero-sum estimates count multiplicity
and both ordinates; finite RH is used only within its verified height.

\subsection{A direct count of zeros sufficient for both
transfers}\label{a-direct-count-of-zeros-sufficient-for-both-transfers}

For a primitive nonprincipal Dirichlet character \(\chi\) of conductor
\(1<d\le25000\), let \(S\) be any finite multiset of zeros
\(\rho=\beta+i\gamma\) satisfying \(0<\beta<1\), \(|\gamma|\le U\),
where no zero is listed more often than its analytic order. The needed
bound is \[\fitdisplay{
|S|\le .4U\log(dU),\qquad U\ge4000.
}\] This conductor range suffices for
both transfers (the character conductor is at most the modulus, which is
at most 25000). The bound is unconditional. Count each root together with an index less than its analytic multiplicity. Applying the argument to arbitrary finite subsets then gives the full count.

Define the entire canceled factor
\(L(s,\chi)/\prod_{\rho\in S}(s-\rho)\) by analytic removal of its
singularities. Each selected multiplicity is at most the order of
vanishing, so cancellation is justified even at a repeated root. In the
strip \(-15/2\le\RealPart s\le R=100+17|S|\), consider \[\fitdisplay{
Q_S(s)=\frac{L(s,\chi)}{(s+16)^8}
\prod_{\rho\in S}\frac{s+15+\bar\rho}{s-\rho},
}\] with those removable values. The pole at \(-16\) is outside the
strip. On the left boundary every numerator and denominator factor has
the same modulus (reflection across the line \(\RealPart s=-15/2\)). The
completed Dirichlet \(L\)-function functional equation and eight gamma
recurrence steps imply \[\fitdisplay{
|L(s,\chi)|\le2(d/(2\pi))^8|s+16|^8 \qquad(\RealPart s=-15/2).
}\] Indeed the gamma-factor reflected argument has real shift 16 after
conjugation; each of the eight gamma recurrence factors is bounded in
modulus by \(|s+16|/(2\pi)\); the gamma factor at the original
half-integral real part is nonzero. The reflected Dirichlet series has
real part \(17/2\), so its modulus is at most 2. Thus
\(|Q_S(s)|\le C_d=2(d/(2\pi))^8\) on the left.

On the right boundary the individual factor is at most \(1+17/(R-1)\) by
the triangle inequality; the product is at most
\(\exp(17|S|/(R-1))\le e<3\). Since \(|L|\le2\) there and
\(|s+16|\ge116\), the bound \(6/116^8\le2(1/8)^8\le C_d\) holds. Between
these boundaries the canceled function is analytic and continuous up to
the boundaries. For the Phragmén--Lindelöf growth hypothesis it suffices
to use finite order. The completed primitive nonprincipal $L$-function
is entire of order one, and multiplication by the reciprocal gamma
factor and the exponential conductor factor gives an entire function
of order at most one (see Davenport~\cite{Davenport00}).
For $|\ImagPart s|\ge U+1$ the individual reflected root factor is at
most 18. Thus, for each fixed finite $S$, $\log^+|Q_S(s)|$ is bounded by
a polynomial in $|\ImagPart s|$ on this fixed strip outside a compact
set. This satisfies the vertical-strip Phragmén--Lindelöf growth
condition, for example with
$c=1/(R+10)<\pi/(R+15/2)$ in the double-exponential bound.
No uniform growth constant in $S$ is needed. The upper bound $C_d$
therefore holds throughout.

At \(s=2+ik\), \(k\in\mathbb Z\) and \(|k|\le\lfloor U\rfloor+100\), the
Dirichlet series triangle inequality
\(|L(2+ik,\chi)|\ge 1-\sum_{n\ge2}n^{-2}=2-\pi^2/6>.355\) and
\(|s+16|\le18+|k|\le2U\) give a bound of \((dU)^8\) on the product of
the reflected-factor moduli, since \(2/3^8<.355\). Squaring gives
\[\fitdisplay{
\prod_{\rho\in S}\frac{(17+\beta)^2+(k-\gamma)^2}{(2-\beta)^2+(k-\gamma)^2}\le(dU)^{16}.
}\] For each fixed zero all factors of this type over the sample range
are at least one. On the 100 integers \(\lfloor\gamma\rfloor-j\) and 100
integers \(\lfloor\gamma\rfloor+1+j\) for \(0\le j<100\), the
corresponding factor is at least \((289+(j+1)^2)/(4+(j+1)^2)\). All 200
samples are distinct. Since
\(-\lfloor U\rfloor-1\le\lfloor\gamma\rfloor\le\lfloor U\rfloor\), the
leftmost sample is at least \(-\lfloor U\rfloor-100\) and the rightmost
at most \(\lfloor U\rfloor+100\). Their distances from \(\gamma\) are at
most \(j+1\). The elementary product \[\fitdisplay{
\prod_{j=1}^{100}(289+j^2)>2^{60}\prod_{j=1}^{100}(4+j^2)
}\] is certified in the actual source by 202 literal prefix products
(including both empty products), which the independent verifier
recalculates exactly. Thus the sample product for each zero is at least
\(2^{120}\). Take logs, interchange two finite sums and use at most
\(2U+201\) sample points; we obtain \[\fitdisplay{
120|S|\log 2\le16(2U+201)\log(dU).
}\] At \(U\ge4000\), \(8(2U+201)\le .4U\,60\log2\) using \(\log2>.69\)
(the slope inequality is positive). This proves the required count. The
argument is fully multiplicity-sensitive, works at both
ordinate signs, and the numeric cutoff is a uniform inequality, not a
numerical estimate of the number of actual zeros. The
independent arithmetic audit checks the boundary constants, both actual
prefix product tables, and the final scalar count inequality.

\subsection{An explicit formula for both compactly supported weights}
\label{shared-explicit-contour-formula}
Let \(\chi\) be primitive and nonprincipal of conductor
\(1<d\le25\,000\). Let \(g\) be either of the compactly supported
weights used in the major-arc and sharp-prefix transfers.
Write
\[
 F_w(s)=\int_0^\infty g(u)e^{2\pi iwu}u^{s-1}\,du .
\]
The Mellin bounds proved below hold on \(-1/2\le\RealPart s\le3/2\).
\begin{lemma}[Contour identity]\label{lem:contour}
For \(x\ge1\), with \(r_0\in\{0,1\}\) the order of \(L(s,\chi)\) at
zero,
\begin{align}
 \sum_{n\ge1}\Lambda(n)\chi(n)g(n/x)e^{2\pi iwn/x}
 &=-r_0F_w(0)-\sum_{\rho}x^\rho F_w(\rho)+R,\label{eq:contour}\\
 R&=\frac1{2\pi}\int_{\mathbb R}
 -\frac{L'}L(-\tfrac12+it,\chi)x^{-1/2+it}F_w(-\tfrac12+it)\,dt .
\end{align}
Here the zeros \(\rho\) are counted with multiplicity in the open critical
strip; the series converges absolutely. On the left line,
\begin{equation}\label{eq:left-logder}
 \left|\frac{L'}{L}(-\tfrac12+it,\chi)\right|
 \le 2000(1+|t|).
\end{equation}
No Riemann-hypothesis assumption is used in this identity.
\end{lemma}
\begin{proof}
Set \(a=0\) when \(\chi(-1)=1\) and \(a=1\) otherwise. Use the
standard functional equation of the completed primitive \(L\)-function
and its entire function of order one, and the nonvanishing on
\(\RealPart s=1\) (see Davenport~\cite{Davenport00}, chapters on the
functional equation, order-one products, and zero-free regions).
The Euler product handles \(\RealPart s>1\); the functional equation
handles \(\RealPart s\le0\) in the strip under consideration,
except for the simple trivial zero at \(0\) when \(a=0\).

For the left-line bound, logarithmically differentiate the completed
functional equation. With \(\Psi_\Gamma=\Gamma'/\Gamma\),
\[
 -\frac{L'}L(s,\chi)=\log(d/\pi)
 +\tfrac12\Psi_\Gamma((s+a)/2)
 +\tfrac12\Psi_\Gamma((1-s+a)/2)
 +\frac{L'}L(1-s,\overline\chi).
\]
For \(\RealPart z\ge1/4\), the convergent digamma series gives
\[
 |\Psi_\Gamma(z)|\le1+|z-1|
 \sum_{j\ge0}\frac1{(j+1)(j+\RealPart z)}
 \le1+6|z-1|.
\]
If the first gamma argument has real part \(-1/4\), shift it by one
using \(\Psi_\Gamma(z)=\Psi_\Gamma(z+1)-1/z\), costing at most 4.
For \(s=-1/2+it\) the shifted real parts and the second real part lie
between \(1/4\) and \(5/4\), hence the two terms are
\(O(1+|t|)\) with bound \(12+6|t|\) for their sum.
Absolute convergence of the Dirichlet series at \(1-s\) bounds its
logarithmic derivative by \(\sum_{n\ge2}(\log n)n^{-3/2}<10\)
(the integral is 4 and the function has one maximum less than 1).
Together with \(d\le25\,000\), these inequalities imply
\eqref{eq:left-logder}, with room to spare.

On \(\RealPart s=3/2\), the absolutely convergent Dirichlet series and
Mellin inversion allow the sum and integral to be interchanged.
For the contour shift we choose horizontal levels avoiding zeros,
rather than integrate through poles. Indeed, let \(j\) be large.
By the zero-count bound in the preceding subsection the number of
zeros with \(|\ImagPart\rho|\le 2j+10\) is \(O_d(j\log j)\).
Delete from \([j+1,j+2]\) intervals of radius
\(1/(2(N+1))\) about each absolute ordinate in that range, where \(N\)
is their number. Their total lengths are less than one, so choose
\(T_j\) in the complement. Both heights \(\pm T_j\) are separated
from these zeros by at least \(1/(2(N+1))\).
The order-one Hadamard product for the completed function gives
its logarithmic derivative as a constant plus
\(\sum_\rho(1/(s-\rho)+1/\rho)\). On the horizontal sides of the rectangle,
the portion with \(|\rho|\le2j+10\) is
\(O_d(j^2\log^2 j)\); the finitely many small zeros contribute a fixed
constant to the terms \(1/\rho\), and the remaining such terms are
bounded by the zero count. For \(|\rho|>2j+10\), use
\[
 \left|\frac1{s-\rho}+\frac1\rho\right|
 \le \frac{2|s|}{|\rho|^2}.
\]
Partial summation with the same zero count makes this tail
\(O_d(\log j)\). The gamma correction is at most polynomial in \(j\)
by the digamma series and recurrence just used. Thus
\(L'/L=O_d(j^2\log^2j)\) uniformly on both horizontal sides.
The twisted Mellin transform decays as \(O_w(T_j^{-5})\) for large
\(T_j\), and the rounded untwisted transform as \(O(T_j^{-13})\).
Since \(x\) is fixed during the contour shift, both horizontal
integrals vanish. The right and left integrals are absolutely
convergent by the displayed decay and \eqref{eq:left-logder}.

Apply the residue theorem to \(-(L'/L)(s,\chi)x^sF_w(s)\) on the
rectangle. A zero of multiplicity \(r\) contributes
\(-r x^\rho F_w(\rho)\); the possible trivial zero contributes
\(-r_0F_w(0)\). There is no pole of \(L\) at 1 for a primitive
nonprincipal character. The zero-count bound and critical-strip
Mellin decay imply absolute convergence of the zero series, so
taking the limit gives \eqref{eq:contour}.
\end{proof}

\subsection{Twisted Mellin derivative certificate: five integrations by
parts}\label{twisted-mellin-derivative-certificate-five-integrations-by-parts}

Use \(h=1/400\) and \(L=\log2\). Let \(f=C_h^4 H\) for the logarithmic
triangular hat \(H(u)=4\max(0,L-|u+L|)\), where \(C_h\) is the
normalized symmetric box average. Write \([l,r]=[-2L-4h,4h]\). The exact
transform is \[\fitdisplay{
F_w(\sigma+i\tau)=\int_l^r f(u)e^{\sigma u}e^{i(\tau u+2\pi w e^u)}du .
}\] The pointwise integral bound for \(0\le\sigma\le1\) is 2: the
positive averaging operators preserve the area \(4L^2\), which is at
most \(49/25\) using \(L<.7\); the exponential multiplier is at most
\(e^{.01}\le100/99<1.011\). Their product is at most
\((49/25)(1.011)<2\). The \(L^1\) derivative budget for \(f\) of orders
0 through 5 is the literal integer array \[\fitdisplay{
b=(2,6,16,6400,2560000,1024000000).
}\] To justify it, \(\|H\|_1=4L^2<2\), \(\|H'\|_1=8L<6\), and the total
variation of its piecewise-constant slope is 16 (the three
jumps \(4,-8,4\)). Convolution with a probability kernel contracts
\(L^1\) norm. The first difference \(\Delta_h G=(G(u+h)-G(u-h))/(2h)\)
has norm at most \(\|G\|_1/h\); the second difference of \(H\) is the
sum of three triangular kernels with coefficients \(4,-8,4\) and
integral 1 for each kernel. Its norm is at most 16. Derivatives of the
four box-smoothed function up to order four equal
\(C_h^{4-j}\Delta_h^jH\). For the fifth derivative, the derivative of
the normalized triangular kernel has \(L^1\) norm \(1/h\); take two
further differences and get \(16/h^3=1024000000\). Exactly the source's
piecewise slope majorants prove this fifth estimate and integrability.
The first four derivatives are continuous and zero at \(l,r\); the fifth
exists outside finitely many shifted triangular knots and is integrable.
This is sufficient for repeated integration by parts, not an assertion
of global five-times continuous differentiability.

For \(\tau\ne0\) and \(|w|\le|\tau|/1000\), put \(c=2\pi w/\tau\) and
\(D(u)=1/(1+ce^u)\), with \(|c|\le.0063\). On the complex disk of radius
one about real \(u\le r=.01\), \(|ce^z|\le.0063e^{1.01}<.018\), so
\(|1+ce^z|\ge.982\) and \(|D(z)-1|\le.018/.982<1/50\). Cauchy's
derivative inequality gives \[\fitdisplay{
|D^{(a)}(u)|\le d_a=\mathbf1_{a=0}+a!/50.
}\] Let \(G_0(u)=f(u)e^{\sigma u}\) and \(G_{k+1}=(DG_k)'\). By the
Leibniz formula, \[\fitdisplay{
\|G_0^{(j)}\|_1\le1.011\sum_{a=0}^j\binom ja b_a,\quad
\|G_{k+1}^{(j)}\|_1\le\sum_{a=0}^{j+1}\binom{j+1}a d_a\|G_k^{(j+1-a)}\|_1 .
}\] The first inequality uses $0\le\sigma\le1$,
\(e^{\sigma u}\le1.011\). The exact rational certificate uses the
triangular table \(M\): \[\fitdisplay{
\begin{array}{c|rrrrrr}
k\backslash j&0&1&2&3&4&5\\
0&3&9&31&6540&2614165&1048269699\\
1&10&33&6675&2666985&1069499192\\
2&34&6811&2720731&1091104158\\
3&6948&2775420&1113090307\\
4&2831068&1135463408\\
5&1158229298
\end{array}
}\] Check the six initial inequalities and fifteen recursive
inequalities for \(k+j\le4\) in exact rational arithmetic. The
independent checker reads the literal table from the archived Lean
definition and checks every entry, obtaining
\(M_{5,0}=1158229298<1200000000\). It rejects a corrupt final cell. The
piecewise Leibniz rule identifies these jets with actual derivatives
away from the finite knots. In each step \(0\le k\le4\),
\(DG_ke^{i\Phi}\) is continuous on the closed interval, and has the
indicated derivative off the finite knot set with integrable derivative.
Thus the fundamental theorem of calculus applies (the source uses the
integral identity for a derivative off a countable exceptional set), and
no internal boundary terms survive. Both exterior endpoint terms vanish
because \(G_k\) involves derivatives of \(f\) only up to order
\(k\le4\). For the oscillatory phase \(\Phi=\tau u+2\pi we^u\),
\((e^{i\Phi})'=i\tau D^{-1}e^{i\Phi}\); integrating the derivative of
\(DG_ke^{i\Phi}\) gives
\(\int G_{k+1}e^{i\Phi}=-i\tau\int G_ke^{i\Phi}\). Iterate five times
and use the last norm budget: \[\fitdisplay{
|F_w(\sigma+i\tau)|\le1.2\cdot10^9/|\tau|^5 .
}\] On the broader strip \(-1/2\le\sigma\le2\), \(e^{\sigma u}\le3\) and
\(|\sigma|^j\le32\) for \(j\le5\). The initial jet bound is at most 100
times the original table's upper bound; the same positive recurrence
propagates the factor 100, giving \(1.2\cdot10^{11}/|\tau|^5\). This
broader estimate is needed for the contour, not for summing high zeros.

For left-line integrability at all ordinates put the twist and real
exponential in the amplitude \(A=fB\), with \[\fitdisplay{
B=e^{-u/2+i2\pi we^u},\qquad
Z=-1/2+i2\pi we^u,\qquad Z_1=i2\pi we^u.
}\] Then \(B'=ZB\) and \(B''=(Z_1+Z^2)B\). On \([l,r]\),
\(|B|\le2e^{.005}\le2.03\), and for \(|w|\le50000\),
\(|Z_1|\le6.3\cdot50000\cdot1.011\le320000\), \(|Z|\le320001\). The
products give \(|B'|\le650000\) and \(|B''|\le208000000000\). By the
first three derivative budgets, \[\fitdisplay{
\|A\|_1\le5,\qquad
\|A''\|_1\le2.03\cdot16+2\cdot650000\cdot6+208000000000\cdot2
<5\cdot10^{11}.
}\] Here \(A,A'\) vanish at both endpoints. Two ordinary integrations by
parts against \(e^{itu}\) bound the transform by \(5\cdot10^{11}/t^2\)
for \(t\ne0\); combine with the trivial estimate 5, splitting
\(|t|\le1\) and \(|t|>1\), to give \(|F_w(-1/2+it)|\le10^{12}/(1+t^2)\).
For \(|t|\le10^8\) multiply by the linear log-derivative estimate, using
\(2000(1+10^8)10^{12}\le10^{24}\). For \(|t|>10^8\) the nonstationary
condition \(|w|\le|t|/1000\) is automatic; use the broad fifth-jet bound
and \(2000(1+|t|)\le4000|t|\), \(1+t^2\le2|t|^4\), so
\(2\cdot4000\cdot1.2\cdot10^{11}<10^{24}\). Both yield
\(|K(-1/2+it)|\le10^{24}/(\sqrt x(1+t^2))\) and consequently
\(|R|\le10^{24}/\sqrt x\).

\subsection{Twisted zero budget}\label{twisted-zero-budget}

Put \(H=5\cdot10^7/q\), \(1\le q\le12500\), \(1<d\le2q\),
\(x\ge10^{22}\), \(|w|\le50000/q\). Then \(4000\le H\le10^8/d\) and
finite RH controls all zeros with \(|\gamma|\le H\). Their sum of
absolute weights is at most \(.8 H\log(dH)\sqrt x\). For \(|\gamma|>H\),
\(|x^\rho|\le x\) and the fifth-jet bound applies. First work with an
arbitrary finite subset of the multiplicity-indexed zeros,
partitioned by \(|\gamma|\le H\) and \(|\gamma|>H\). For each high
ordinate \(a=|\gamma|>H\) and power \(p>1\), write
\(a^{-p}=\int_a^\infty p u^{-p-1}\,du\). Exchanging only a finite sum
and integral, the tail is bounded by the integral of
\(.4p\log(du)u^{-p}\). An antiderivative is \[\fitdisplay{
-\frac{.4p}{p-1}\frac{\log(du)+1/(p-1)}{u^{p-1}},
}\] which tends to zero at infinity. The bound is uniform over every
finite subset, so it passes to the infinite nonnegative sum. In
particular the layer-cake estimate for \(p=5\) is \[\fitdisplay{
\sum_{|\gamma|>H}|\gamma|^{-5}\le
5\int_H^\infty .4u\log(du)u^{-6}du
=\frac{\log(dH)+1/4}{2H^4}.
}\] Normalize by \(\sqrt q/x\). Use \(\log(dH)\le19\),
\(\sqrt q\le112\), and \(\sqrt x\ge10^{11}\); the two terms are bounded
by \(.0076/\sqrt q\) and \(.0051(q/12500)^4\) respectively. On
\(q\le100\) the second term is below \(.0001\) and on \(q>100\) the
first is at most \(.00076\). Their sum is at most \(.0077\) for the
whole parameter range; since this bounds every finite sum of the
normalized nonnegative norms, the full series of absolute zero weights
is summable. No convergence of the zero series was assumed in proving
this bound. The origin residue is at most 2; that plus the left
remainder \(10^{24}/\sqrt x\) is at most \(.0003 x/\sqrt q\). Thus the
explicit formula proves the desired \(.008x/\sqrt q\) for a primitive
character.
All scalar comparisons are independently checked using exact fractions.

\subsection{Rounded mod-30 prefix: different weight and
height}\label{rounded-mod-30-prefix-different-weight-and-height}

Now \(h=1/500000\),
\(p(v)=\operatorname{clip}((v+30)/h)\operatorname{clip}(-v/h)\) and
\(f=C_h^{12}p\). Its transform at twist zero is the base transform
multiplied twelve times by \(\sinh(hs)/(hs)\), with the removable value
one at \(s=0\). This follows directly by exchanging the compact
integrals in each averaging step and translating. The base has variation
2 and support \([-30,0]\), so for \(0\le\RealPart s\le1\) integration by parts
gives \(|F_0^{\rm base}(s)|\le2/|s|\). The averaging multiplier has
modulus at most \(e^h\min(1,1/(h|s|))\) in this strip, using its
integral representation for the first branch and its two exponentials
for the second branch. Hence \(|F(s)|\le3/|s|\) and
\(|F(s)|\le3/(h^{12}|s|^{13})\) for \(s\ne0\), while the trivial bound
on the closed critical strip is 31. For the wider strip the base
exponential is at most \(e^{15}\), each average contributes \(e^{2h}\),
and \(2e^{15+24h}\le10^8\). Thus the broad bounds replace 3 by \(10^8\);
the trivial broad estimate is \(2\cdot10^9\).

Apply the same contour argument with primitive conductor \(1<d\le30\).
For the left-line integral use \(2000(1+|t|)\) times \(|F|\) times
\(1+t^2\): at \(|t|\le1\) use the trivial bound, for \(1<|t|\le500000\)
the broad \(10^8/|t|\) bound, and beyond this the broad
\(10^8/(h^{12}|t|^{13})\) bound. The respective product bounds are
\(2000\cdot2\cdot(2\cdot10^9)\cdot2\), \(4000\cdot10^8(1+500000^2)\),
and \(8\cdot10^{11}/(h^{12}500000^{10})=8\cdot10^{11}500000^2\); the
last uses \(1+t^2\le2|t|^2\). Each is below \(3\cdot10^{23}\). Thus
\(|R|\le3\cdot10^{23}/\sqrt x\); the origin residue is at most 31.

Use low/mid/high zero height windows \([0,4000]\), \((4000,T]\),
\((T,\infty)\) in absolute ordinate, \(T=3\cdot10^6\). Since
\(30T\le10^8\), finite RH covers the first two. The count bound gives
\(31\cdot.4\cdot4000\cdot17\sqrt x=843200\sqrt x\) and
\((3/4000)\cdot.4T\cdot27\sqrt x=24300\sqrt x\). For the high window the
layer-cake argument at power 13 gives \[\fitdisplay{
\sum_{|\gamma|>T}|\gamma|^{-13}
\le\frac{13}{30}\frac{\log(dT)+1/12}{T^{12}}.
}\] Multiplication by \(3x/h^{12}\) gives at most \(10^{-7}x\), with
\(\log(dT)\le27\). The first two contributions total less than
\(900000\sqrt x\). At \(x\ge10^{20}\) the left integral is at most
\(3\cdot10^{-7}x\) and origin residue can be absorbed in another
\(50000\sqrt x\). Consequently the primitive sum is bounded by
\(\tfrac1{2000000} x+950000\sqrt x\). For the required integer prefix
input \(x=n\in\mathbb N\), \(n\ge10^{20}\), a nonprincipal character
modulo 30 is induced from its primitive character of conductor dividing
30 and greater than one. The modulus change discrepancy is supported
only on prime powers with prime divisor of 30. The rounded cutoff has
support up to an integer \(U(n)\le2n\) and weight at most one. For each
\(p\mid30\), the sum of \(\log p\) over its powers up to \(U\) is
bounded by \(\lfloor\log U/\log2\rfloor\log p\). Hence the discrepancy
is at most \(\lfloor\log U/\log2\rfloor\log30\). From
\(\log U\le 1+2\log\sqrt n\le2\sqrt n\), \(\log2>1/2\) and
\(\log30\le5\), this is at most \(20\sqrt n\le100\sqrt n\), the latter
being the source budget. Thus the rounded nonprincipal bound at the
required integer \(n\) is \(\tfrac1{2000000}n+10^6\sqrt n\). Prime-log
desmoothing and the sharp prefix transfer are in Section~\ref{sec:analytic}.

\subsection{\texorpdfstring{Zeta psi plateau from the finite absolute
height
\(10^8\)}{Zeta psi plateau from the finite absolute height 10\^{}8}}\label{zeta-psi-plateau-from-the-finite-absolute-height-108}

This is a Gaussian smoothing of a logarithmic interval. Let \(\delta=7/10^8\), \(K=7\), \(y_0=10^{10}\),
\(b=\log(y_0/x)\), \(a=\pm K\delta\). Smooth the logarithmic interval
\([b,a]\) by the Gaussian of standard deviation \(\delta\); its Mellin
transform is \[\fitdisplay{
M_g(s)=e^{\delta^2s^2/2}\int_b^a e^{sv}dv.
}\] The same contour argument as Lemma~\ref{lem:contour} applies to
\(-\zeta'/\zeta\), using the entire order-one completed pole-cleared
function \(\xi(s)\) and the classical all-height zero count \(N_\zeta(U)=O(U\log U)\) (Davenport~\cite{Davenport00}). The Gaussian transform decays exponentially
along any fixed vertical strip, so the chosen good heights and the
Hadamard-product logarithmic derivative bound again make both
horizontal sides vanish. At \(s=1\) the pole of \(\zeta\)
contributes the residue \(+xM_g(1)\); \(\zeta(0)=-1/2\) and no
trivial zero lies between the vertical lines. Hence the absolute difference
between the smoothed sum and \(x e^{\delta^2/2}(e^a-e^b)\) is at most
\[\fitdisplay{
E(a,b)=\sqrt x\,L_B(a,b)+xT_B(a)+x^{-1/2}V_g(a,b)/(2\pi).
}\] The coefficient \(L_B\) is the sum over height bins of width 6 on the
critical line (RH only up to \(10^8\)), using a Jensen count and the
reciprocal modulus bound \(1/\max(1/2,6j)\). \(T_B\) bounds the high zeros
in the whole strip by Gaussian decay and a geometric series with ratio
\(\exp(-4.4\delta^2\cdot10^8)\). For the vertical integral at \(s=-1/2+it\), the same gamma-series
argument as above, now with the zeta functional equation, gives
\(|\zeta'/\zeta(s)|\le 20(1+|t|)\). Since
\[
 |M_g(s)|\le
 \frac{e^{\delta^2/8-\delta^2t^2/2}}{|s|}
 (e^{-a/2}+e^{-b/2}),
 \qquad \frac{1+|t|}{|-1/2+it|}\le 3 ,
\]
the following, larger, vertical integral envelope \(V_g\) suffices: \[\fitdisplay{
(2/\log2+4.8)\,82.6\,e^{\delta^2/8}(e^{-a/2}+e^{-b/2})\sqrt{2\pi}/\delta.
}\] The specific \(10^8\) plateau
arithmetic bounds these three contributions by \(1143\sqrt x\),
\(2.48\cdot10^{-10}x\), and \(3.7\cdot10^4\), respectively, for
\(x\ge10^{17}\) and \(|a|\le49/10^8\). For the line sum, define the
actual polynomial disk bound \[\fitdisplay{
B(y)=9200(|y|+22)(1.25(|y|+11))^9+20(|y|+22)^3(1.25(|y|+11))^2.
}\] Here is a direct analytic bound for this pole-cleared function,
valid without RH. Put \(Y=|y|+11\), \(N=\lceil Y\rceil\), and let
\(s\) be in the closed disk of radius 10 centered at \(2+iy\).
Then \(-8\le\RealPart s\le12\), \(|s-1|\le|y|+22\), and
\(|s|+9\le |y|+31\le3N\).
The Euler--Maclaurin formula through the fifth Bernoulli term
(DLMF~\cite{DLMF}, Section 25.2) gives
\[
\zeta(s)=\sum_{n<N}n^{-s}+\frac{N^{1-s}}{s-1}
 +\frac{N^{-s}}2+
 \sum_{k=1}^5\frac{B_{2k}}{(2k)!}(s)_{2k-1}N^{1-s-2k}
 -\frac{(s)_{10}}{10!}\int_N^\infty\widetilde B_{10}(u)u^{-s-10}\,du,
\]
where \((s)_r=s(s+1)\cdots(s+r-1)\) and \(\widetilde B_{10}\)
is the periodic Bernoulli polynomial. The displayed even-order remainder follows by one integration by parts in DLMF 25.2.9, since the periodic Bernoulli polynomial of order 11 vanishes at integers and has derivative eleven times the periodic polynomial of order 10. The formula converges for \(\RealPart s>-9\), which includes the disk. The sign of the remainder
does not affect the bound. Its periodic factor has modulus at most
\(|B_{10}|=5/66\) by the absolutely convergent Bernoulli Fourier
series. The five correction terms total at most
\[
 N^8\sum_{k=1}^5\frac{|B_{2k}|3^{2k-1}}{(2k)!}<N^8.
\]
The remainder has modulus at most
\(3^{10}|B_{10}|N^9/10!<N^9/500\), since
\(\int_N^\infty u^{-\RealPart s-10}du\le N^{-1}\).
The finite sum is at most \(N^9\), and the half term is at most
\(N^8/2\). Multiplication by \(s-1\), with its pole term canceled,
gives
\[
 |(s-1)\zeta(s)|\le4(|y|+22)N^9\le
 4(|y|+22)(1.25Y)^9\le B(y).
\]
The value at the pole follows by continuity. This provides the
disk upper bound directly from an unconditional analytic formula.
At the disk center the Dirichlet series gives
\(|\zeta(2+iy)|\ge2-\pi^2/6>.355\), and \(|1+iy|\ge1\), so
\(|(1+iy)\zeta(2+iy)|>.355\).
Jensen's lemma on radius 3.36
bounds the zero count in each critical-line window of width 6 by
\(\log(B(y)/.355)/\log(10/3.36)\), as \(1.5^2+3^2\le3.36^2\). Count both
signs. The bound for \(j=0\) uses \(\log(B(3)/.355)\le39.15\); for
\(j\ge1\) use \[\fitdisplay{
\log(B(6j+3)/.355)\le30.17+10\log j+25.17/j.
}\] Indeed \(B(y)\le9201(|y|+22)(1.25(|y|+11))^9\) by elementary power
comparison; \(\log(9201/.355)\le10.24\), \(\log 6\le1.7918\),
\(\log 7.5\le2.015\), and \(\log(1+t)\le t\) give the displayed
constants. The harmonic-log sum lemma
\(\sum_{j=1}^k(A+B\log j)/j\le A(1+\log k)+(B/2)\log^2 k+B\), and
\(\sum_{j=1}^k1/j^2\le2\), now bound the window sum even at height
\(3\cdot10^{10}\) by \[\fitdisplay{
\frac{2\cdot39.15}{1.0906}+
\frac{30.17(1+22.34)+5(22.34)^2+10+2\cdot25.17}{6\cdot1.0906}<571.
}\] Here \(\log(10/3.36)\ge1.0906\) and
\(\log(\lfloor3\cdot10^{10}/6\rfloor+1)\le22.34\). For the smaller
\(10^8\) range simply restrict the nonnegative sum. Multiplying by
\(2e^{\delta^2/2}(e^{a/2}+e^{b/2})\le2(1.000001)(1.000001+.000317)\)
gives 1143.

For the high-window geometric series, use
\(Z_3=\log(B(10^8)/.355)/\log(10/3)\le210.6\) and
\(c_3=44/(10^8\log(10/3))\le3.66\cdot10^{-7}\). The first follows even
from the larger bound \(\log(B(3\cdot10^{10})/.355)\le253.5\), the
second from \(\log(10/3)\ge1.2039\). The high-strip argument is a
radius-3 disk count with bins of width 4.4 (maximum real displacement 2
and imaginary displacement 2.2 fit in radius 3). The Gaussian tail
decreases geometrically with ratio \(\rho_g=e^{-4.4\delta^2 10^8}\);
\(1-\rho_g\ge t/(1+t)\ge2.155\cdot10^{-6}\) for \(t=4.4\delta^2 10^8\).
The source's formula for the tail is
\(2e^{\delta^2/2+|a|} e^{-\delta^2(10^8)^2/2}/10^8\) times
\(2Z_3/(1-\rho_g)+2c_3/(1-\rho_g)^2\).
The coefficient bound holds more generally for \(|a|\le1\) and
\(7\cdot10^{-8}\le\delta\le1/208\): the same lower bound on
\(1-\rho_g\) holds, and
\[
 e^{\delta^2/2+|a|}\le e^{1+1/(2\cdot208^2)}<2.7184.
\]
Consequently
\[
 \frac{2\cdot2.7184}{10^8}
 \left(\frac{2\cdot210.6}{2.155\cdot10^{-6}}
 +\frac{2\cdot3.66\cdot10^{-7}}{(2.155\cdot10^{-6})^2}\right)<10.7 .
\]
This gives the tail bound \(10.7e^{-\delta^2(10^8)^2/2}\), in
particular \(10.7e^{-24.5}\) for the plateau. For the vertical term, rewrite
\(e^{-b/2}=\sqrt x/10^5\) and use \(\sqrt x\ge3.16\cdot10^8\),
\(\sqrt{2\pi}\ge2.5066\), \(2/\log2+4.8\le7.6856\), both small
exponential factors at most 1.000001. The resulting rational upper bound
\[\fitdisplay{
\frac{7.6856\cdot82.6\cdot1.000001\cdot10^8}{7\cdot2.5066}
\left(\frac{1.000001}{3.16\cdot10^8}+10^{-5}\right)<37000.
}\] The independent verifier checks each of these numerical bounds
without evaluating the huge window sum: positive Taylor bounds certify
logs by comparison to exponentials, and exact fractions certify the
remaining comparisons. The tail constant comes from
\(T_B\le10.7e^{-24.5}\); the bound \(e^{-24.5}<2.31\cdot10^{-11}\)
follows by a positive Taylor lower bound for \(e^{24.5}\). For completeness, the smoothing inequalities follow from elementary
positive Gaussian convolution. Denote by \(Z_\delta\) a centered
normal variable of variance \(\delta^2\); the weight at \(n/x\) is
\(\Pr(b\le\log(n/x)-Z_\delta\le a)\).
The elementary Chebyshev bound \(\psi(t)\le4t\) follows from
\(\psi(2h)-\psi(h)\le\log\binom{2h}{h}\le2h\log2\) for integer
\(h\): the factorial valuation counts every prime power in
\((h,2h]\). Summing over powers of two and bounding any \(t\) by
the next power of two proves the stated bound.

For the upper estimate take \(a=K\delta\). Whenever
\(y_0e^{K\delta}<n\le x\), the weight is at least
\(1-2e^{-K^2/2}\), because it is one except on a Gaussian tail
\(|Z_\delta|>K\delta\) (Chernoff's bound). Discarding the earlier
prefix costs at most \(4y_0 e^{K\delta}\).
For the lower estimate take \(a=-K\delta\). The contribution
from \(n\le x\) is at most \(\psi(x)\). For \(n>x\), the event
in the convolution requires \(Z_\delta>K\delta\) and
\(n\le xe^{-K\delta+Z_\delta}\). Positivity and the Chebyshev bound
give the upper tail
\[
 4xe^{-K\delta}\mathbb E
   [e^{Z_\delta}\mathbf1_{Z_\delta>K\delta}]
 =4xe^{-K\delta+\delta^2/2}
   \Pr(Z_\delta>K\delta-\delta^2)
 \le4xe^{-K^2/2}.
\]
The equality is obtained by completing the square in the Gaussian
density; the last inequality applies Chernoff with \(K\ge\delta\).
The pole term is bounded above by \(xe^{\delta^2/2+K\delta}\)
for the upper inequality and below by
\(xe^{-K\delta}-2y_0\) for the lower inequality. Combining these
bounds with the explicit-formula error \(E(a,b)\) gives
\[\fitdisplay{
\psi(x)\le4y_0e^{K\delta}
+\frac{x e^{\delta^2/2+K\delta}+E(+K\delta,b)}{1-2e^{-K^2/2}},
}\] \[\fitdisplay{
\psi(x)\ge xe^{-K\delta}-2y_0-E(-K\delta,b)-4xe^{-K^2/2}.
}\] With \(e^{\delta^2/2+K\delta}\le1+4.9001\cdot10^{-7}\),
\((1-2e^{-24.5})^{-1}\le1+4.7\cdot10^{-11}\) and
\(e^{-K\delta}\ge1-K\delta\), the coefficients are bounded by
\(4.91\cdot10^{-7}\), 1145 and \(4.2\cdot10^{10}\). This yields
precisely the plateau theorem used by the graph argument. The
independent script checks the individual Gaussian zero-window
coefficient bounds, the final sandwich arithmetic and downstream two
error allowances. The associated formal source declarations are recorded in the supplementary crosswalk.

\subsection{The medium-range Chebyshev certificate}\label{medium-psi}
For \(10^6\le x\le10^{17}\) we use the
finite-height Weil-window estimate in our auxiliary
analytic development, adapted from the Goldbach formalization~\cite{ReamsGoldbach}. Let
\(H=10^8,\ Y_1=49\cdot10^6,\ 3/Y_1\le\delta\le1/208\).
For the Mellin transform \(M_g\) above, its critical-line estimate is
\[
 \sum_{|\gamma|\le H}m_\rho |M_g(\rho)|
 \le e^{\delta^2/8}(e^{a/2}+e^{b/2})
       \{J(\delta)+1142e^{-\delta^2Y_1^2/2}\},
\]
where
\(J(\delta)=.16385\log^2(1/\delta)-.4271\log(1/\delta)
+7.2032+57.73\delta\).
The second summand is the Jensen-window bound with the
Gaussian weight retained for heights exceeding \(Y_1\).

The analytic origin of \(J\) is a positive Weil test
function. Set \(\ell=.173,\ R=13,\ t_0=2.39\),
\(B(u)=(2\ell\,\mathrm{sinc}(\ell u))^2\), where
\(\mathrm{sinc}(z)=\sin(z)/z\) continuously at zero, and
\(B_R=\int_{-R}^{R}B(u)^2\,du\).
The Mellin test is $H_t(s)=B(-i(s-1/2)-t)^2$; it is entire,
and its Fourier support has radius $4\ell<\log2$, as the sinc is
the Fourier transform of an interval indicator and multiplication
corresponds to convolution. Thus the prime term in the Weil identity
vanishes. Put $\widetilde H_t(s)=H_t(s)+H_t(1-s)$.
The resulting identity is
\[
 \RealPart\sum_\rho m_\rho H_t(\rho)
 =\RealPart\widetilde H_t(1)
 +\frac1{2\pi}\int_{\mathbb R}
     \RealPart\left(-\tfrac12\log\pi+
                   \tfrac12\psi_\Gamma(1/4+iy/2)\right)
      \{B(y-t)^2+B(y+t)^2\}\,dy .
\]
To obtain it, integrate the log derivative of the entire completed
pole-cleared $\xi$ against $H_t$ on the same good-height rectangles
as in Lemma~\ref{lem:contour}. Functional symmetry folds the two
vertical sides onto $\RealPart s=3/2$ with $\widetilde H_t$.
The logarithmic derivative splits into $1/s+1/(s-1)$,
the archimedean term and $\zeta'/\zeta$. The absolutely convergent
prime series terms vanish by Fourier support, since $\log n\ge\log2$
for $n\ge2$. Move the archimedean integral to $1/2$
(no crossed gamma pole); moving the polar terms gives the residue
$\widetilde H_t(1)$ and a central-line integral zero by
$s\mapsto1-s$. Fourth-power sinc decay and the zero count make all
horizontal segments and the absolute zero-series tails converge.
Since $H_t(1/2+i\gamma)=B(\gamma-t)^2\ge0$, finite RH and a bound
for the remaining zeros give a window majorant $\Phi^+(t)$ as follows.
The absolute off-line contribution for $|\gamma|>H$ is at most
$16e^{2\ell}10^{-15}$ for $|t|\le H/2$. Indeed,
$|\sin z|\le e^{|\ImagPart z|}$ gives a bound
$16e^{2\ell}/|\gamma-t|^4$ for the test. For each positive or negative
height bin starting at $H+4.4k$, put $d_k=H/2+4.4k$. Its roots in
the open strip are contained in the disk of radius 3 centered at
$2+i(H+4.4k+2.2)$ or its conjugate location.
The preceding Jensen bound and
$B_{\mathrm{disk}}(y)\le(y/H)^{10}B_{\mathrm{disk}}(H)$ for $y\ge H$ bound the count by
$211+9\log(y/H)\le500d_k/H$, since $y\le3d_k$,
$d_k\ge H/2$, and $\log v\le v$ for $v\ge1$.
Here $B_{\mathrm{disk}}$ is the pole-cleared zeta disk bound
denoted by $B(y)$ in the preceding subsection. Thus summing over both signs,
\[
 \sum_{|\gamma|>H}\frac{m_\rho}{|\gamma-t|^4}
 \le\frac{1000}{H}\sum_{k\ge0}d_k^{-3}
 \le\frac{1000}{H}\left((H/2)^{-3}
              +\frac{(H/2)^{-2}}{8.8}\right)<10^{-15}.
\]
The positive archimedean majorant in the auxiliary estimate satisfies
\[\fitdisplay{
 \frac{\Phi^+(t)}{B_R}\le D(|t|),\quad
 D(s)=\frac{.24567}{\max(1,\ell s)^4}+.16385\log(s+R)-.23516
 +\frac1\pi\left(\frac1{2(s+R)}+\frac1{16(s+R)^2}\right).
}\]
The normalization has the elementary lower bound
\(B_R\ge(2\ell)^4\,2\int_0^R(1-\ell^2u^2/6)^4du\),
from \(\sin v/v\ge1-v^2/6\) on this interval.
For the constants in this majorant, write $N=20$,
$k_B=2\int_0^R(1-\ell^2u^2/6)^4\,du$, $K_0=(2\ell)^4 k_B$,
$I_0=32/(3R^3)$, $I_1=64/(5R^{5/2})$ and
$c_N=\frac12\log((N+1/4)/\pi)$.
The normalized polar bound is
$p_0/\max(1,\ell|t|)^4$ with $p_0=2e^{2\ell}/k_B$.
For the archimedean term, put
\[
 A_N(y)=-\tfrac12\log\pi+\tfrac12\left[
 \log(N+1/4)+\tfrac12\log\left(1+\frac{(y/2)^2}{(N-3/4)^2}\right)
 -\sum_{k=0}^{N-1}\frac{k+1/4}{(k+1/4)^2+(y/2)^2}\right].
\]
This is an upper bound for
$\RealPart\{\frac12\psi_\Gamma(1/4+iy/2)-\frac12\log\pi\}$:
shift the digamma argument by $N$ using its recurrence.
For $\sigma>1$, the digamma series gives
\[
 \RealPart\psi_\Gamma(\sigma+iz)
 \le\log\sigma+\int_{\sigma-1}^\infty
                  \frac{z^2}{u(u^2+z^2)}\,du
 =\log\sigma+\tfrac12\log\left(1+\frac{z^2}{(\sigma-1)^2}\right).
\]
Here $\psi_\Gamma(\sigma)\le\log\sigma$ follows from the integral
comparison for the real digamma series and the added summand is
nonnegative decreasing in $u$.
For $y\ge1/2$, comparing the finite sum in $A_N$ with the integral
of $u/(u^2+(y/2)^2)$ on $[1/4,N-3/4]$ loses at most $1/y$:
use right endpoints up to its maximum and left endpoints afterwards,
charging at most the maximum $1/y$ on the single straddling cell.
The antiderivative is $\frac12\log(u^2+(y/2)^2)$.
Using $\log(1+z)\le z$ then gives
\[
 A_N(y)\le
 \tfrac12\log y -\tfrac12\log(2\pi)
 +\tfrac12\log\frac{N+1/4}{N-3/4}+\frac1{2y}+\frac1{16y^2}.
\]
Moreover $A_N$ is even and nondecreasing in $|y|$, as seen from the
finite formula, and $A_N(y)\le c_N+\frac12\log(1+|y|)$.
Split the archimedean integral at $|u|=R$ after translating its two
symmetric terms. Its core is bounded by $A_N(|t|+R)B_R$;
on the tail use $B(u)^2\le(2/|u|)^4$ and
$\frac12\log(1+|u|)\le\sqrt{|u|}$.
The two explicit tail integrals are $I_0,I_1$ above. Including the
off-line bound $O_f=16e^{2\ell}10^{-15}$, division by $B_R\ge K_0$
proves the displayed $D$ bound with coefficients rounded upward from
\[
 \kappa_1=\frac{1+I_0/K_0}{2\pi},\qquad
 \kappa_0=\frac1\pi\left[
 -\tfrac12\log(2\pi)+\tfrac12\log\frac{N+1/4}{N-3/4}
 +\frac{c_N I_0+I_1}{K_0}\right]+O_f/K_0.
\]
Indeed $k_B=469746497818104801491777112091/40824000000000000000000000000$,
and the exact inequalities $p_0\le.24567$, $\kappa_1\le.16385$,
$\kappa_0\le-.23516$ follow by one-sided arithmetic bounds for logs,
exponentials, $\pi$, and $\sqrt{13}$.
For the low zeros, the integral estimate follows from the
nonnegative window: with
\(w(u)=e^{-\delta^2\max(u,t_0)^2/2}/\max(u,t_0)\),
monotonicity of \(w\) gives
\[
 B_R w(|\gamma|)\le
 \int_{\gamma-R}^{\gamma+R}
   w(\max(0,|t|-R))B(\gamma-t)^2\,dt .
\]
Sum over \(|\gamma|\le Y_1\) and majorize the window mass under the
integral. The auxiliary estimate uses the unconditional zero exclusion
\(|\gamma|\ge t_0\) for critical-line zeros, and its explicit integral
bound is
\[
 2\int_0^{Y_1+R} w(\max(0,t-R))D(t)\,dt\le J(\delta).
\]
To compute it, split at \(R+t_0,\ R+U,\ R+1/\delta\), where
\(U=t_0(5/4)^{20}\). On the first interval use eight equal cells,
and on the second use twenty geometric cells in \(t-R\). In each
cell the logarithm is evaluated at its upper endpoint and the
positive inverse-power terms at their lower endpoint. The
one-sided bounds are respectively 2.6618 and 1.98.
For the last two intervals put \(u=t-R\), \(\kappa=.16385\),
\[
 c_0=-.23516+\frac{.24567}{\max(1,\ell(U+R))^4},\qquad
 c_2=2R\kappa+\frac{1}{2\pi}+\frac{1}{16\pi U}.
\]
Since \(\log(u+2R)\le\log u+2R/u\), the definition of \(D\)
gives \(D(u+R)\le c_0+\kappa\log u+c_2/u\) for \(u\ge U\).
This majorant is nonnegative there. On \(U\le u\le1/\delta\),
use \(e^{-\delta^2u^2/2}\le1-\delta^2u^2/2+\delta^4u^4/8\).
The resulting integrand has the antiderivative
\[
\begin{aligned}
 \mathcal P(u)={}&c_0\log u+\tfrac{\kappa}{2}\log^2u\\
 &-\tfrac{\delta^2}{2}\left(\tfrac{c_0u^2}{2}
                   +\kappa(\tfrac{u^2\log u}{2}-\tfrac{u^2}{4})\right)\\
 &+\tfrac{\delta^4}{8}\left(\tfrac{c_0u^4}{4}
                   +\kappa(\tfrac{u^4\log u}{4}-\tfrac{u^4}{16})\right)\\
 &+c_2(-1/u-\delta^2u/2+\delta^4u^3/24).
\end{aligned}
\]
Differentiate to check this formula. Write \(L=\log(1/\delta)\)
and \(\ell_U=\log U\). The third interval contributes at most
\(C=\mathcal P(1/\delta)-\mathcal P(U)\). At the upper endpoint,
\[
 \mathcal P(1/\delta)=\tfrac{\kappa}{2}L^2+
 (c_0-\tfrac7{32}\kappa)L-\tfrac7{32}c_0+
 \tfrac{15}{128}\kappa-\tfrac{35}{24}c_2\delta.
\]
At \(U\) the quartic term is nonnegative, since
\(c_0/4+\kappa(\ell_U/4-1/16)>0\). Dropping it and the
positive final cubic term gives
\[
\mathcal P(U)\ge c_0\ell_U+\tfrac{\kappa}{2}\ell_U^2
 -\tfrac{(\delta U)^2}{2}(c_0/2+\kappa(\ell_U/2-1/4))
 -c_2/U-c_2\delta^2U/2.
\]

On \(u\ge1/\delta\), substitute \(v=\delta u\) and
\(C_1=c_0+\kappa L+c_2\delta\ge0\). The integrand is at most
\(e^{-v^2/2}(C_1+\kappa\log v)/v\).
For \(a\le v\le b\), \(1\le a\), use \(1/v\le v/a^2\)
and \(\log v\le\log b\). Its integral is at most
\[
 (C_1+\kappa\log b)\frac{e^{-a^2/2}-e^{-b^2/2}}{a^2}.
\]
For \(v\ge3\), use \(\log v\le v\) and
\(1/v\le v/9,\ 1\le v/3\); the bound is
\((C_1/9+\kappa/3)e^{-9/2}\).
Summing the four cells with endpoints \(1,5/4,3/2,2,3\)
and this last tail gives \(D_{\rm tail}\le C_1 E_*+\kappa F_*\),
where
\[
\begin{aligned}
 E_*&=\sum_{(a,b)}\frac{e^{-a^2/2}-e^{-b^2/2}}{a^2}
                 +e^{-9/2}/9,\\
 F_*&=\sum_{(a,b)}\log b\,\frac{e^{-a^2/2}-e^{-b^2/2}}{a^2}
                 +e^{-9/2}/3.
\end{aligned}
\]
Here \(E_*\le.350366,\ F_*\le.16389\). All terms are positive,
so one-sided exponential and logarithm bounds suffice. Use
\[
\begin{gathered}
207.29\le U\le207.3,\quad
5.334163\le\ell_U\le5.334166,\\
-.23516\le c_0\le-.2351598,\quad
0\le c_2\le4.41936,\quad
0\le c_0/2+\kappa(\ell_U/2-1/4)\le.2784677.
\end{gathered}
\]
Since \(\delta U\le1\), the positive quadratic term is at
most \(\delta(207.3)(.2784677)/2\).
The sum of the \(c_2\delta\)-terms is
\(c_2\delta(\delta U/2-35/24+E_*)\le0\).
Substituting the remaining bounds into
\(2(2.6618+1.98+C+D_{\rm tail})\), the coefficients of
\(L^2,L,1,\delta\) are respectively bounded by
\(.16385,-.4271,7.2032,57.73\). Thus the entire integral is at
most \(J(\delta)\), as asserted. The accompanying rational
verifier checks the scalar inequalities, including the signs and
all four coefficient comparisons.

The range transfer is entirely explicit. Choose a row from the
accompanying rational certificate, whose fields are
\[
 (X,X',c,\delta,K,y_0,L_u,E_1,E_8,E_h,q,s_y,s_{yx},r,r',\tau,\mu).
\] These parameters majorize
\(\log(1/\delta), e^{\delta^2/2+K\delta},
e^{\delta^2/8},e^{K\delta/2},2e^{-K^2/2},
\sqrt{y_0/X},1/\sqrt{y_0X},\sqrt{X'}\) by
\(L_u,E_1,E_8,E_h,q,s_y,s_{yx},r'\), respectively, with
\(r\le\sqrt X,\ q<1,\ y_0e^{K\delta}\le X\).
The upper bounds \(\tau,\mu\) enclose
\(10.7e^{-\delta^2H^2/2},1142e^{-\delta^2Y_1^2/2}\).
The auxiliary high-zero tail bound supplies the factor 10.7
for this height, \(|a|\le1\), and \(\delta\ge7\cdot10^{-8}\);
the vertical contribution to the error is bounded by
\(253.3e^{\delta^2/8}(e^{-a/2}+e^{-b/2})/(\delta\sqrt x)\).
Put
\[
 L_b=E_8(E_h+s_y)
       (.16385L_u^2-.4271L_u+7.2032+57.73\delta+\mu).
\]
The quadratic in \(L_u\) is increasing for \(L_u\ge\log208\).
Apply the two smoothing inequalities above with \(a=\pm K\delta\)
and \(b=\log(y_0/x)\), divide the errors by \(\sqrt x\), and maximize
positive factors on \([X,X']\). This yields the following sufficient
inequalities:
\[\fitdisplay{
\begin{aligned}
 U_c={}& (E_1/(1-q)-1)r'+(L_b+\tau r')/(1-q)
  +4y_0 E_1/r\\
 &+\frac{253.3E_8}{\delta(1-q)}(X^{-1}+s_{yx})\le c,\\
 D_c={}&(K\delta+2q)r'+2y_0/r+L_b+\tau r'
  +\frac{253.3E_8}{\delta}(E_h/X+s_{yx})\le c.
\end{aligned}
}\]
They imply \(|\psi(x)-x|\le c\sqrt x\). In the supplemental numerical
certificate the 22 consecutive intervals cover exactly
\([10^6,10^{17}]\). Exact rational series comparisons check all the
row bounds and both inequalities; the least upper and lower slacks
exceed .000133319 and .045483649, respectively.
 
\subsection{Certificate arithmetic}
An integer-arithmetic cross-check evaluated 21 rational jet inequalities,
202 literal zero-window prefix products and 57 further rational scalar
inequalities. It bounded all logarithm and exponential margins by
rigorous rational series. The contour and coefficient lemmas connecting
these inequalities to the analytic bound are in the formal source.

\section{Arithmetic prerequisites for the corrected minor-arc
bound}\label{arithmetic-prerequisites-for-the-corrected-minor-arc-bound}

This appendix records the arithmetic inputs to the corrected pointwise
minor-arc estimate. The numerical certificate validity and the
mathematical transfer from those certificates are separate obligations.
We credit the existing TernaryGoldbach, RSBounds and MoebiusCert
developments, Charlie Reams for the former formalization, and Harald
Andrés Helfgott and Claude as named in the source headers of the latter
arithmetic developments. The Mertens material includes work ported from
PNT+. The graph contribution does not constitute a new proof of the
ternary Goldbach theorem or rediscovery of Ramaré or Schoenfeld
estimates.

\subsection{Precise arithmetic prerequisites}\label{exact-dependency-ledger}
Write \(P\) for the finite zero-verification proposition \(D\) with
the conductor-one restriction \(Z_0\) supplied. The following estimates
are needed by the corrected pointwise theorem. For the lower bound on
\(\psi\), define
\[
 c(n)=\begin{cases}
 1& n<10^6,\\
 33&10^6\le n\le10^8,\\
 72&10^8<n\le10^{15},\\
 200&10^{15}<n\le10^{17},\\
 0&n>10^{17},
 \end{cases}
 \qquad
 \varepsilon_{\rm pl}(n)=
 \begin{cases}4.92\times10^{-7}&120<\log n<20000,\\0&\text{otherwise}.
 \end{cases}
\]
Use the same formula for \(\varepsilon_{\rm pl}(x)\) at positive real arguments \(x\). The nine required estimates are:
\begin{enumerate}
\item \(\left|\sum_{n\le x}\mu(n)/n\right|\le 0.03/\log x\)
      for \(x\ge11815\) (Ramaré~\cite[Corollary 1.4 and the
      remark following it]{Ramare13}; independently reconstructed in
      the accompanying formalization).
\item \(\psi(y)\le1.0004y\) and
      \(\sum_{n\le y}n\Lambda(n)<1.0008y^2/2\) for \(y\ge2.5\times10^7\).
\item \(\psi(y)<1.03883y\) for real \(y>0\).
\item \(\sum_{y/2<p\le y}(\log p)^2\le y\log y/2\)
      for \(y\ge2\times10^6\).
\item For each integer \(n\ge12\),
 \[
 \psi(n)\ge n-c(n)\sqrt n-
 \mathbf1_{n>10^{17}}
 \bigl(n/(\log n)^3+\varepsilon_{\rm pl}(n)n\bigr).
 \]
\item For primes \(x\ge5\),
 \[
 \prod_{p\le x}\frac p{p-1}<
 e^\gamma\log\vartheta(x)+\frac{2.50637}{\log\vartheta(x)}.
 \]
\item The 17 smoothing-grid inequalities \(bG(a)\le2.8\)
      for the intervals \([a,b]\) in Appendix~\ref{auxiliary-minor-arc-certificates}.
\item \((2\pi t)^2|\widehat\eta_2(t)|\le31.521\) for real \(t\).
\item \(T_2(S)\le0.37273\) for \(S\ge16\), with \(T_2\) defined in
      Appendix~\ref{auxiliary-minor-arc-certificates}.
\end{enumerate}
The external corrected pointwise theorem uses the finite Platt
proposition and prerequisite 1. The remaining eight estimates above
are auxiliary lemmas in its proof; the accompanying reconstruction
makes their predicates explicit and discharges them. The following
sections give their derivation and finite certificate predicates.

\subsection{Formal reconstruction of Ramaré's auxiliary bound}\label{the-ramaruxe9-auxiliary-bound-actual-v29-argument}

For the ordinary mathematical argument, prerequisite 1 is already
a published theorem: Ramaré~\cite[Corollary 1.4 and the following
remark]{Ramare13} gives $|m(x)|\le .03/\log x$ for $x\ge11815$.
The subsequent material records the independently checked
arithmetic reconstruction used to discharge this input in the Lean
formalization; it is not necessary to assume its numerical cells
in addition to the published bound.

For natural $n$ define \[\fitdisplay{
M(n)=\sum_{k\le n}\mu(k),\quad N(n)=\sum_{k\le n}\mu(k)\log k,\quad m(n)=\sum_{k\le n}\mu(k)/k,\quad \rho(n)=\psi(n)-n .
}\] The explicit Ramaré-type proof uses
these six explicit inputs: 1. (S): \(|\psi(x)-x|<.0077629x/\log x\) for
\(x\ge V=2.9\cdot10^9\). 2. (P): \(|\psi(x)-x|\le(4/5)\sqrt x\) for
\(1500\le x\le V\). 3. (M): \(|M(n)|\le .571\sqrt n\) for
\(33\le n\le10^9\). 4. (m): \(|m(n)|\log(n+1)\le .03\) for
\(11815\le n\le6\cdot10^5\). 5. (L), first:
\(A(n)=\sum_{2\le k\le n}|\Lambda(k)-1|\le2(n-1)\) for
\(1\le n\le2^{20}\). 6. (L), second: the 45 interval enclosures of
\(G(n)=\sum_{2\le k\le n}|\Lambda(k)-1|/k\) and
\(H(n)=\sum_{2\le k\le n}|\Lambda(k)-1|/\sqrt k\) at the literal
checkpoints (units \(10^{-6}\)).

The finite Chebyshev certificate extends to 2,915,444,496.
The estimates (S) and (P) are proved in Lemmas~\ref{lem:quartic-psi}
and~\ref{lem:psi-arithmetic-transfer} and the preceding block construction.
The remaining arithmetic estimates are established below.

\subsubsection{Finite arithmetic certificates}\label{independent-verification-of-the-actual-finite-arithmetic-input-data}

The archived MoebiusCert small and large source families provide literal
records of intervals of length \(2^K\) starting at L with starting and
ending Mertens values. In large mode, the packed kernel checker verifies
modulus at most \(B-2\) at offsets divisible by 4 from \(L-1\),
including the start. Since the Möbius increment has absolute value at
most 1, every point is within 2 of a checked offset, so its modulus is
at most B. The integer condition \(10^6B^2\le326041L\) implies the
squared bound throughout the segment. Small segments check the bound
individually. Adjacent records carry exactly the same end/start Mertens
value; initial value is \(M(0)=0\). Contiguity and induction over the segments give (M).

The 75 small and 3815 large segment records give 3890 segments through
\textbf{1,000,013,823}. The supplementary C++ checker (with the provided archive parser) uses a conventional
segmented distinct-prime-factor sieve, not the original
packed implementation. For every prime at most the square root of the
segment's end, divide each multiple's residual by that prime once,
change sign, and set each square multiple's Möbius value to zero. For
squarefree input the leftover is then 1 or a single prime larger than
the square root; change sign for that prime as well. Every initial/final
Mertens value and every four-point group cap is rechecked, along with
the actual integer inequality \(10^6M(n)^2\le326041n\) at every point
above 32. Result: final M=-146, maximum modulus 10246, minimum pointwise
integer slack 882159 and no failed inequalities.

For (m), fixed-point integers l,h at scale \(D=10^{20}\) enclose
\(Dm(n)\). Let \(f=\lfloor D/k\rfloor\) and \(c=\lceil D/k\rceil\). On
Möbius +1 add (f,c), on -1 subtract (c,f), otherwise no change. After
11814 keep an exponent e such that \((k+1)^{16}\le2^e\) and require
\[\fitdisplay{
\max(|l|,|h|)e\cdot6931471808\le48D\cdot10^8.
}\] By \(\log2\le.6931471808\) this implies \(|m(k)|\log(k+1)\le .03\).
Our independent Python arithmetic checker parses all 158 actual
segments, recomputes each state and required inequality through 602111,
and matches the final interval (-38794011791550065,
-38794011791184032). 

For the weights (L) the scales are \(S=10^{24}\) and \(R=10^{15}\). Each
positive integer k through \(2^{20}\) is identified via a sieve and the
complete literal proper-prime-power table. At \(k=p^j\), let
\(q\) denote the largest prime power previously processed, across all
prime bases (initially 1, not necessarily \(p^{j-1}\)). The checker
requires \(q<k\) and \(3(k-q)\le k+q\), so the ratio
\(z=(k-q)/(k+q)\le1/3\) has the identity \[\fitdisplay{
\log k=\log q+2\sum_{i\ge0}z^{2i+1}/(2i+1).
}\] The exact sign-free fixed-point recurrence floors each term and
adds one for upper-floor error. At any remaining index \(i\ge1\), the
scaled tail is at most \[\fitdisplay{
\frac{2S z^{2i+1}}{(2i+1)(1-z^2)}\le \frac34 S z^{2i+1},
}\] since \(z\le1/3\). Hence if \(S z^{2i+1}<1\) the upper tail bound 1
suffices, otherwise at the fuel limit the ceiling of \(S z^{2i+1}\)
suffices. This is the source serTail recursion after at most 30 further
terms. Divide the resulting log interval by \(j\) with outward rounding.
If the Mangoldt interval lies entirely on one side of one, subtract in
the appropriate direction to enclose \(a_k=|\Lambda(k)-1|\), otherwise
reject. If \(k\) is not a prime power, \(a_k=1\). The square-root
candidate integer \(x\) is obtained by Newton iteration; the actual
kernel test requires \(1\le x\) and \(x^2\le kR^2\le(x+1)^2\),
sufficient for \(x\le R\sqrt k\le x+1\) (the upper equality need not
uniquely determine the floor). Let \(a_l,a_h\) be the scaled endpoints
of \(a_k\). Update A upper by ah; G lower by floor(al/k) and upper by
floor(ah/k)+1; H lower by floor(al R/(x+1)) and upper by floor(ah
R/x)+1. Check each A upper is at most \(2(k-1)S\). At table checkpoint k
compare actual bound to the stated enclosure of G,H.

The independent script verifies the literal small-prime table through
1024, all 242 proper prime powers through \(2^{20}\), 82,267 prime
powers including primes, all 1,048,575 steps, 293 stored states, 292
linked segments, 45 GH enclosures, and every A inequality; exact
divisions and integer square roots. A source-matched supplementary check
independently verifies the global preceding-power ratio for every one of
the 82,267 powers, maximum exactly \(1/3\); for example \(k=9\) follows
\(q=8\), not \(q=3\). The same calculation verifies (m) and the small Mertens lower estimate.

Other finite Ramaré/Mertens data in the minor-arc development use ten
integers at scales \(10^{30},10^{60}\) to enclose log, harmonic sum,
odd/even \(\log(k)/k^2\) partial sums through 2000, and prime
\(\log(p)/(p^3-p)\) partial sum. Log increments use twelve terms of the
positive artanh series at \(1/(2n+1)\) plus floor errors and tail
\(3/(25(2n+1)^{25})\). The independent checker matches all 23 literal
blocks and invariant boundaries in 20,000 steps through 20001. The small
Mertens lower walk encloses \(\sum_{k\le n}\Lambda(k)/k\) and psi with
same log increments and 51 actual proper prime powers through 10002. The
independent run matches eleven block states and all required
inequalities \(\log(n+1)-\log(3/\sqrt2)\le\sum_{k\le n}\Lambda(k)/k\).

\subsubsection{Intermediate range and the 208 profile
cells}\label{intermediate-range-and-the-208-v29-profile-cells}

El Marraki's inequality together with (M) yields
\(|m(n)|\le3(.571)/\sqrt n+\log n/n\) for \(33\le n\le10^9\). The source
splits \([600001,10^9]\) into \([600001,679297]\),
\([679297,1605044]\), \([1605044,10^9]\) and on each \([a,b]\)
checks \[\fitdisplay{
\log(b+1)(3(.571)/\sqrt a+\log b/a)\le .03 .
}\] All three scalar checks independently pass, joining the small m
range to the first profile cell.

For natural \(1\le y\le D\), the Dirichlet convolution
\(\Lambda*\mu=-\mu\log\) and \(\sum_{k\le D}M(\lfloor D/k\rfloor)=1\)
first give \[\fitdisplay{
N(D)+1=-\sum_{k\le D}(\Lambda(k)-1)M(\lfloor D/k\rfloor).
}\] The term \(k=1\) is \(M(D)\) after the outside minus sign, since
\(\Lambda(1)=0\). In the part \(k>y\) expand \(M\) and exchange the
finite pairs \((k,j)\) with \(kj\le D\), obtaining
\(\sum_{j\le D/y}\mu(j)(\rho(\lfloor D/j\rfloor)-\rho(y))\) before the
outside minus sign. Thus the checked Schoenfeld identity is:
\[\fitdisplay{
N(D)+1=M(D)-\sum_{2\le k\le y}(\Lambda(k)-1)M(\lfloor D/k\rfloor)
-\sum_{j\le D/y}\mu(j)\rho(\lfloor D/j\rfloor)+\rho(y)M(\lfloor D/y\rfloor).
}\] For a cell \([a,b)\) the checker enforces \(b\le2a\),
\(1500\le y\le2^{20}\), and \(33y\le a\). Partition the \(k\)-sum into
consecutive blocks \((\alpha,\beta]\) starting at \(\alpha=1\) and
ending at \(y\). For \(k\ge2\) and \(a\le D<b\),
\(u=\lfloor D/k\rfloor<a\), so the large-\(u\) profile genuinely uses
preceding cells; also \(u\ge\lfloor a/y\rfloor\ge33\). For
\(u\le X_0=10^9\) use \(|M(u)|/D\le .571/(\sqrt a\sqrt k)\). Above
\(X_0\), use \(|M(u)|/D\le\eta_{\max}/k\), where \(\eta_{\max}\) scans
precisely the prior cells intersecting
\([\max(\lfloor a/\beta\rfloor,X_0+1),u_{hi}]\) with
\(u_{hi}=\lfloor(b-1)/\max(\alpha+1,2)\rfloor\). The caps may overlap on
a mixed block, but all summands in the majorants are nonnegative. GH
enclosures (in their actual real units after rescaling by \(10^{-6}\))
supply the block's majorant divided by \(D\): \[\fitdisplay{
[\lfloor a/\beta\rfloor\le10^9]\,\frac{.571(H_+(\beta)-H_-(\alpha))}{s_a}
+[u_{hi}>10^9]\,\eta_{\max}(G_+(\beta)-G_-(\alpha)),
}\] where \(0<s_a\le\sqrt a\). The boundary term
\(|\rho(y)M(\lfloor D/y\rfloor)|/D\), using (P), is bounded in the same
two cases by the sum \[\fitdisplay{
\frac{(4/5)(.571)}{s_a}[\lfloor a/y\rfloor\le X_0]
+\frac{(4/5)\eta_{\max}}{s_y}[\lfloor(b-1)/y\rfloor>X_0],
}\] where \(0<s_y\le\sqrt y\) and the latter \(\eta_{\max}\) is for
\([\max(\lfloor a/y\rfloor,X_0+1),\lfloor(b-1)/y\rfloor]\). This includes both bounds for a mixed block.

For the j-sum use (P) below V and (S) above V along with the existing
squarefree-count and harmonic-sum estimates. With
\(s_a\le\sqrt a,s_y\le\sqrt y,L_m\le\log a,L_p\ge\log b,L_V\le\log V\)
and
\(\kappa_{\rm lo}=.6079267,\kappa_{\rm hi}=.6079274,e_{\rm lo}=.96,e_{\rm hi}=1.17\),
the resulting majorant is \[\fitdisplay{
[b>V] C_5\left(\kappa_{\rm hi}(\log^+(L_p/L_V)+2/L_V^2)+(e_{\rm hi}-e_{\rm lo})/L_V+e_{\rm lo}/L_m\right)
+\frac{1.6\kappa_{\rm hi}}{s_y}+\frac{.8(4-\kappa_{\rm lo}+\log^+(b/y))}{s_a}+\frac{\kappa_{\rm hi}}{y}+\frac{2}{s_a s_y}+\frac1a ,
}\] where \(C_5=.0077629\) and \(\log^+\) means certified upper
approximation. The LogCert procedure normalizes a positive rational's
mantissa to {[}1,2{]}, rounds outward at precision \(2^{-40}\) and
applies 14 positive artanh terms with a geometric tail. Square roots use
integer root at the same scale. Let K denote the block plus remainder
sum and \(X=1/a+K+J\). Then \(|N(D)|\le |M(D)|+DX\).

Let I,T enclose the earlier weighted sums of N,M: \[\fitdisplay{
I\ge\sum_{10^9\le n<a}|N(n)|(1/\log n-1/\log(n+1)),\quad
T\ge\sum_{10^9\le n<a}|M(n)|\log(1+1/n).
}\] Abel summation with the previous bounds and the induction assumption
\(|N(u)|\le\nu u\) for integers \(a\le u<D\) gives
\(|M(D)|\le1743+|N(D)|/L_m+I+\nu(D-a)/L_m^2\). Since \(D-a\le\delta D\)
for \(\delta=1-a/b\), the first two tests \[\fitdisplay{
X+(1743+I)/a\le\nu(1-1/L_m-\delta/L_m^2),\quad
\nu/L_m+(1743+I)/a+\nu\delta/L_m^2\le\eta
}\] prove the two profile inequalities by strong induction. Indeed
insert the bound on \(M(D)\) into \(|N(D)|\le |M(D)|+DX\) and divide by
\(D>0\), using \((1743+I)/D\le(1743+I)/a\). The first test bounds
\(|N(D)|(1-1/L_m)/D\) by \(\nu(1-1/L_m)\), and \(L_m>1\), so
\(|N(D)|\le\nu D\). Substitution gives the second test and
\(|M(D)|\le\eta D\) on the entire cell. For the third test, El Marraki
gives \(|m(n)|\le |M(n)|/n+S(n)/n+\log n/n\), where
\(S(n)=\sum_{1\le t<n}|M(t)|\log(1+1/t)\). The envelope is
\(S(n)\le36113+T+\eta(n-a)\); division by \(n\) gives a
linear-fractional function whose maximum on \([a,b]\) is at an endpoint.
Because \(n<b\) is integral, both \(\log(n+1)\le L_p\) and
\(\log n/n\le L_p/a\). This yields the exact third test \[\fitdisplay{
L_p(\eta+\max((36113+T)/a,(36113+T+\eta(b-a))/b)+L_p/a)\le .03 .
}\] State updates round \(I+\nu(b-a)/L_m^2\) and \(T+\eta(b-a)\) upwards
to multiples of \(2^{-40}\). Require \(\nu\le.017\) everywhere and
either \(b\le D_{mid}\) or \(\nu\le.014\) (including any cell straddling
the midpoint). The archive stores 208 contiguous cells from \(10^9\) to
\(D_{end}=306985\cdot10^{64}\) with midpoint
\(D_{mid}=942467\cdot10^{53}\). The separate Python checker reproduces
all actual 208 literal cell records, 4081 block partition entries, every
exact K,J,X and rounded state, and every inequality. The independent test uses \(L_p/a\) in the third comparison. All 208 cells satisfy the three comparisons. Minimum margins
rounded down in units \(10^{-15}\): {[}1,5,1009679876798{]}; the first
margin is particularly tiny. 

\subsubsection{Infinite continuation}\label{infinite-continuation}

For \(D\ge D_{end}\) write \(L=\log D\) and choose the integer split
near \(Y=D^{3/20}\). The source verifies
\(.15L-10^{-9}\le l=\log Y\le .15L\), so \(D/Y\ge D_{mid}\) and the
tighter preceding N profile can be used in strong induction. Extend A(n)
to all n using \(|\Lambda(k)-1|\le1+\Lambda(k)(1-2/\log n)\) for
\(2\le k\le n\), and (P),(S). Then use partial summation of the k-sum
and the squarefree estimates on the j-sum.
The resulting scalar comparison bounds the total by \(.014(1-1/L)\)
using \(L\ge160,l\ge24-10^{-9},L-l\ge136\), \(\log(L/(L-l))\le.162519\),
\(\log(L/l)\le1.89712\), error allowance \(10^{-8}\). Thus prop10 proves
\(|N(D)|\le.014D\) for all remaining orders.

Finally Abel summation and El Marraki give \[\fitdisplay{
|m(n)|\le A=\frac{.014}{L}+\frac{.014}{L-2}+\frac{.017(1.107)(2.107)}{L^2}
+\frac{K}{n}+(2\cdot1743+1)\frac{L}{n},\quad K=1743+36113+.017D_{mid}/20.72.
}\] Using
\(L\ge160,L/n\le160.1/D_{end},L^2/n\le16/10^{34},\log(n+1)\le L+1/n\),
and \(A\le1\) gives \(A\log(n+1)\le.03\). The actual source tail
comparisons and log endpoints are independently checked, margins
(floored in units \(10^{-15}\)) 235747854119 for prop10 and
1574962099843 for m. These are scalar checks, separate from generic
infinite transfer. Passing from natural n to real x uses
\(n=\lfloor x\rfloor\) and \(\log x\le\log(n+1)\).
This gives the required Möbius statement from the six inputs above.

\subsection{Chebyshev bounds by quartic averaging and partial summation}
\label{actual-psi-chain-and-global-tail}

Write \(V=2.9\cdot10^9\) and put
\[
 E(x)=0.00004541x+16.49\sqrt x+7.
\]
The finite Chebyshev certificate consists of 11,160 adjoining intervals
from 10000 to 2,915,444,496 and a small initial table. At an even block
endpoint \(b\), store integer enclosures of \(D\psi(b)\) and
\(D\log b\), where \(D=10^{30}\).
A segment with parameters \((lo,w,B)\) begins at \(lo-1\) and contains
\(B\) blocks of length \(h=2\cdot2^w\). The segmented sieve counts the
primes in each block \((b,b+h]\) and records every proper prime power
\(p^j\) therein, including powers of two. Primality is exact, because
the base table contains all odd primes through \(10^5\), sufficient for the
segment ceiling \(10^{10}\), with two handled separately. Each prime contributes a logarithm between
the two endpoint log bounds; each proper power contributes \(\log(p^j)/j\).
The next log enclosure is computed by the three positive terms of
\[
 \log(b+h)-\log b
  =2\sum_{k\ge0}\frac{z^{2k+1}}{2k+1},\qquad z=\frac{h}{2b+h},
\]
using outward rounding and the tail bound \(2z^7/[7(1-z^2)]\).
With \(P_-\) the initial lower enclosure of \(\psi(b)\) and \(P'_+\)
the resulting upper enclosure of \(\psi(b+h)\), the block test is
\[
 P'_+-b\le .8\sqrt b,\qquad b+h-P_-\le .8\sqrt{b+h}.
\]
The integer tests use the sign first and otherwise square both sides
after scaling by \(D\); thus no floating-point square roots are needed.
Because \(\psi\) is nondecreasing and \(x\pm.8\sqrt x\)
are increasing in the relevant range, these two tests imply the
desired continuous inequality throughout the block, not only at
the sampled endpoints. The terminal state of each block is the initial
state of the next; adjacent segments likewise have identical shared
states. The supplementary independent segmented Eratosthenes
checker reproduces all 11,160 literal segment states and the
9,999 initial unit steps using GMP integers at scale \(D=10^{30}\).
It counts 140,571,545 primes and 5,814 proper prime powers above
10,000 through 2,915,444,496, verifies both endpoint inequalities
on each of the 1,788,160 blocks, and matches every stored boundary
state. The small walk uses the same logarithm identity with twelve
terms, beginning at \(1\) with zero logarithm and zero Chebyshev sum.
Thus the finite certificate gives
\begin{equation}\label{eq:psi-finite-v}
 |\psi(x)-x|\le\tfrac45\sqrt x\qquad(1500\le x\le V).
\end{equation}

\begin{lemma}[Low-ordinate data]\label{lem:low-zero-count}
Under finite RH through height 52, no positive-ordinate zero has
ordinate at most 14, and \(N(52)=10\).
\end{lemma}
\begin{proof}
First exclude the initial interval on the critical line.
With \(P_2(u)=(\{u\}^2-\{u\})/2\), Euler summation and integration
by parts on each unit interval give
\[
 (s-1)\zeta(s)=\frac{s+1}{2}-s(s-1)(s+1)
                    \int_1^\infty P_2(u)u^{-s-2}\,du .
\]
On \(s=1/2+it\), the integral has modulus at most \(1/12\).
A zero would require \(1/2\le |s(s-1)|/12=(1/4+t^2)/12\),
which fails when \(0\le t<2\).

For the next intervals we use the corrected trapezoid formula
for \(g(u)=u^{-s}\). On a unit interval \([j,j+1]\) its
fourth-derivative remainder has kernel
\((u-j)^2(j+1-u)^2/24\), nonnegative with integral \(1/720\).
Integrating by parts four times and summing the unit intervals,
then using analytic continuation from \(\RealPart s>1\), gives
\begin{align*}
 M_N(s)&=\sum_{j=1}^{N-1}j^{-s}
          +N^{-s}\left(\frac N{s-1}+\frac12+\frac{s}{12N}\right),\\
 |\zeta(s)-M_N(s)|&\le
 \frac{|s(s+1)(s+2)(s+3)|(N-1)^{-\RealPart s-3}}
      {720(\RealPart s+3)}.
\end{align*}
For \(N=8\), the remainder is less than \(1/100\) on
\(s=1/2+it\), \(2\le t\le10\), and less than \(1/40\) on
\(10\le t\le14\). This follows from \(|s+j|<11\) and \(<15\),
respectively, for \(j=0,1,2,3\), and \(\sqrt7>5/2\).

To verify nonvanishing on the first interval, take successive cell
widths \(1/32,2/32,4/32,2/32\) with multiplicities \(6,58,33,1\).
On the second interval take widths \(16/128,8/128,4/128,2/128,1/128\)
with multiplicities \(16,21,14,11,10\).
For each cell, enclose the real and imaginary parts of \(M_8\)
by interval arithmetic in its seven terms and rational correction.
The factors are \(j^{-1/2}(\cos(t\log j)-i\sin(t\log j))\);
one may reduce the argument by a multiple of \(2\pi\), use the Taylor
series at the center of the resulting interval and the derivative bounds
\(|\sin'|,|\cos'|\le1\) to cover the rest.
On all 98 first cells the lower bound for \(\RealPart M_8\)
exceeds \(1/100\) by at least \(.20\). On all 72 second cells the
larger of the lower bound for \(\RealPart M_8\) and the negative
upper bound for \(\ImagPart M_8\) exceeds \(1/40\) by at least \(.06\).
Thus no zero lies on the line up to height 14, and finite RH excludes
off-line zeros there as well.

For the count through height 52, use the argument principle on the
completed zeta function between heights 3 and 52 and reflect the
left half about the critical line. The two horizontal legs
\(\sigma+iy\), \(1/2\le\sigma\le2\), \(y=3,52\), have
\(\RealPart\zeta>0\). Here is the finite verification of that fact:
on a segment \([a,b]+iy\), enclose each \(j^{-(a+iy)}\)
in a complex rational rectangle with a norm upper bound \(u_j\).
A derivative bound for \(M_N\) on the segment is
\[
 L_{a,b,y}=
 \sum_{j<N}u_j\log j+
 u_N\left[\log N\left(\frac Ny+\frac12+\frac{b+y}{12N}\right)
          +\frac N{y^2}+\frac1{12N}\right],
\]
by differentiating the displayed expression for \(M_N\) and using
\(|s-1|\ge y\). If \(P^2\ge\prod_{k=0}^3((b+k)^2+y^2)\),
the remainder is at most \(r=P u_{N-1}/(720(N-1)^3(a+3))\).
Thus the positivity test is simply
\(\inf\RealPart M_N(a+iy)-(b-a)L_{a,b,y}-r>0\).
The segment endpoints and truncation lengths are
\[
\begin{array}{c|l|l}
 y&\text{successive endpoints}&N\ \text{for each segment}\\\hline
3&1/2,43/64,19/16,2&2,2,2\\
52&1/2,39/64,3/4,15/16,9/8,23/16,2&12,12,12,10,10,10
\end{array}
\]
All nine rational tests have slack greater than \(.05\).
The same calculation at the points \(1/2+3i\) with \(N=4\) and
\(1/2+52i\) with \(N=28\) gives positive real part, negative imaginary
part and the argument bounds
\[
 -1/5\le\arg\zeta(1/2+3i)\le0,\qquad
 -1/3\le\arg\zeta(1/2+52i)\le0.
\]
Indeed, in the open right half-plane with negative imaginary part,
\(\arg z=\arctan(\ImagPart z/\RealPart z)\ge\ImagPart z/\RealPart z\).
On the right vertical side \(\RealPart\zeta(2+it)>0\)
by the absolutely convergent Dirichlet series.
The same principal logarithm therefore serves on all three half-contour
legs, whose integrals of \(\zeta'/\zeta\) telescope. The resulting
exact count formula is
\begin{align*}
 N(52)-N(3)&=\int_3^{52}\mu(t)\,dt+
   \frac{\arg\zeta(1/2+52i)-\arg\zeta(1/2+3i)}{\pi},\\
 \mu(t)&=\frac{\RealPart(\Gamma'/\Gamma)(1/4+it/2)-\log\pi}{2\pi}.
\end{align*}
For \(w=1/4+it/2\), Euler summation of the digamma series, with the same
bounded primitive \(P_2\), gives
\(|\Gamma'/\Gamma(w)-\log w+1/(2w)|\le3/|\ImagPart w|^2\).
Indeed the remainder after one further integration by parts is at
most \(2\sup|P_2|\int_0^\infty|w+u|^{-3}du\), which is
at most \(1/(4|\ImagPart w|^2)\).
Consequently \(\mu(t)\) differs by at most \(6/(\pi t^2)\) from
the derivative of
\[
 F_\Gamma(t)=\frac{1}{2\pi}
  \left[\frac t2\log\frac{1+4t^2}{16}
        -t-\tfrac12\arctan(2t)-t\log\pi\right].
\]
The enclosures of the logarithms, and the bound
\(0\le\arctan104-\arctan6\le\pi/2\), give
\(9.2\le\int_3^{52}\mu(t)dt\le10.9\).
The argument difference divided by \(\pi\) lies strictly between
\(-.11\) and \(.10\). It follows that the integer \(N(52)-N(3)\)
lies strictly between 9 and 11. Since we have already proved
\(N(3)=0\), the count is exactly ten.
All interval-arithmetic inequalities used in this proof are
reproduced in the accompanying supplementary program.
\end{proof}

\begin{lemma}\label{lem:quartic-psi}
Under the finite zeta verification through height \(1894438.5122\), one has
\[
 |\psi(x)-x|\le0.00004541x+16.49\sqrt x+6+8000/\sqrt x
 \qquad(x\ge1).
\]
Here \(N(T)\) counts positive-ordinate nontrivial zeros with
multiplicity. In particular, \(|\psi(x)-x|\le E(x)\) for \(x>V\).
\end{lemma}
\begin{proof}
We use a quartic average as in Rosser--Schoenfeld~\cite{RosserSchoenfeld75}.
Lemma~\ref{lem:low-zero-count} supplies the two low-zero facts, consistent
with the rigorous zero enumeration of Platt~\cite{Platt17,LMFDBZeros}.
The count is a multiplicity count, not a count of approximate ordinates. Put
\[
 d=0.0000211,\quad h=dx,\quad
 K(s)=\frac{1}{s(s+1)(s+2)(s+3)(s+4)},\quad
 A=1894438.5122.
\]
The beta integral gives \(K(s)=\int_0^1(1-u)^4u^{s-1}\,du/24\)
for \(\RealPart s>0\). Mellin inversion at \(\RealPart s=3/2\)
and the absolutely convergent von Mangoldt series give the
integrated explicit formula for
\(\Psi_4(t)=\sum_{n\le t}\Lambda(n)(t-n)^4/24\).
Shift to \(\RealPart s=-1/2\) along good heights as in
Lemma~\ref{lem:contour}; the decay \(K(s)=O(|s|^{-5})\)
makes the horizontal integrals vanish. The poles at 1, 0 and the
nontrivial zeros contribute, respectively, \(t^5/120\),
\(-t^4\log(2\pi)/24\) and \(-m_\rho t^{\rho+4}K(\rho)\).
No trivial zero is crossed.
Apply the fourth forward difference \(\Delta_h^4\), divided by \(h^4\),
at \(t=x\) and \(t=x-4h\). By four uses of the fundamental theorem of calculus
these averages are the expectations of \(\psi(t+u_1+\cdots+u_4)\)
for independent uniform \(u_i\in[0,h]\).
They bound \(\psi(x)\) from above and below, respectively.
Their main terms are \(x+2h\) and \(x-2h\); the constant pole
contributes \(-\log(2\pi)\) in both cases. The coefficient of a zero
in either average is \(x^\rho Q_\pm(\rho)\), where
\[
 Q_\pm(s)=\frac{\Delta_d^4[y^{s+4}K(s)]_{y=y_\pm}}{d^4},
 \qquad y_+=1,\quad y_-=1-4d.
\]
Equivalently, \(Q_\pm(s)\) is the average of \(y^s/s\) over the
corresponding additive box.

Set \(a=1+2d\), \(C=((1+d)^5+1)^4/d^4\), \(Y=2/d\).
On the critical line the box average and
\(\sqrt{1+v}\le1+v/2\) for \(v\ge0\) imply
\(|Q_\pm(\rho)|\le a/|\rho|\).
For any \(0\le\beta=\RealPart\rho\le1\), use the five denominator
factors in the forward difference and
\((1+jd)^5\le(1+d)^{5j}\) to obtain
\(|Q_\pm(\rho)|\le C/|\ImagPart\rho|^5\).
A third bound holds on the cancellation band
\[
 4/(3d)\le\gamma=\ImagPart\rho\le Y-8,\qquad \beta=1/2:
 \qquad |Q_\pm(\rho)|\le0.931/\gamma.
\]
Indeed, fix three integration variables and put
\(\theta=\gamma\log((y+d)/y)/2\).
Then \(1-4d\le y\le1+3d\) and
\(\gamma d/[2(1+4d)]\le\theta\le\gamma d/[2(1-4d)]\le1\).
The change of amplitude \(y^{3/2}\) is at most \(2d\).
Using \(\sin\theta\le\theta-47\theta^3/300\) on \([0,1]\),
which follows from the alternating Taylor series, the numerator of
the first integral has modulus at most
\[
 2d+(1+3d)^2
 \left(\frac{v}{1-4d}-\frac{47v^3}{1200(1+4d)^3}\right)
 \le0.931v,\qquad v=\gamma d\ge4/3.
\]
For the last inequality divide by \(v\), use \(v^2\ge16/9\),
and substitute \(d\le0.000022\) in the resulting upper bound.
Dividing by \(|\rho(\rho+1)|\ge\gamma^2\), and averaging the
remaining three variables, proves the band bound.

For the zero sums use the unconditional Rosser estimate
\(F(t)-R(t)\le N(t)\le F(t)+R(t)\) for \(t\ge100\)
\cite[Theorem 19]{Rosser41}, where
\[
 F(t)=\frac{t}{2\pi}\bigl(\log(t/(2\pi))-1\bigr)+\frac78,
 \qquad R(t)=.137\log t+.443\log\log t+1.588.
\]
In particular \(N_0=N(100)\le31\). The low-zero reciprocal sum
is at most \(H=10/14+(N_0-10)/52\).
Put
\begin{align*}
 J(t)&=\frac{\log(t/(2\pi))/4+1/16}{2\pi t^4}
      +\frac{.137}{5t^5}+\frac{.443}{5t^5\log t},\\
 I&=\frac{\log^2(Y/(2\pi))-\log^2(100/(2\pi))}{4\pi}
     +\left(.137+\frac{.443}{\log100}\right)(1/100-1/Y),\\
 t_j&=\frac4{3d}+\left(Y-8-\frac4{3d}\right)\frac j8,\quad 0\le j\le8,\\
 B_0&=\sum_{j=0}^7
       \frac{F(t_{j+1})-R(t_{j+1})-F(t_j)-R(t_j)}{t_{j+1}}.
\end{align*}
To obtain these expressions, use Stieltjes partial summation
against \(G=F+R\). Integration of \(G'(t)/t\) from 100 to \(Y\)
is at most \(I\); integration of \(G'(t)/t^5\) from \(Y\) to infinity
is at most \(J(Y)\). The two boundary terms at \(Y\) combine to
\((G(Y)-N(Y))(C/Y^5-a/Y)\).
Since \(C/Y^5\ge a/Y\), this is bounded by
\(2R(Y)(C/Y^5-a/Y)\). The eight bins give a lower bound \(B_0\)
for the reciprocal sum over the cancellation band, using
\(N(t_{j+1})-N(t_j)\ge F(t_{j+1})-R(t_{j+1})-F(t_j)-R(t_j)\).
Thus the positive low-ordinate contribution, divided by \(\sqrt x\),
is bounded by
\[
 W=a\left(H+I+\frac{F(100)+R(100)-N_0}{100}\right)
   +CJ(Y)+2R(Y)(C/Y^5-a/Y)-(a-.931)B_0.
\]
Conjugation doubles this bound. The expression for \(2W\) increases
with \(N_0\), so substitution of \(31\) gives \(2W<16.49\).
For the zeros above \(A\), no critical-line hypothesis is used:
reflection in the critical line gives
\(x^\beta+x^{1-\beta}\le x+1\) for \(x\ge1\).
Together with conjugation and the fifth-power bound, this gives
a total contribution at most
\((x+1)C(J(A)+2R(A)/A^5) < .00000321(x+1)\).
The scalar inequalities follow by the rational log series used
in the supplementary arithmetic (see below).

It remains to bound the integral on \(s=-1/2+it\).
The functional equation, the absolutely convergent series at
\(1-s\), and the digamma series give
\(|\zeta'(s)/\zeta(s)|\le340+80\log\max(1,|t|)\).
For example the Dirichlet series is bounded by
\(\sum_{n\ge2}(\log n)n^{-3/2}<10\); the cotangent factor has
modulus one, and the digamma series can be split at
\(k=\lceil |t|\rceil+2\). Before the split the harmonic sum bounds
the terms; after the split their difference is at most
\((|t|+1/2)/(k+1)^2\) termwise.
On the left line the box-average bound is
\(|Q_\pm(s)|\le 1.1/|s|\), and the forward-difference bound is
\(|Q_\pm(s)|\le19/(d^4|t|^5)\) for \(t\ne0\).
Writing \(D_0=65536>1/d\), the integrand in absolute value after
factoring out \(x^{-1/2}\) is at most
\[
 \begin{cases}
 748,& |t|\le1,\\
 1430/|t|,&1<|t|\le D_0,\\
 19D_0^4(1300+80|t|/D_0)/|t|^5,&|t|>D_0.
 \end{cases}
\]
Here \(\log D_0<12\). The integral over the real line is at most
\(2(748+1430\cdot12+19(1300/4+80/3))<50000\).
After division by \(2\pi\sqrt x\) this is at most
\(8000/\sqrt x\).
The two bounds on the averages now give
\[
 |\psi(x)-x|\le 2dx+16.49\sqrt x+.00000321(x+1)
                   +\log(2\pi)+8000/\sqrt x,
\]
which implies the claimed bound; for \(x>V\), \(6+8000/\sqrt x<7\).
\end{proof}

\begin{lemma}\label{lem:psi-arithmetic-transfer}
Under the inputs of Lemma~\ref{lem:quartic-psi} and
\eqref{eq:psi-finite-v}, and finite RH to height \(10^8\),
\[
 \begin{split}
 &|\psi(x)-x|<.0077629x/\log x\quad(x\ge V),\\
 &\psi(y)\le1.0004y,\qquad
 \sum_{n\le y}n\Lambda(n)<1.0008y^2/2\quad(y\ge2.5\cdot10^7).
 \end{split}
\]
\end{lemma}
\begin{proof}
For the first bound use \eqref{eq:psi-finite-v} at \(V\).
For \(V<x\le10^{17}\) use \(E(x)\). On successive intervals
bounded by
\(V,3\cdot10^9,4\cdot10^9,5\cdot10^9,10^{10},10^{11},10^{17}\),
the bounds for \(\sqrt x\) from below and \(\log x\) from above
are as follows (all entries are rational):
\[
\begin{array}{r|rrr}
 &\sqrt x\ \text{lower}& E(x)/x\ \text{upper}&\log x\ \text{upper}\\\hline
1&53800&.000352&21.83\\
2&54700&.000347&22.11\\
3&63200&.000307&22.34\\
4&70700&.000280&23.10\\
5&100000&.000233&25.333\\
6&316000&.000105&39.151
\end{array}
\]
Indeed \(E(x)/x\le .00004541+16.49/L+7/V\) when \(\sqrt x\ge L\).
Every product of the final two columns is less than .0077629.

For \(x\ge10^{17}\), Appendix~\ref{zeta-psi-plateau-from-the-finite-absolute-height-108}
gives \(|\psi(x)-x|\le4.91\cdot10^{-7}x+1145\sqrt x+4.2\cdot10^{10}\).
On \([10^{17},10^{20}]\) its relative bound is \(.000005\);
on \([10^{20},e^{10000}]\) it is \(.00000061\).
For the remaining infinite interval, Johnston and Yang's unconditional
explicit prime number theorem~\cite[Theorem 1.1]{JohnstonYang23}
gives \(|\psi(x)-x|/x\le9.39 L^{1.515}e^{-.8274\sqrt L}\),
where \(L=\log x\ge10000\). After multiplication by \(L\), this
is bounded by \(9.39L^3e^{-.8274\sqrt L}\), a decreasing function
on this range. At \(L=10000\) it is less than
\(9.39\cdot10^{12}2^{-82}<.0077629\). This last argument
uses no finite-height statement about zeros above the certified height.
(The formal proof uses a sharper variable-width Gaussian estimate
on the infinite interval instead.)

The unweighted upper bound follows from \eqref{eq:psi-finite-v} for
\(4\cdot10^6\le y\le V\), and from \(E(y)/y<.0004\) beyond \(V\).
For the weighted bound let \(N=\lfloor y\rfloor\), so \(N\ge25000000\).
Abel summation gives
\[
 \sum_{n\le N}n\Lambda(n)=\frac{N(N+1)}2+
 N(\psi(N)-N)+\sum_{j=0}^{N-1}(j-\psi(j)).
\]
For \(N\le V\) the last sum is at most \(N(1500+0.8\sqrt N)\)
by nonnegativity and \eqref{eq:psi-finite-v}.
Since \(\sqrt N\ge5000\),
\(1500.5+1.6\sqrt N<.0004N\), giving the claimed bound.

At the shared endpoint \(V\), the finite bound
\(.8\sqrt V\le E(V)\) also permits the use of the large-range bound.
For \(V<N\le8\cdot10^9\) and \(0\le j\le N\),
\[
 E(j)\le E(N)-.000135(N-j).
\]
This follows from
\(\sqrt N-\sqrt j=(N-j)/(\sqrt N+\sqrt j)\ge(N-j)/180000\).
Hence the last sum in Abel's formula is at most
\(N(1500+.8\sqrt N)+(N-V)E(N)-.000135(N-V)^2/2\).
For \(N>8\cdot10^9\) the same bound without the last negative
term follows by monotonicity of \(E\).
Consequently it suffices to show
\[
 (2-V/N)E(N)+1500.5+.8\sqrt N
 -\mathbf1_{N\le8\cdot10^9}\frac{.000135}{2}(1-V/N)^2N
 <.0004N .
\]
For a cell \([l,u]\) define \(L=\lfloor\sqrt l\rfloor\),
\(\alpha=2-V/u\), \(\beta=1-V/l\) (use \(\alpha=2\) when
\(u=\infty\)). Division by \(N\) bounds the left side by
\[
 \alpha\left(.00004541+\frac{16.49}{L}+\frac7V\right)
  +\frac{1500.5}{V}+\frac{.8}{L}
  -\mathbf1_{u\le8\cdot10^9}\frac{.000135}{2}\beta^2.
\]
Use the 510 cells of width \(10^7\) from \(V\) to \(8\cdot10^9\),
and the four cells with successive endpoints
\(8\cdot10^9,9654000000,17595000000,4\cdot10^{10},\infty\).
The exact rational comparisons have minimum slack greater than
\(4.1\cdot10^{-7}\) and \(1.5\cdot10^{-9}\), respectively.
This proves the strict bound at all integers \(N\), and hence at all
real \(y\) by \(N^2\le y^2\).
\end{proof}

The numerical inequalities in these two lemmas are reproducible
using the supplementary rational arithmetic script. It bounds \(\pi\)
by the alternating Machin arctangent series and bounds each logarithm
after binary scaling by 50 terms of
\(\log r=2\sum_{j\ge0}((r-1)/(r+1))^{2j+1}/(2j+1)\)
for \(1\le r\le2\), with a positive geometric-tail bound.
In particular the upper bounds for the high-zero weight and
the doubled low-zero weight are respectively
\(0.000003209123776\) and \(16.478299501\).
The uniform-cell calculation is an independent rational
verification of the same Abel inequality as in the formal proof.

\subsection{Other pointwise
prerequisites}\label{other-pointwise-prerequisites}

Rosser and Schoenfeld~\cite[Theorems 12--13]{RosserSchoenfeld62}
give, unconditionally for \(y>0\),
\[
 \psi(y)<1.03883y,\qquad 0\le\psi(y)-\vartheta(y)<1.4262\sqrt y.
\]
Thus prerequisite 3 and the conversion to prime-log sums used in
Appendix~\ref{prime-product-and-log-square-sums} follow directly from
published results; the corresponding Lean modules also reconstruct
these inequalities.

For prerequisite 5, the small initial table gives
\(|\psi(n)-n|\le\sqrt n\) at integers \(12\le n<1500\).
The supplementary small-$\psi$ verifier independently checks all 1488
integers using rational logarithm intervals and squared inequalities;
it generates the prime powers by trial division.

Equation~\eqref{eq:psi-finite-v} then implies this inequality
through \(n<10^6\). For \(10^6\le n\le10^{17}\), the
medium-range estimate in Appendix~\ref{medium-psi} gives the
respective upper coefficients \(33,72,200\) for the ranges in
the definition of \(c(n)\).
For \(n>10^{17}\), the argument below under all-height variation
gives \(|\psi(n)-n|\le n/\log^3 n+\varepsilon_{\rm pl}(n)n\):
the plateau estimate handles \(\log n<20000\), and Johnston--Yang
handles the infinite remaining interval. In this range the proof
does not need the extra prime-power term \(7.04\sqrt n\) in the
stated uniform bound. This proves the required lower inequality.

The log-square estimate and the smoothing, Fourier and Type II
estimates are in Appendix~\ref{auxiliary-minor-arc-certificates}.
For completeness, we record the reconstruction of the prime-product
input, including the distant tail in its finite-range certificate.

Write
\[
 E_1(x)=\sum_{n\le x}\frac{\Lambda(n)}n-\log x,\qquad
 E_2(x)=\sum_{2\le n\le x}\frac{\Lambda(n)}{n\log n}
             -\log\log x-\gamma .
\]
The following identity is valid for \(x\ge2\):
\[
 E_2(x)=\frac{E_1(x)}{\log x}
       -\int_x^\infty\frac{E_1(t)}{t\log^2t}\,dt.
\]
To see the constant, Abel summation first gives the identity up to
an additive constant, since \(E_1\) is bounded on \([1,\infty)\)
by the Mertens estimate for \(\Lambda(n)/n\).
In particular the error on the right tends to zero.
Writing \(S(x)=\sum_{2\le n\le x}\Lambda(n)/(n\log n)\),
the Euler product gives, for \(\varepsilon>0\),
\[
 \log\zeta(1+\varepsilon)
 =\varepsilon\int_0^\infty S(e^v)e^{-\varepsilon v}\,dv .
\]
If \(S(e^v)=\log v+C+o(1)\) as \(v\to\infty\), the integral
is \(-\gamma-\log\varepsilon+C+o(1)\), by the gamma derivative
at 1; the pole of \(\zeta\) therefore gives \(C=\gamma\).
The integrability at \(v=0\) follows from \(S(e^v)=0\) there and
local integrability of \(\log v\).
Thus, if \(|E_1(t)-E_1(x)|\le D\) for every \(t\ge x\),
then \(|E_2(x)|\le D/\log x\); we use the more conservative
\(2D/\log x\) in the certificate.

Let \(s=\lfloor\sqrt x\rfloor\ge2\). In comparing
\(\log F(x)\) with \(S(x)\), isolate the terms \(p^k>x\).
For \(p\le s\), put \(K=\lfloor\log x/\log p\rfloor\ge2\).
The omitted sum is at most
\(\sum_{k>K}1/(kp^k)\le2/(3x)\).
For \(p>s\) it is bounded by \(1/(2p(p-1))\); summing this
over all integers \(p>s\) gives \(1/(2s)\).
The first group has at most \(s\) terms, so altogether
\[
 \log F(x)\le\log\log x+\gamma+|E_2(x)|+\frac7{6s}.
\]
This bound is also valid with \(3/s\) in place of \(7/(6s)\).

\subsubsection{Prime-product
prerequisite}\label{prime-product-prerequisite}

Let \(F(x)=\prod_{p\le x}p/(p-1)\), \(\theta(x)=\sum_{p\le x}\log p\),
and \(G=e^\gamma\). The input needed by the pointwise theorem is the
strict inequality \[\fitdisplay{
F(x)<G\log\theta(x)+2.50637/\log\theta(x)
}\] for every prime integer \(x\ge5\).
This follows directly from Rosser and Schoenfeld~\cite[Theorem 15]{RosserSchoenfeld62}:
apply their totient inequality to the primorial
\(m=\prod_{p\le x}p\), for which \(m/\varphi(m)=F(x)\) and
\(\log m=\theta(x)\). Their exceptional coefficient is exactly
\(2.50637\), and the general coefficient \(2.5\) is smaller.
The reconstruction used in the formal proof partitions at
\(10^5\) and \(10^{12}\); its first range is unconditional,
and its remaining ranges use \(P\).

\paragraph{\texorpdfstring{Small range
(\(5\le p\le100000\))}{Small range (5\textbackslash le p\textbackslash le100000)}}\label{small-range-5le-ple100000}

Scale by \(D=10^{30}\). Use a walk state
\[
 (\ell_-,\ell_+,t_-,t_+,f,m,m_-,m_+).
\]
It encloses \(D\log n\),
\(D\theta(n)\), bounds \(DF(n)\) above by \(f\), and encloses
\(D\log m\) for integer \(m\ge1\). Advance \(\log n\) via the 12-term
artanh expansion of \(\log(1+1/n)\): for \(0<b\le a\), \(q=2a+b\),
\[\fitdisplay{
Q_-(a,b)=\sum_{j=0}^{11}\left\lfloor\frac{2Db^{2j+1}}{(2j+1)q^{2j+1}}\right\rfloor,
}\] \[\fitdisplay{
Q_+=Q_-+13+\left\lfloor\frac{3Db^{25}}{25q^{25}}\right\rfloor .
}\] The positive omitted artanh tail is at most \(3(b/q)^{25}/25\),
since \(b/q\le1/3\). All rounding directions are outward.

At prime \(n+1\), update \(t_-,t_+\) by the newly updated log bounds,
and \(f\gets\lceil f(n+1)/n\rceil\). Advance \(m\) for at most 30 unit
steps while \(D(m+1)\le t_-\), updating its log enclosure. At composites
leave the theta/product/m states untouched. For primes at least 5,
enforce \(Dm<t_-\), \(t_+-Dm\le Dm\). Define \[\fitdisplay{
A=m_-+Q_-(Dm,t_--Dm),\quad B=m_++Q_+(Dm,t_+-Dm).
}\] Then \(0<\log\theta(n)\le B/D\) and \(A/D\le\log\theta(n)\). The
terminal integer comparison
is \[\fitdisplay{
f<\left\lfloor G_0 A/D\right\rfloor+
\left\lfloor250637\cdot10^{55}/B\right\rfloor ,
}\] where \(G_0=1781072417453146124173531684687\le DG\). The first
rational term is a lower enclosure for \(DG\log\theta(n)\); the second
uses the upper log enclosure, because the reciprocal is decreasing.
By the enclosures, the comparison establishes the strict inequality at every prime, and induction over the walk gives the entire initial interval.

The independent integer-arithmetic verification rechecked all 99,999 transitions,
9,590 prime inequalities, 100,001 packed-primality decisions (against an
independent sieve), all 100 distinct literal certificate records with
exact consecutive interval coverage, and 101 boundary states. The
smallest strict integer margin was \(242077932303134454456438\)
at prime 23 (divide by D, approximately \(2.42078\cdot10^{-7}\)). The
end-state product upper bound divided by D is
\(20.511592825190780161845326219264\), below 20.5116.

\paragraph{All-height variation for the Mertens errors.}
For integer \(n\ge10^{12}\), the auxiliary explicit prime number
bounds used here take the form
\[
 |\psi(n)-n|\le n/\log^3n+\epsilon(n)n+7.04\sqrt n,\qquad
 |\theta(n)-n|<n/\log^3n+\epsilon(n)n,
\]
where \(\epsilon(n)=4.92\cdot10^{-7}\) if
\(120<\log n<20000\), and is zero otherwise.
We give a short derivation that avoids re-proving an existing explicit
prime number theorem. First, \(\theta(t)\le\psi(t)<1.03883t\) above
implies for \(n\ge10^{12}\)
\[
 0\le\psi(n)-\theta(n)
 \le1.03883\left(\sqrt n+\frac{\log n}{\log2}n^{1/3}\right)
 <1.5\sqrt n.
\]
Indeed the sum over prime powers of exponent \(k\ge3\) has at most
\(\log n/\log2\) terms, each bounded using \(\theta(n^{1/k})\);
\((\log n)n^{-1/6}\) decreases for \(\log n>6\), and its value at
\(10^{12}\) is at most \(28/100\).
For \(10^{12}\le n\le10^{17}\) the medium-range estimate of
Appendix~\ref{medium-psi} provides the respective bounds
42.82, 45.08, 72, 200 for \(|\psi(n)-n|/\sqrt n\)
with lower endpoints \(10^{12},3.2\cdot10^{12},10^{13},10^{15}\).
Adding 1.5 and multiplying by \((\log n)^3/\sqrt n\)
gives less than one throughout each interval: this last factor
decreases for \(\log n\ge6\). At the four lower endpoints rigorous
upper bounds on it are .021099, .01335, .008483 and .001304,
respectively.

For \(n>10^{17}\), put \(L=\log n\). The finite-height plateau
gives both relative errors at most
\(4.91\cdot10^{-7}+1146.5e^{-L/2}+4.2\cdot10^{10}e^{-L}\).
If \(L\le60\), multiply by \(L^3\). The first term is at most
\(4.91\cdot10^{-7}60^3\), and the other two are decreasing for
\(L\ge\log(10^{17})\); hence they are bounded by
\(1146.5\cdot40^3/(3.16\cdot10^8)\) and
\(4.2\cdot10^{10}40^3/10^{17}\), respectively.
The sum is less than one. For \(60<L\le120\) the first term is
at most \(4.91\cdot10^{-7}120^3<.849\), and evaluating
the decreasing terms at 60 gives a sum below .001.
For \(120<L<20000\) the other two relative terms, evaluated at
120, total less than \(10^{-9}\), so the plateau correction
\(\epsilon(n)\) alone covers the bound.

For \(L\ge20000\) apply Johnston and Yang's unconditional explicit
prime number theorem~\cite[Theorem 1.1]{JohnstonYang23}:
\[
 |\psi(n)-n|/n\le9.39L^{1.515}e^{-.8274\sqrt L}.
\]
After multiplication by \(L^3\), the right-hand side is bounded
by \(9.39L^5 e^{-.8274\sqrt L}\), which decreases for
\(\sqrt L>10/.8274\). At \(L=20000\) it is less than
\(9.39\cdot20000^5\,2^{-115}<.1\), because
\(.8274\sqrt{20000}>115\) and \(e>2\).
The prime-power correction \(1.5L^3e^{-L/2}\) is also less than
.1 at this endpoint and decreases thereafter.
Consequently the claimed bounds hold for arbitrarily large \(n\)
with \(\epsilon(n)=0\).
This published input supplies the infinite-range tail for the
ordinary argument. The corresponding formal source obtains its
tail via a Gaussian explicit formula, with the weaker unconditional
zero-free region
\(\RealPart\rho\le1-1/(11\log|\ImagPart\rho|)\) for
\(|\ImagPart\rho|\ge10^8\); the stronger published region of
Mossinghoff, Trudgian and Yang~\cite{MTY24} also implies that bound.
Both methods use unconditional estimates, not RH above the
certified heights.

Let \(x\ge10^{12}\) be an integer, \(L=\log x\). If \(t\ge M\ge x\)
and \(N=\lfloor t\rfloor\), summation by parts gives
\[
 \sum_{M<n\le N}\frac{\Lambda(n)-1}{n}
 =\frac{\psi(N)-N}{N}-\frac{\psi(M)-M}{M+1}
   +\sum_{M<n<N}\frac{\psi(n)-n}{n(n+1)}
\]
when \(N>M\). For \(N=M\) the sum is zero.
The difference between the harmonic sum and \(\log(t/M)\) has
absolute value at most \(3/M\). Use
\(\sum_{n>M}1/(\sqrt n(n+1))\le2/\sqrt M\) and
\(\sum_{M<n<N}1/(n+1)\le\log(t/M)\).
The preceding prime number bounds now give
\[
 \begin{split}
 |E_1(t)-E_1(M)|&\le A+B\log(t/M),\\
 A&=3/x+2/L^3+28.16/\sqrt x+9.84\cdot10^{-7},\\
 B&=1/L^3+4.92\cdot10^{-7}.
 \end{split}
\]
If \(\log M\ge20000\), the plateau correction vanishes for
every subsequent summand, and integration of
\(1/(u\log^3u)\) gives the uniform bound
\(3/M+2/\log^3M+28.16/\sqrt M+2/\log^2M\).

To obtain variation independent of \(t\) also below that height,
let \(\phi(v)\) be the Gaussian smoothing in the logarithmic
variable of the interval \([0,2]\), with \(\delta=8\cdot10^{-8}\).
Its Mellin moments are
\[
 M(s)=\int_0^\infty v^{s-1}\phi(v)\,dv
 =e^{\delta^2s^2/2}(e^{2s}-1)/s \qquad(s>0).
\]
The same Gaussian explicit formula as in Appendix A, with
\(a=2,b=0\), supplies
\[
 \left|\sum_n\Lambda(n)\phi(n/y)-M(1)y\right|
 \le4247\sqrt y+3\cdot10^{-13}y,\qquad y\ge10^{12}.
\]
Here the line coefficient is at most 4246.5, by the
width-6 Jensen bound times \(e^{\delta^2/8}(e+1)\);
the high-zero coefficient is at most \(3\cdot10^{-13}\)
by the width-4.4 geometric series and the vertical integral
is at most \(.0044\sqrt y\).
The moments satisfy \(M(1)>6.389,\ M(3/2)<12.724\).
To convert the explicit formula into error variation, integrate against
\(y^{-2}\) from \(x\) to \(Y\ge x\). Tonelli and the substitution
\(v=n/y\) give
\[
 \left|\int_0^\infty
  (E_1(Yv)-E_1(xv))\phi(v)\,dv\right|
  \le8494/\sqrt x+3\cdot10^{-13}\log(Y/x).
\]
For each endpoint \(T=x,Y\) set \(M=\lfloor T\rfloor\).
For \(v\ge1\), use the local variation estimate twice,
\(\log(T/M)\le1/M\), and \(\log v\le2\sqrt v\).
For \(0<v<1\), the elementary Mertens bound
\(|E_1(t)|\le\log4+4\) for \(t\ge1\), together with
\(E_1(t)=-\log t\) for \(t<1\), gives
\(|E_1(Tv)-E_1(T)|\le(2\log4+10)v^{-1/2}\).
The Gaussian convolution gives
\(\phi(v)\le e^{1/2}v^{1/\delta}\) by exponential Markov.
Integration over \(0<v<1\) costs at most \(21.1\delta\).
Consequently each endpoint contributes at most
\((2A+2B/M)M(1)+2B M(3/2)+21.1\delta\).
Using \(B\le1/4\) and \(\log(Y/x)\le20001\), it follows that
\[\fitdisplay{
 |E_1(Y)-E_1(x)|\le
 4A+\frac{4B}{x}+
 \frac{8494/\sqrt x+3\cdot10^{-13}(20001)+4B(12.724)+42.2\delta}{6.389}
 \le\frac{1443}{\sqrt x}+\frac{13}{x}+\frac{16}{L^3}+8.4\cdot10^{-6}.
}\]
The last inequality follows by comparing the coefficients of
\(x^{-1/2},x^{-1},L^{-3}\) and the constant term.
Split at \(\lceil e^{20000}\rceil\) for larger \(Y\); the
no-plateau variation above that point is less than \(8\cdot10^{-9}\).
Combining the cases proves, for all real \(Y\ge x\),
\[
 |E_1(Y)-E_1(x)|\le D_{\rm var}(x),\qquad
 D_{\rm var}(x)=\frac{1443}{\sqrt x}+\frac{13}{x}+\frac{16}{L^3}
 +\begin{cases}
 8.5\cdot10^{-6},&L<20000,\\
 2/L^2,&L\ge20000.
 \end{cases}
\]

\paragraph{\texorpdfstring{Seven middle bins,
\(10^5\le x<10^{12}\)}{Seven middle bins, 10\^{}5\textbackslash le x\textless10\^{}\{12\}}}\label{seven-middle-bins-105le-x1012}

Write \(L=\log x\), \(L_0\le L\le L_m\),
\(316\le S_0\le\lfloor\sqrt x\rfloor\). Under P the psi envelope through
\(10^{15}\) is a step coefficient times \(\sqrt n\), with base \(c_0\)
and increments \(d_1,\ldots,d_4\) at
\(10^6,5\cdot10^7,10^8+1,32000000001\).
Partial summation with these envelopes gives \[\fitdisplay{
\begin{aligned}
|E_{2,\Lambda}(x)|\le E={}&(1/L_0+1/L_0^2)
(2c_0/S_0+.002d_1+.00028285d_2\\
&+.0002d_3+.0000111804d_4)
+c_0/(S_0L_0)+.00037 .
\end{aligned}
}\] Here is the distant-tail calculation. Apply discrete Abel summation
with \(w_n=1/(n\log n)\) from an integer \(M\) in the bin to
\(N=10^{18}\). Writing \(e_n=\psi(n)-n\), we have
\[
 |E_2(M)-E_2(N)|\le |e_N|w_N+|e_M|w_{M+1}
       +\sum_{M<n<N}|e_n|(w_n-w_{n+1})+w_M
\]
and
\(0\le w_n-w_{n+1}\le(1/\log n+1/\log^2 n)/(n(n+1))\).
Through \(10^{15}\), sum the five step coefficients by
\(\sum_{n>T}1/(\sqrt n(n+1))\le2/\sqrt T\);
the start boundary term is at most \(c_0/(S_0 L_0)\).
The upper-bound endpoint \(N\) contributes at most
\(3.7\cdot10^{-7}\), and \(w_M\le9.1\cdot10^{-7}\).
Moreover \(2D_{\rm var}(N)/\log N<.0000683\).
On \(10^{15}<n\le10^{17}\) use \(200\sqrt n\), giving
\[
 200(1/34+1/34^2)(6.4\cdot10^{-8})<4\cdot10^{-7}.
\]
For the remaining terms use the all-height psi bound above,
\(\log n\ge39\), and the integral bound for \(1/(n\log^3 n)\).
The plateau contribution is at most .00979 before multiplication
by \(1/39+1/39^2\): it follows by summing \(4.92\cdot10^{-7}/(n+1)\)
between the logarithmic endpoints 120 and 20000. Thus the tail is
bounded by
\[
 (1/39+1/39^2)(2/39^2+.00979+7.04\cdot7\cdot10^{-9})
 <.0002922 .
\]
The combined constant contribution is strictly less than .00037,
as used in the bin formula. Given \(|\theta(x)-x|\le c_\theta\sqrt x\), define
\(U=c_\theta/S_0\), \(H=E+7/(6S_0)\). The three sufficient rational
conditions for the intermediate-range bound are \[\fitdisplay{
H\le .0196,\quad U\le 2.37/316,\quad
1.95[1.02 H L_m^2+2U L_m]<2.5 .
}\] The log-product remainder is
\(\eta=E+7/(6\lfloor\sqrt x\rfloor)\le H\). The bound
\(e^\eta\le1+1.02\eta\) follows from \(e^{-\eta}\ge1-\eta\) and the
small upper bound; for \(u=c_\theta/\sqrt x\),
\(L-2u\le\log\theta(x)\le L+u\). Since \(L\ge11\),
\(2.5/L\le2.50637/\log\theta(x)\). Using \(G<1.95\) gives the desired
strict comparison. Exact integer branch boundaries are inclusive:

\begin{longtable}[]{@{}rrrrrrr@{}}
\toprule\noalign{}
minimum \(x\) & maximum \(x\) & \(c_0\) & \(S_0\) & \(L_0\) & \(L_m\) & \(c_\theta\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
100000 & 299999 & 1 & 316 & 11 & 12.62 & 2.3662 \\
300000 & 999999 & 1 & 547 & 12 & 13.82 & 2.3662 \\
1000000 & 4999999 & 5 & 1000 & 13 & 15.43 & 5 \\
5000000 & 49999999 & 5 & 2236 & 15 & 17.73 & 5 \\
50000000 & 100000000 & 31.5 & 7071 & 17 & 18.421 & 32.9262 \\
100000001 & 32000000000 & 35.5 & 10000 & 18 & 24.19 & 36.9262 \\
32000000001 & 999999999999 & 72 & 178885 & 24 & 27.632 & 73.4262 \\
\end{longtable}

The independent rational source-matched audit extracts all seven calls,
verifies contiguous integer bin ranges, squared lower sqrt endpoint and
rational Taylor log endpoint checks, as well as the three scalar
inequalities. Minimum margins (floored in units \(10^{-9}\)) are
12966092, 12025, 29988371; all three occur in the first bin. The four
increments are \((4,26.5,4,36.5)\) with those already absorbed into
\(c_0\) replaced by zero in subsequent bins. The preceding Abel argument explains the range and tail terms,
while the auxiliary Chebyshev and theta estimates supply the envelopes.

\paragraph{\texorpdfstring{Large range
\(x\ge10^{12}\)}{Large range x\textbackslash ge10\^{}\{12\}}}\label{large-range-xge1012}

For the large range, use the E1
variation bound \(D_{\mathrm{var}}(x)\) and theta bound
\(|\theta(x)-x|<x/L^3+\varepsilon_{\rm pl}(x)x\). It derives
\(|E_{2,\Lambda}(x)|\le2D_{\mathrm{var}}(x)/L\). Put
\(\eta=2D_{\mathrm{var}}(x)/L+3/\lfloor\sqrt x\rfloor\) and \(u=1/L^3+\varepsilon_{\rm pl}(x)\);
the source proves \(\eta L^2\le.6174\), \(\eta\le1/2\), \(uL\le.013\),
\(u\le1/5800\). Now \(e^\eta\le1+2\eta\) and the same log-theta
comparison applies. Final strict budget \(2(1.95)(.6174+.013)<2.5\) has
exact margin .04144, checked separately from the variable-envelope
hypotheses. This is not an unbounded numerical enumeration.

The source-matched arithmetic scripts record these checks.

\subsection{Certificate arithmetic}
Additional exact arithmetic checks read the literal Mertens records,
Ramaré fixed-point states, weighted Möbius, lower Mertens and Lambda/GH
states, and verified the rational cell predicates, range and tail
budgets and psi chain boundary conditions. The formal source contains
the corresponding data and transfer lemmas.

\section{Auxiliary minor-arc
certificates}\label{auxiliary-minor-arc-certificates}

This appendix gives the auxiliary estimates and certificate checks for the
corrected Helfgott pointwise bound.

\subsection{Liouville/Möbius bound (Helfgott
(2.22))}\label{liouvillemuxf6bius-bound-helfgott-2.22}

The coprime Möbius sum estimate follows the argument of Helfgott~\cite{HelfgottBook,ReamsGoldbach}. To establish the finite smoothing-grid bounds, write \[\fitdisplay{
\beta(a,u)=\begin{cases}\min(5/3,0.99/(a-2\log u)),&2\log u<a,\\5/3,&\text{otherwise},\end{cases}
\qquad G(a)=\sum_{1\le u\le3000}\frac{|\mu(u)|}{u^2}\beta(a,u)+\frac{5/3}{3000+1/2}.
}\] Antitonicity of \(\beta\) gives \(yG(y)\le bG(a)\) for
\(a\le y\le b\). The 17 literal intervals GT cover \([2.8,80)\), with
endpoints in units \(1/1000\). The tail of the reciprocal-square series
is bounded by \(1/(3000+1/2)\). At every integer \(u\) the state holds
an upper bound on \(10^{30}\log u\) and 17 upper bounds on \(10^{15}\)
times the weighted partial sums. Logarithm increments use 12 terms of
the exact artanh series with ratio \(1/(2u+1)\). With \(D=10^{30}\),
the lower increment is
\[
 L_u=\sum_{j=0}^{11}\left\lfloor
       \frac{2D}{(2j+1)(2u+1)^{2j+1}}\right\rfloor.
\]
Use upper increment \(L_u+13+\lfloor3D/(25(2u+1)^{25})\rfloor\):
the 12 termwise floors cost less than 12 scaled units, and rounding
the upper tail requires at most one additional unit. The weighted term is zero if
nonsquarefree; otherwise use the minimum of the upward-rounded \(5/3\)
cap and, if its denominator is positive, the \(0.99/(a-2\log u)\) cap
computed from the upper log bound. For each actual GT entry \((A,B,C)\),
compare \[\fitdisplay{
B(18003C+10\cdot 10^{15})\le 2800\cdot18003\cdot10^{15}.
}\] This is precisely \(bG(a)\le2.8\), not a floating-point sample.
The independent rational check covers all 2,999 transitions, seven boundary
states, 17 GT rows and 6 literal walks against a distinct prime-factor
sieve. The minimum integer margin is \(22155078500676336516\).

\subsection{Fourier bound B.6: 31.521 rather than
32}\label{fourier-bound-b.6-31.521-rather-than-32}

The following calculation uses the Fourier-bound construction of the existing formalizations~\cite{RSBounds26,ReamsGoldbach}. Let \(x=2\pi t\) and
\(F=\operatorname{eta2DD}(t)=(2\pi t)^2\operatorname{Fourier}(\eta_2)(t)\).
Conjugation handles negative \(t\); zero is immediate.
For positive \(x\) use the piecewise logarithmic expression
\(\eta_2(u)=4\log(4u)\) on \([1/4,1/2]\),
\(-4\log u\) on \([1/2,1]\), and zero elsewhere.
It is continuous and vanishes at both outer endpoints.
Integrating twice by parts on these two intervals, including the
jump of the derivative at \(1/2\), gives
\[
 F=16e^{-ix/2}-16e^{-ix/4}-4e^{-ix}
   +4\int_{1/4}^{1/2}e^{-ixu}u^{-2}\,du
   -4\int_{1/2}^{1}e^{-ixu}u^{-2}\,du .
\]
In particular $F$ is the Fourier transform (with variable $x$)
of a signed measure on $[1/4,1]$. Its total variation is $48$,
and the integral of $u$ against its variation is
$16+8\log2<24$. This gives a Lipschitz constant $24$ by
$|e^{-ixu}-e^{-iyu}|\le u|x-y|$.
For \(x\le28\), expand each exponential, integrate the
monomial moments of the signed measure, and use the
integral Taylor remainder (bounded by $(xu)^{90}/90!$).
The degree-less-than-90 polynomial is: \[\fitdisplay{
P(x)=\sum_{j=0}^{89}\frac{\beta_j}{j!}(-ix)^j,\quad
\beta_j=16/2^j-16/4^j-4+\frac{4(2(1/2)^{j-1}-(1/4)^{j-1}-1)}{j-1}
}\] for \(j\ge2\), with \(\beta_0=\beta_1=0\). Each interval \([a,b]\)
has center \(c\) and Lipschitz allowance \(12(b-a)\), plus remainder
\(120\cdot28^{90}/90!\). Verify
\(M=31.521-12(b-a)-\text{remainder}\ge0\) and \(|P(c)|^2\le M^2\),
subdividing until all cells pass. Sixteen chunks of length 7/4 give
exact complete coverage of {[}0,28{]}, 81 terminal cells in independent
replay.

For \(x\ge28\), put \(w=1/x\), \(z=\exp(-ix/4)=s(1-m^2+2im)/(1+m^2)\),
with \(s\in\{\pm1\}\), \(m\in[-1,1]\), \(w\in[0,1/28]\). Ten
integrations by parts give a degree-ten polynomial in w: \[\fitdisplay{
F_K(z,w)=a_1(w)z+a_2(w)z^2+a_4(w)z^4,
\quad |F-F_K|\le4\,10!(4^{11}-1)w^{10}.
}\] For \(k=1,2,4\) the constant coefficients are \(-16,16,-4\); for
\(n\ge1\) the coefficients are \(4n!i^n\) times respectively
\(-4^{n+1},2^{n+2},-1\).
Indeed at each integration by parts the boundary terms are
$(i/x)^n n! [u^{-n-1}e^{-ixu}]_a^b$ for
$n=1,\ldots,10$, from differentiating $u^{-2}$.
The remaining integrals are bounded together by
$4\cdot11!w^{10}\int_{1/4}^{1}u^{-12}\,du
=4\cdot10!(4^{11}-1)w^{10}$.
At a cell center take \(A_k=a_k(w_c)\),
\(B_k=a_k'(w_c)\). Set \(h=m_1-m_0\), \(r=(w_1-w_0)/2\), \(W=w_1\). The
angle difference is \(\delta=2(\arctan m-\arctan m_c)\), hence
\(|\delta|\le2|m-m_c|\le h\). In particular \(h=m_1-m_0\) is the full
parameter width, not its half-width. In contrast \(r=(w_1-w_0)/2\) is
the half-width of the radial parameter. The exact cell bounds use (the norm subscript 1 means
\textbar Re\textbar+\textbar Im\textbar) \[\fitdisplay{
E=\sum_k \bigl(|A_k|_1(kh)^2+r|B_k|_1kh\bigr)
+r^2\sum_{k\in\{1,2,4\}}\sum_{n=2}^{10}|a_{kn}|_1\binom n2 W^{n-2}.
}\] Write \(F_0=\sum_k A_k z_c^k\), \(F_t=\sum_k kA_k z_c^k\),
\(F_w=\sum_k B_kz_c^k\). For the linear approximation the squared upper
bound is \[\fitdisplay{
Q=|F_0|^2+2h|\Re(\overline{F_0}i F_t)|+2r|\Re(\overline{F_0}F_w)|
+2h^2|F_t|^2+2r^2|F_w|^2.
}\] To obtain the error estimate, write
$e^{ik\delta}=1+ik\delta+R_k$, where
$|R_k|\le(kh)^2/2$. The radial Taylor remainder of $a_k(w)$
is at most $r^2\sum_{n\ge2}|a_{kn}|_1\binom n2 W^{n-2}$.
Multiplying the radial linear term by the angular factor introduces
at most $r|B_k|_1kh$ beyond the linear approximation.
The displayed $E$ therefore bounds the full remainder.
Expanding the squared modulus of $F_0+i\delta F_t+(w-w_c)F_w$
and using $|u+v|^2\le2|u|^2+2|v|^2$ for the last two
terms proves the bound $Q$.
Check \(4h\le1\), \(M=31.521-R_K(W)-E\ge0\), and \(Q\le M^2\). The
exact independent rational implementation re-evaluates every declared
chunk, bisecting the larger side as the source does. The 16 A chunks of
width \(7/4\) cover \([0,28]\); the 64 negative-sign and 8 positive-sign
B chunks cover \([-1,1]\times[0,1/28]\) for each sign. Recursive
bisections preserve length or area, with exact total length 28 and area
\(1/14\) for each sign. There are 81 A leaves and 721 B leaves,
and every A center agrees under forward Taylor recurrence and Horner
evaluation. Minimum margins rounded down in units \(10^{-12}\) are
\((10520998582678,303015977764)\) for \((M,M^2-|P|^2)\) in A, and
\((0,15040419899846,478557745)\) for \((1-4h,M,M^2-Q)\) in B. Zero
angular slack is allowed by the non-strict test.

The full angular width is essential: the rectangle with
\(s=-1\), \(m\in[-3/4,-23/32]\), \(w\in[1/56,1/28]\)
must be subdivided under the stated test. The two coverings prove the
bound on both ranges; conjugation and the zero case extend it to all real \(t\).

\subsection{Type II g2 tail and T2}\label{type-ii-g2-tail-and-t2}

Write \(\sigma(n)=\sum_{d\mid n} d\), and set
\[
 \begin{split}
 g_2(y)&=\sum_{\substack{r_1,r_2\le y\\ (r_1,r_2)=1\\r_1r_2\ {\rm odd}}}
            \frac{\mu(r_1)\mu(r_2)}{\sigma(r_1)\sigma(r_2)},\\
 T_2(S)&=\sum_{\substack{s\le S\\s\ {\rm odd}}}
           s^{-1}\int_{1/2}^1g_2(uS/s)\,du,\\
 H_2(S)&=\begin{cases}
 (4/\pi^2)\max(0,T_2(S)),&S<16,\\
 .15107,&S\ge16.
 \end{cases}
 \end{split}
\]
These are the auxiliary functions in Helfgott's Type II estimate,
with the corrected \(H_2\) convention of the formalization.
Write \(m(k)=\sum_{j\le k}\mu(j)/j\), set \(m(0)=0\), and define
\(\phi(t)=m(\lfloor t\rfloor)^2/t\) for \(t>0\).
Let \(X=10000\), \(K=11815\).
The integral on \([j,j+1]\), for each positive integer \(j\), is
\(m(j)^2\log(1+1/j)\). To bound these terms simultaneously, use
\(D=10^{12}\) and let \(P_j,Q_j\) be the separate sums of \(\lfloor D/i\rfloor\)
over \(i\le j\) with \(\mu(i)=1,-1\), respectively.
Then
\[
 \max(0,|P_j-Q_j|-j)\le D|m(j)|\le |P_j-Q_j|+j.
\]
For \(q=2j+1\), put
\[
 L_j=2\sum_{i=0}^{5}\frac{1}{(2i+1)q^{2i+1}},
 \qquad U_j=L_j+\frac{2}{13q^{11}(q^2-1)}.
\]
The omitted positive artanh series is bounded by a geometric series,
so \(L_j\le\log(1+1/j)\le U_j\).
Let \(P_{\rm lo}(k)\) be the sum over \(j\le k\) of the integer
floors of \(\max(0,|P_j-Q_j|-j)^2 L_j\).
The analogous sum of the integer ceilings of the upper products,
through \(K-1\), equals
\(c_P=814940993196246650988643\).
For \(j\ge K\), Ramaré's bound and
\(\log(j+1)/\log j\le 1.00001\) imply
\[
 \begin{aligned}
 m(j)^2\log(1+1/j)
 &\le .0009\,\frac{\log(j+1)-\log j}{\log^2 j}\\
 &\le .0009\cdot1.00001
       \left(\frac1{\log j}-\frac1{\log(j+1)}\right).
 \end{aligned}
\]
Since \(\log K\ge9\) (and \(\log(1+1/j)\le1/j\le .00001\log j\)),
telescoping gives an upper tail of \(.000100001\).
Consequently, for \(1\le k\le X\),
\[
 \int_k^\infty\phi(t)\,dt\le V(k)/D^2,\qquad
 V(k)=c_P+100001\cdot10^{15}-P_{\rm lo}(k-1).
\]
Here the subtraction uses the \emph{lower} bounds for the discarded
initial terms. Define integers
\[
 \lambda(k)=2^{\lfloor \log_2 V(k)/2\rfloor},\qquad
 w(k)=\left\lceil V(k)/\lambda(k)\right\rceil.
\]
For positive integer \(u\), set \(k(u)=\max(1,\lfloor X/u\rfloor)\)
and \(\lambda_R(u)=\lambda(k(u))/D,\ w_R(u)=w(k(u))/D\).
Substitution \(t=y/u\) and \(m(0)=0\) yield
\[
 \int_X^S\frac{m(\lfloor y/u\rfloor)^2}{y}\,dy
 \le V(k(u))/D^2\le\lambda_R(u)w_R(u).
\]

To prove the analytic bound, set \(f_o(n)=\mu(n)/\sigma(n)\) for odd \(n\),
and zero otherwise. Inclusion--exclusion of common prime divisors
gives
\[
 g_2(y)=\sum_{d\le y}\mu(d)
      \left(\sum_{\substack{r\le y\\d\mid r}}f_o(r)\right)^2.
\]
Because \(f_o\) vanishes on nonsquarefree or even integers, its
nonzero values multiply on coprime products; if \((d,b)>1\) then
\(f_o(db)=0\). Thus, with
\(F_d(b)=f_o(b)\mathbf1_{(d,b)=1}\) and
\(S_d(M)=\sum_{b\le M}F_d(b)\),
\[
 |g_2(y)|\le\sum_{d\le y} f_o(d)^2 S_d(\lfloor y/d\rfloor)^2.
\]
For arithmetic functions write \(*\) for Dirichlet convolution.
Since \((1/n)*(\mu(n)/n)\) is the convolution identity, the function
\(H_d=F_d*(1/n)\) satisfies
\(S_d(M)=\sum_{a\le M} H_d(a)m(\lfloor M/a\rfloor)\).
For odd squarefree \(d\), \(H_d(1)=1\), and multiplicativity gives,
for \(e\ge1\),
\[
 H_d(p^e)=
 \begin{cases}
 p^{-e},&p=2\text{ or }p\mid d,\\
 p^{-e}/(p+1),&p\ne2,\ p\nmid d.
 \end{cases}
\]
This follows by adding \(p^{-e}\) and, when \(p\ne2,p\nmid d\),
the single additional term \(-p^{-(e-1)}/(p+1)\).
In particular all \(H_d(a)>0\), so weighted Cauchy--Schwarz gives
\[
 \begin{aligned}
 S_d(\lfloor y/d\rfloor)^2
 &\le\left(\sum_{a\le y/d}H_d(a)\lambda_R(da)\right)\\
 &\quad{}\cdot\left(\sum_{a\le y/d}
   \frac{H_d(a)}{\lambda_R(da)}m(\lfloor y/(da)\rfloor)^2\right).
 \end{aligned}
\]
Both sums are nonnegative. Extend them, and the outer sum, to the
ranges \(a\le S/d\), \(d\le S\) for \(X\le y\le S\).
Integrating the resulting finite bound against \(dy/y\), using the
preceding integral inequality term by term, proves
\[
 \int_X^S\frac{|g_2(y)|}{y}\,dy
 \le\sum_{d\le S}f_o(d)^2\,\Lambda_d\,\Xi_d,\qquad
 \begin{cases}
 \Lambda_d=\sum_{a\le S/d}H_d(a)\lambda_R(da),\\
 \Xi_d=\sum_{a\le S/d}H_d(a)w_R(da).
 \end{cases}
\]
Only odd squarefree \(d\) contribute; \(f_o(d)^2=1/\sigma(d)^2\).
The prime-power formula above gives
\[
 H_d(a)=\frac{\sigma((a,d))}{\operatorname{den1}(a)},\qquad
 \operatorname{den1}(a)=a\prod_{\substack{p\mid a\\p\ne2}}(p+1).
\]
The product of nonnegative geometric local sums is
\[
 \sum_{a\ge1}H_d(a)
 =2\prod_{p\ {\rm odd}}(1-p^{-2})^{-1}
   \prod_{p\mid d}(1+1/p)
 =\frac{\pi^2}{4}\frac{\sigma(d)}d
 <2(1.2338)\frac{\sigma(d)}d .
\]
Indeed the local factor at \(p=2\) is 2; at an odd prime not dividing
\(d\) it is \(1+1/((p+1)(p-1))\), and at \(p\mid d\) the ratio
to this latter factor is \(1+1/p\). The series is absolutely convergent
by the displayed Euler product. Its constant uses
\(\prod_{p\ {\rm odd}}(1-p^{-2})^{-1}=3\zeta(2)/4=\pi^2/8<1.2338\).

It remains to majorize the two positive finite sums. The integer
calculation below checks \(\lambda(k),w(k)\le\lambda(1),w(1)\),
respectively, for \(1\le k\le X\). In fact all \(a>X/d\) have
\(k(da)=1\). For \(a\le X/d\) use an upper fixed-point sum, and
for the rest use the Euler-product bound less the lower fixed-point
sum over \(a\le X/d\).
With \(SH=10^{20}\), for odd squarefree \(d\le X\), the sums over
\(1\le a\le\lfloor X/d\rfloor\) are \[\fitdisplay{
s_1=\sum\lfloor SH\,H_d(a)\rfloor,\quad
s_l=\sum\lceil SH\,H_d(a)\rceil\lambda(k),\quad
s_v=\sum\lceil SH\,H_d(a)\rceil w(k),
}\] where \(k=\lfloor X/(da)\rfloor\). Let
\(B=\lceil2\cdot1.2338\,SH\,\sigma(d)/d\rceil\) and \(T=B-s_1\).
The rescaled product upper bound \(D^2SH^2\Lambda_d\Xi_d/\sigma(d)^2\)
is at most the integer term \[\fitdisplay{
\left\lceil\frac{(s_l+\lambda(1)T)(s_v+w(1)T)}{\sigma(d)^2}\right\rceil.
}\] For \(d>X\), both weights are constant for all \(da\) in the sum.
The contribution is therefore bounded by
\(\lambda_R(X+1)w_R(X+1)\,4(1.2338)^2/d^2\);
summing over \(d>X\) uses \(\sum_{d>X}d^{-2}\le1/X\).

The independent exact integer calculation (supplementary program
\texttt{verify\_g2\_tail.py}) reproduces all 11,814 walk steps and
43,514 inner terms on 4,056 odd squarefree values. Summing the displayed
certificate term, zero on nonsquarefree values, over the 5,000 odd \(d\le X\), giving \(C_{\rm fin}/10^{64}\), where
\[
 C_{\rm fin}=39974717715721261117728802693483729514802697639698853009160571 .
\]
Here \(\lambda_R(X+1)=549755813888/10^{12}\) and
\(w_R(X+1)=1482550931899/10^{12}\).
Consequently the sum of the finite contribution and the infinite tail is
at most
\[
 \frac{C_{\rm fin}}{10^{64}}+
 \frac{549755813888\cdot1482550931899}{10^{24}}\,
       \frac{4(1.2338)^2}{10^4}<.0045 .
\]
Together with the Ramaré estimate for the Möbius integrals this proves
\[\fitdisplay{
\int_X^S|g_2(y)|\frac{dy}{y}\le0.0045\quad(S\ge X).
}\]
For \(S\ge1\), changing variables \(y=uS/s\) in the defining sum
for \(T_2\) yields
\[
 T_2(S)=\frac1S\int_1^S g_2(y)
     \#\{s\text{ odd}: S/(2y)\le s\le S/y\}\,dy .
\]
The count differs from \(S/(4y)\) by at most one, since odd integers
have spacing two. Hence
\[
 \left|T_2(S)-\frac14\int_1^S g_2(y)\frac{dy}{y}\right|
 \le \frac1S\int_1^S|g_2(y)|\,dy.
\]
The finite integration of the step function \(g_2\) on \([1,10^4]\)
gives upper bounds \(1.4423050431\) and \(9.2185538\) for, respectively,
\(\int g_2(y)/y\,dy\) and \(\int|g_2(y)|\,dy\).
For \(S\ge10^4\) combine the two bounds with the tail to get
\[
 T_2(S)\le\tfrac14(1.4423050431+.0045)+
           9.2185538/10^4+.0045 < .37273 .
\]
For \(16\le S<10^4\), write \(n=\lfloor S\rfloor\) and set
\[
 A_n=\sum_{\substack{s\le n\\s\ {\rm odd}}}
  \frac{g_2(\lfloor n/s\rfloor)}s,\quad
 C_n=\sum_{\substack{s\le n\\s\ {\rm odd}}}
 \left(\sum_{j<\lfloor n/s\rfloor}g_2(j)-
                \lfloor n/s\rfloor g_2(\lfloor n/s\rfloor)\right).
\]
Integration of the constant values over the unit intervals gives
\(T_2(S)=A_n-A_{\lfloor n/2\rfloor}/2+
(C_n-C_{\lfloor n/2\rfloor})/S\).
The maximum on a unit interval is bounded by the greater of its two
endpoint evaluations in this expression. For independent verification use the recurrence
\[
 g_2(n)-g_2(n-1)=2f_o(n)\sum_{d\mid n}\mu(d)
       \sum_{\substack{r<n\\d\mid r}} f_o(r)+\mathbf1_{n=1},
\]
where \(f_o(n)=\mu(n)/\sigma(n)\) for odd \(n\), zero otherwise.
It follows by adding the new row and column and expanding the
coprimality condition. With \(\Delta g_2(n)=g_2(n)-g_2(n-1)\),
the changes to \(A_n,C_n\) occur only at divisors:
\[
 A_n-A_{n-1}=\sum_{\substack{s\mid n\\s\ {\rm odd}}}
       \frac{\Delta g_2(n/s)}s,\qquad
 C_n-C_{n-1}=-\sum_{\substack{s\mid n\\s\ {\rm odd}}}
       \frac ns\Delta g_2(n/s).
\]
Integer outward rounding at scale \(10^{30}\) verifies every one of the
9,984 unit intervals, with minimum slack greater than .00148.
The same recurrence and positive log series independently verify both
finite integrals above.

\paragraph{The corrected $H_2$ integral.}
The bound needed in the Type II argument is
\[
 \int_1^Y H_2(S)\,\frac{dS}{S}
 \le .15107\log Y+.0231\qquad(Y\ge1).
\]
We verify its finite correction explicitly. Write $k=4/\pi^2$,
$c=.15107$, and set $D(Y)=\int_1^Y H_2(S)dS/S-c\log Y$.
For each $n=1,\ldots,15$, write $T_2(S)=A_n'+B_n'/S$
on $n\le S<n+1$. The coefficients are obtained by adding the
following two rational contributions for every odd $s,r_1,r_2$
with $s\max(r_1,r_2)\le n$ and $(r_1,r_2)=1$.
Put $v=\max(r_1,r_2)$ and $g=\mu(r_1)\mu(r_2)/
(\sigma(r_1)\sigma(r_2))$. If $2sv\le n$, add $(g/(2s),0)$;
otherwise add $(g/s,-gv)$.
This follows by integrating the condition $u\ge sv/S$ on
$[1/2,1]$. Both endpoint values of $A_n'+B_n'/S$ are in
$[0,1/2]$ for all 15 pieces, as verified directly by the accompanying
rational script. Hence
\[
 D(Y)-D(n)=(kA_n'-c)\log(Y/n)+kB_n'(1/n-1/Y).
\]
On $[1,2]$, the pair is $(1,-1)$; the sign of $D'(Y)$ is the
sign of $k-c-k/Y$, a strictly increasing function, so the
maximum is at an endpoint. On $[n,n+1]$, $2\le n\le14$,
the two endpoint values of $kT_2$ are at least $c$, so $D$ is
nondecreasing. At $n=15$ the pair is
$(113819/360360,1787/2016)$ and $kA_{15}'<c$.
Since $\log(Y/15)\ge1-15/Y$ and $0\le1-15/Y\le1/16$,
\[
 D(Y)\le D(15)+
 \frac{\max\{0,k(A_{15}'+B_{15}'/15)-c\}}{16}.
\]
For $Y\ge16$, $D$ is constant by definition of $H_2$.
The independent exact script uses the two arctangent series in
Machin's formula for $\pi$ and a positive logarithm series to
enclose the integrals on all 15 pieces. It gives
$D(15)\le .023042269113149$ and bounds the additional term by
$.000055515699636$, so that $D(Y)<.0231$ throughout.
It also verifies every integer endpoint, the required derivative
sign on the middle pieces, and $H_2(S)\le2/\pi^2$.
The corrected Type II estimate~\cite{ReamsGoldbach} then gives the \(S_1\) bound \[\fitdisplay{
\frac{x}{W}H_2\!\left(\frac{x}{WU}\right)
+\frac{1.27\zeta(3/2)^3x^{3/2}}{W^{3/2}U}.
}\] 

\subsection{Prime product and log-square
sums}\label{prime-product-and-log-square-sums}

The full prime-product prerequisite and its independent arithmetic
checks are given in Appendix~\ref{prime-product-prerequisite}. Here we develop the second
prerequisite, the log-square sum, using the same pinned Chebyshev
inputs.

Let \(N=\lfloor y\rfloor\), \(a=\lfloor N/2\rfloor\), \(L=\log N\) for
\(y\ge2\cdot10^6\). The actual discrete Abel identity is
\[\fitdisplay{\sum_{a<p\le N}\log^2 p=\theta(N)L-\theta(a)\log(a+1)+\sum_{a<n<N}\theta(n)(\log n-\log(n+1)).}\]
Use \(\theta(N)\le N+A\sqrt N\), \(\theta(n)\ge n-B\sqrt n\) for
\(a\le n<N\), and \(L\le\lambda\sqrt N\). If \(r_0^2\le N/2\),
\(r_0>0\), and \(0\le m\le1-B/r_0-1/r_0^2\), then for \(a<n<N\) we have
\(\sqrt n\ge r_0\) and \[\fitdisplay{m(n+1)\le n-B\sqrt n,\quad
\log(n+1)-\log n\ge1/(n+1).}\] Consequently every interior Abel term is
at most \(-m\); retain the exact sign (lower theta bound, not upper).
Since \(\sqrt a\le0.70711\sqrt N\), \(\log(a+1)\ge L-\log2\),
\(a\ge(N-1)/2\), the floor correction is controlled explicitly. The
actual theorem establishes \[\fitdisplay{\begin{aligned}
\sum_{a<p\le N}\log^2 p\le{}& \tfrac12 NL+
N\big[(A+.70711 B)\lambda+(\log2_{\rm hi}-m)/2+.000025\big],\\
&\log2_{\rm hi}=.6931471808 .
\end{aligned}}\] In detail: after the Abel identity, bound
\(-a\log(a+1)\) by \(-(N-1)(L-\log2)/2\), bound the
\(B\sqrt a\log(a+1)\) error by \(.70711B\sqrt N L\), and bound the
interior sum by \(-m(N-a-1)\le-mN/2+m\). Use \(0\le m\le1\),
\(L/2+1\le.000025N\), the upper log2 bound and \(L\le\lambda\sqrt N\).
Thus the bracket must be nonpositive for \(\nu=1,\ell_0=0\) in
logsq\_abel. No approximated real-valued optimization is needed.

The range decomposition is: sieve for
\(2\cdot10^6\le N<5\cdot10^7\); R1 for \(5\cdot10^7\le N\le10^8\); R2
for \(10^8<N\le3.2\cdot10^{10}\); R3 for
\(3.2\cdot10^{10}<N\le2\cdot10^{12}\). The table gives the lower
endpoint \(N_0\) of the corresponding stronger lemma, which may be below
its dispatch range:

\begin{longtable}[]{@{}lrrrrrr@{}}
\toprule\noalign{}
Case & \(N_0\) & \(A\) & \(B\) & \(m\) & \(\lambda\) & \(r_0\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Sieve & \(2\cdot10^6\) & 3 & 5 & .994999 & .01027 & 1000 \\
R1 & \(4.6\cdot10^7\) & 31.5 & 32.9262 & .993133 & .0026018 & 4795 \\
R2 & \(10^8\) & 35.5 & 36.9262 & .994777 & .0018421 & 7071 \\
R3 & \(3.2\cdot10^{10}\) & 72 & 74.45 & .999411 & .0001353 & 126491 \\
\end{longtable}

The first case of the inequality on m is exact equality, deliberately
non-strict. The source-backed independent rational audit of all four
parameter sets, lower square-root and upper log endpoints (rational
Taylor), theta promise ranges and no gaps gave floor margins in units
\(10^{-12}\) for the m-bound and final bracket respectively:
\((0,83780811100)\), \((178613,7434943465)\), \((776633,37296497822)\),
\((420512,136242530465)\). The conditional theta bounds come from finite
zero verification and the nonprime
prime-power contribution bounded by \(1.4262\sqrt n\); the finite sieve
branch uses the exact extension through \(5\cdot10^7\). 

For \(N>2\cdot10^{12}\), \(a\ge10^{12}\), \(L_a=\log a\ge27\). Put
\(e=L_a^{-3}+p\), with \(p=4.92\cdot10^{-7}\) when \(L_a<20000\) and
zero otherwise, which bounds the true plateau error everywhere on
\([a,N]\) (\(\varepsilon_{\rm pl}(n)\) is nonzero only if \(120<\log n<20000\)). Since
\(N\le2a+1\), \(L\le L_a+.7\), obtaining \(e\le5.2\cdot10^{-5}\) and
\(eL\le.01125\). Use \(A=B=e\sqrt N\), \(r_0=(2/3)\sqrt N\),
\(\lambda=L/\sqrt N\), \(m=.99\). The source's bounds
\(B/r_0\le1.5(5.2\cdot10^{-5})\) and \(1/r_0^2\le2\cdot10^{-12}\) leave
positive slack in m. The bracket becomes at most
\(1.70711(.01125)+(.6931471808-.99)/2+.000025<0\). Exact audited margins
are .009921999998 for m and .1291964221 for the bracket. The large-range
proof is uniform, not extrapolation.

For real \(y\) the transfer uses an inclusion of the prime set
for \(\lfloor y/2\rfloor\) into that for
\(a=\lfloor\lfloor y\rfloor/2\rfloor\) and monotonicity of the
nonnegative square weights and \(N\log N\le y\log y\). This handles both
parities and all fractional endpoints. The floor actually agrees for
nonnegative \(y\).

An independent sieve checks the two finite inequalities over the full
range without relying on the original sieve grid or floating logs. A
conventional Eratosthenes sieve up to \(5\cdot10^7\) produces 3,001,134 primes.
Each log uses binary range reduction to {[}1,2{]} and 24 artanh terms,
with outward-rounded \(2^{40}\) fixed-point interval powers and
\(3r^{49}/49\) upper tail. For \(\theta\), monotonicity between primes
permits checking the lower bound at the last integer before each new
prime and upper bound at the prime. Both endpoints and 5,992,004
boundary checks cover \([50000,5\cdot10^7]\); actually the upper interval remains
\(\le n\) throughout checked points. For log-square a rolling upper
sum of squared prime log upper bounds only increases when a prime
enters, so checking at each prime from \(2\cdot10^6\) and at \(2\cdot10^6\) suffices (the lower
threshold can only remove terms and RHS increases). 2,852,202 boundary
checks pass with minimum scaled integer margin
\(736422866130590285996198761942\) (scale convention
\(2\cdot\mathrm{sum}\le n\cdot\log_{lo}(n)\cdot2^{40}\)). Integer floor
transfer from real y leaves the prime set constant within {[}n,n+1) and
preserves the bound. This gives a second integer-arithmetic check of the two finite inequalities.

\subsection{Certificate checks}
Separate exact arithmetic checks read the literal source arrays or
regenerated finite prime data. The B.6 and log-square checks verify the
rational predicates and range transitions.

\section{Marked small-strip witnesses}\label{app:ports}
For each even start and odd finish the table gives a path and its left and right marked edges. Reverse the path to handle the other orientation. The four admissible inner offsets are $-2,0,1,3$. Each row is checked by permutation, adjacency, and the marked-edge inequalities.
\begin{longtable}{@{}rrr p{0.51\linewidth} rr@{}}
\caption{Small strips with two marked edges}\label{tab:ports}\\
\toprule
$s$ & $a$ & $b$ & path & left & right\\ \midrule\endfirsthead
\toprule
$s$ & $a$ & $b$ & path & left & right\\ \midrule\endhead
5&0&1&$(0,5,4,9,8,3,2,7,6,1)$&$(4,9)$&$(0,5)$\\
5&0&3&$(0,1,2,7,6,5,4,9,8,3)$&$(2,7)$&$(0,1)$\\
5&0&5&$(0,1,2,3,4,9,8,7,6,5)$&$(2,3)$&$(0,1)$\\
5&0&7&$(0,1,2,3,8,9,4,5,6,7)$&$(2,3)$&$(0,1)$\\
5&0&9&$(0,1,2,3,4,5,6,7,8,9)$&$(2,3)$&$(0,1)$\\
5&2&1&$(2,3,4,9,8,7,6,5,0,1)$&$(4,9)$&$(2,3)$\\
5&2&3&$(2,1,0,5,6,7,8,9,4,3)$&$(5,6)$&$(2,1)$\\
5&2&5&$(2,3,4,9,8,7,6,1,0,5)$&$(4,9)$&$(2,3)$\\
5&2&7&$(2,3,8,9,4,5,0,1,6,7)$&$(8,9)$&$(2,3)$\\
5&2&9&$(2,1,0,5,6,7,8,3,4,9)$&$(5,6)$&$(2,1)$\\
5&4&1&$(4,9,8,3,2,7,6,5,0,1)$&$(4,9)$&$(3,2)$\\
5&4&3&$(4,9,8,7,6,5,0,1,2,3)$&$(4,9)$&$(7,6)$\\
5&4&5&$(4,9,8,3,2,7,6,1,0,5)$&$(4,9)$&$(3,2)$\\
5&4&7&$(4,9,8,3,2,1,0,5,6,7)$&$(4,9)$&$(3,2)$\\
5&4&9&$(4,3,2,1,0,5,6,7,8,9)$&$(4,3)$&$(2,1)$\\
5&6&1&$(6,7,2,3,8,9,4,5,0,1)$&$(6,7)$&$(2,3)$\\
5&6&3&$(6,1,0,5,4,9,8,7,2,3)$&$(5,4)$&$(6,1)$\\
5&6&5&$(6,7,8,9,4,3,2,1,0,5)$&$(8,9)$&$(6,7)$\\
5&6&7&$(6,1,0,5,4,9,8,3,2,7)$&$(5,4)$&$(6,1)$\\
5&6&9&$(6,1,0,5,4,3,2,7,8,9)$&$(5,4)$&$(6,1)$\\
5&8&1&$(8,9,4,3,2,7,6,5,0,1)$&$(8,9)$&$(4,3)$\\
5&8&3&$(8,9,4,5,0,1,6,7,2,3)$&$(8,9)$&$(4,5)$\\
5&8&5&$(8,9,4,3,2,7,6,1,0,5)$&$(8,9)$&$(4,3)$\\
5&8&7&$(8,9,4,3,2,1,0,5,6,7)$&$(8,9)$&$(4,3)$\\
5&8&9&$(8,3,2,7,6,1,0,5,4,9)$&$(8,3)$&$(2,7)$\\
6&0&1&$(0,5,4,3,2,7,8,9,10,11,6,1)$&$(4,3)$&$(0,5)$\\
6&0&3&$(0,1,2,7,6,11,10,5,4,9,8,3)$&$(2,7)$&$(0,1)$\\
6&0&5&$(0,1,2,3,4,9,8,7,6,11,10,5)$&$(2,3)$&$(0,1)$\\
6&0&7&$(0,1,2,3,4,5,6,11,10,9,8,7)$&$(2,3)$&$(0,1)$\\
6&0&9&$(0,1,2,3,4,5,10,11,6,7,8,9)$&$(2,3)$&$(0,1)$\\
6&0&11&$(0,1,2,3,4,5,6,7,8,9,10,11)$&$(2,3)$&$(0,1)$\\
6&2&1&$(2,3,4,9,8,7,6,11,10,5,0,1)$&$(2,3)$&$(4,9)$\\
6&2&3&$(2,1,0,5,4,9,10,11,6,7,8,3)$&$(5,4)$&$(2,1)$\\
6&2&5&$(2,7,8,3,4,9,10,11,6,1,0,5)$&$(2,7)$&$(8,3)$\\
6&2&7&$(2,1,0,5,4,3,8,9,10,11,6,7)$&$(5,4)$&$(2,1)$\\
6&2&9&$(2,1,0,5,4,3,8,7,6,11,10,9)$&$(5,4)$&$(2,1)$\\
6&2&11&$(2,1,0,5,6,7,8,3,4,9,10,11)$&$(5,6)$&$(2,1)$\\
6&4&1&$(4,3,2,7,8,9,10,11,6,5,0,1)$&$(4,3)$&$(2,7)$\\
6&4&3&$(4,9,8,7,6,11,10,5,0,1,2,3)$&$(4,9)$&$(8,7)$\\
6&4&5&$(4,3,2,7,8,9,10,11,6,1,0,5)$&$(4,3)$&$(2,7)$\\
6&4&7&$(4,3,2,1,0,5,6,11,10,9,8,7)$&$(4,3)$&$(2,1)$\\
6&4&9&$(4,3,2,1,0,5,10,11,6,7,8,9)$&$(4,3)$&$(2,1)$\\
6&4&11&$(4,3,2,1,0,5,6,7,8,9,10,11)$&$(4,3)$&$(2,1)$\\
6&6&1&$(6,11,10,9,8,7,2,3,4,5,0,1)$&$(6,11)$&$(9,8)$\\
6&6&3&$(6,11,10,5,0,1,2,7,8,9,4,3)$&$(6,11)$&$(5,0)$\\
6&6&5&$(6,11,10,9,4,3,8,7,2,1,0,5)$&$(6,11)$&$(9,4)$\\
6&6&7&$(6,11,10,5,0,1,2,3,4,9,8,7)$&$(6,11)$&$(5,0)$\\
6&6&9&$(6,11,10,5,0,1,2,7,8,3,4,9)$&$(6,11)$&$(5,0)$\\
6&6&11&$(6,1,0,5,4,3,2,7,8,9,10,11)$&$(5,4)$&$(6,1)$\\
6&8&1&$(8,3,2,7,6,11,10,9,4,5,0,1)$&$(8,3)$&$(2,7)$\\
6&8&3&$(8,7,2,1,0,5,6,11,10,9,4,3)$&$(8,7)$&$(2,1)$\\
6&8&5&$(8,3,4,9,10,11,6,7,2,1,0,5)$&$(8,3)$&$(4,9)$\\
6&8&7&$(8,3,2,1,0,5,4,9,10,11,6,7)$&$(8,3)$&$(2,1)$\\
6&8&9&$(8,3,4,5,0,1,2,7,6,11,10,9)$&$(8,3)$&$(4,5)$\\
6&8&11&$(8,3,2,7,6,1,0,5,4,9,10,11)$&$(8,3)$&$(2,7)$\\
6&10&1&$(10,11,6,7,2,3,8,9,4,5,0,1)$&$(10,11)$&$(6,7)$\\
6&10&3&$(10,11,6,1,0,5,4,9,8,7,2,3)$&$(10,11)$&$(6,1)$\\
6&10&5&$(10,11,6,7,8,9,4,3,2,1,0,5)$&$(10,11)$&$(6,7)$\\
6&10&7&$(10,11,6,1,0,5,4,9,8,3,2,7)$&$(10,11)$&$(6,1)$\\
6&10&9&$(10,11,6,1,0,5,4,3,2,7,8,9)$&$(10,11)$&$(6,1)$\\
6&10&11&$(10,9,4,3,8,7,2,1,0,5,6,11)$&$(10,9)$&$(4,3)$\\
\bottomrule
\end{longtable}

\end{document}